\documentclass[11pt, oneside]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem,booktabs,hyperref}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{tikz}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\definecolor{refkey}{HTML}{0003d6}
\definecolor{labelkey}{HTML}{083b19}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\AD}{\operatorname{AD}}
\newcommand{\Dep}{\operatorname{Dep}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\V}{V}
\newcommand{\Fc}{\mathcal{F}}
\newcommand{\PP}{\operatorname{PP}}
\newcommand{\PL}{\operatorname{PL}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\MV}{\operatorname{MV}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\pyr}{\operatorname{pyr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\St}{\operatorname{St}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\Rel}{\operatorname{Rel}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\nfree}{\#\mathrm{free}}
\newcommand{\Rb}{\overline{R}}

\newcommand{\Q}{\mathbb{Q}}

\DeclareMathOperator{\CDiv}{CDiv}

\DeclareMathOperator{\rank}{rank}

\title[A Lefschetz conjecture for polytopes]{A Lefschetz conjecture for polytopes}
\author{Zhuang He}
\email{he.zhu@northeastern.edu}
\begin{document}
\begin{abstract}
For a $d$-polytope $Q$, let $\rho_X$ and $\rho_Y$ be the type-cone dimensions of $Q$ and of its polar. For rational $Q$ these are the Picard ranks of the toric varieties $X$ and $Y$ of the normal fan and of the face fan of $Q$. Let $\AD(Q)\subset\R^{\V(Q)}$ be the span of the affine dependencies among the vertices of the facets. We present a Lefschetz type conjecture which asserts
\[
\dim\AD(Q)\ \ge\ (d-1)(\rho_X-1)\qquad(d\ge3),\qquad\text{equivalently}\qquad f_0(Q)\ \ge\ 1+(d-1)\rho_X+\rho_Y .
\]
For simple $Q$ it is Barnette's lower bound theorem, a consequence of hard Lefschetz. We show that the conjecture holds
(i) for $d\ge4$, with $\rho_X\le2$ or with $\dim\AD(Q)+1-\rho_X\le d-2$; for polar pairs this covers Picard stage $\varepsilon\le d-2$;
(ii) for every $3$-polytope;
(iii) for capped simple polytopes, where it is sharp for every value of $\rho_X$;
(iv) whenever the polar of $Q$ is indecomposable;
(v) whenever a residual term $\kappa(Q)$ vanishes.
Cases (iv) and (v) follow from two approximations, valid for every $Q$:
\begin{align*}
\dim\AD(Q)\ &\ge\ (d-1)(\rho_X-1)-(\rho_Y-1)&&\text{(Theorem A)},\\
\dim\AD(Q)\ &\ge\ (d-1)(\rho_X-1)-\kappa(Q)&&\text{(Theorem B)},
\end{align*}
where $0\le\kappa(Q)\le\rho_Y-1$. Theorem~A transports the Hodge index theorem of $X$ to a simple refinement of the normal fan and evaluates piecewise polynomials at a generic point. Theorem~B has a smaller error term, to which the free vertices of $Q$, those at which every facet is a pyramid with apex there, do not contribute. In dimension three, $\rho_X-\rho_Y=f_0-f_2$, the relations among the facet dependences correspond to the parallel redrawings of $Q$ modulo trivial ones, and the conjecture is the self-dual inequality $\rho_X+\rho_Y\le f_1/3$. We prove it by showing, with Schnyder woods, that three redrawings of $Q$ are trivial as soon as one generic linear combination of them per facet is trivial on that facet. Exact computations on more than $10^4$ polytopes found no counterexample. The numbers $\rho_X$, $\rho_Y$ and $\dim\AD(Q)$ depend only on the normal fan of $Q$; they are not determined by the combinatorial type. So for rational $Q$ the conjecture is a statement about $X$ alone.
\end{abstract}
\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}
The Picard group of a complete toric variety can be read from its fan. For a convex rational $d$-polytope $P$, the spanning fan $\Sigma_P$ of $P$ gives a toric variety $X_P$. If $P$ is simplicial, then $X_P$ is $Q$-factorial, and $\Pic(X_P)_\Q\cong \Cl(X_P)_\Q$, whose ranks equal the number of vertices of $P$ minus $d$. If $P$ is not simplicial, then $\Pic(X_P)$ will have a smaller rank. The key result, first discovered by McMullen \cite{McM73} within the realm of Minkowski summands and then generalized to the toric setting by Eikelberg \cite{Eik92}, says that $\CDiv(X_P)_\Q$ is dual to $H^{V(P)}_\Q/\AD(P)$, where $H^{V(P)}$ is the free abelian group over the ray generators of $\Sigma_P$, and $\AD(P)$ is the space spanned by the affine relations over vertices of each facet of $P$. Therefore, the Picard rank $\rho_P$ equals $f_0(P)-\rank \AD(P)-d$, where $f_k(P)$ is the number of $k$-faces of $P$.

%The numerical invariant Picard ranks can be defined over arbitrary convex polytopes. 
A polytope $R$ is a Minkowski summand of a polytope $Q$, if $Q=R+S$ for some polytope $S$. The set of all Minkowski summands of $\{\lambda Q:\lambda >0\}$ modulo translation forms a cone, which is called the {\em type cone} $T(Q)$ of $Q$. Let $P=Q^\circ$ be a dual of $Q$. We can define $\rho_P:=\dim T(Q)$. The polyhedral structure of $T(Q)$ can be given via the vertex deformations (referred to as parallel redrawing in Section \ref{sec:redraw}) \cite{Sh63}. When $Q$ is rational, $T(Q)$ coincides with the nef cone of the toric variety $X_P$, whose fan is the normal fan of $Q$. By \cite[\S 6.3]{CLS}, the nef cone of $X_P$ is full dimensional in $N^1(X_P)$, hence the Picard rank of $X_P$ equals to $\rho_P$, realizing the type cone dimension as a generalization of the Picard rank to arbitrary polytopes.

The indecomposability of polytopes has been studied since introduced by Gale \cite{Gal54}. A convex polytope $Q$ is called indecomposable if all the Minkowski summands of $Q$ are multiples of $Q$ up to translation. That is, $T(Q)$ is of dimension one, which, by our generalized definition above, is equivalent to $\rho_{Q^\circ}=1$. An idiosyncratic example is that simplicial polytopes of dimension at least $3$ are indecomposable. This is particularly striking from the point of view of toric geometry, as this says that if $Q$ is simple, then $\dim \AD(Q)=f_0(Q)-d-1$, so almost all the information of the Weil divisor group is consumed in the affine dependencies, with only one Cartier divisor class left up to scaling. 

In convex geometry there have been numerous sufficient conditions for indecomposability. At the risk of being incomplete, we list the following from the literature \cite{Kal82, Kal84, McM73, McM87, Mey74, PP25, PY16, Sh63, Smi86, Smi87, WY26a, WY26} and \cite{Yos91}.

Recently the human author has been studying the toric Picard ranks of the very special case of reflexive polytopes. By considering polar pairs of such polytopes, the author discovered a new upper bound for the sum of the Picard ranks \cite{HeR}, and a classification of the pairs for which this bound exceeds the Picard rank sum by one\cite{He}. These results raise the question of estimating the smaller Picard rank between the two. With AI models, we discovered the following conjecture:

\begin{conjecture}[\bfseries The Lefschetz Conjecture for Polytopes]\label{thm:intro_main}
Let $Q$ be a $d$-polytope and $d\ge 3$. Let $P=Q^\circ$ be a dual of $Q$. Then $f_0(Q)\ge (d-1)\rho_P+\rho_Q + 1$.
\end{conjecture}

If $Q$ is rational and of dimension $d\geq 3$, then we can define $X=X_P$ and $Y=Y_Q$. Then $\rho_X=\rho_P$ and $\rho_Y=\rho_Q$, which will be used interchangeably in later sections. For any polytope $Q$, define the Picard stage 
\[\varepsilon=\varepsilon(P,Q):=\min(f_0(Q), f_{d-1}(Q))-d+1-\rho_X-\rho_Y.\]
Also let $\Phi(Q):=\dim \AD(Q)+1-\rho_X=f_{0}(Q)-d+1-\rho_X-\rho_Y$, so that 
\[\varepsilon(P,Q)=\min (\Phi(P), \Phi(Q)).\]
\begin{theorem}[\bfseries Equivalent forms]\label{thm:intro_equiv}
The following are equivalent:
\begin{enumerate}
\item $f_0(Q)\ge (d-1)\rho_P+\rho_Q+ 1$;
\item $\dim \AD(Q)\ge (d-1)(\rho_P-1)$;
\item $\Phi(Q)\ge (d-2)(\rho_P-1)$;
\item $\rho_P\le1+\displaystyle\left\lfloor\frac{\Phi(Q)}{d-2}\right\rfloor$.
\end{enumerate}
In particular, the Lefschetz Conjecture implies that $\min (\rho_P, \rho_Q)\le1+\displaystyle\left\lfloor\frac{\varepsilon}{d-2}\right\rfloor$ for every $Q$.
\end{theorem}

The Lefschetz Conjecture (LC) is surprisingly not only stronger than the initial upper bound in \cite{HeR}, but also unifies multiple known results in both the toric world and the convex geometry world. The several equivalence forms all points to a constraint by the affine dependencies of $Q$ on the type cone of $Q$, which we are not aware of in literature.

{\bfseries A: Simplicial-simple pairs.} If $Q$ is simplicial, so $P$ is simple, then $\dim \AD(Q)=0$, so LC forces $\rho_P=1$, the classical result that simplicial polytopes are indecomposable.

On the other hand, if $P$ is simplicial, so $Q$ is simple, then $\rho_Q=1$, and $\rho_P=f_0(P)-d=f_{d-1}(Q)-d$. Then LC reduces to $f_0(Q)\geq 2+(d-1)(f_{d-1}(Q)-d)$, which is precisely Barnette’s Lower Bound Theorem \cite{Bar73} for simplicial polytopes. Stanley's proof \cite{Sta80} of the necessity of the g-theorem provided a beautiful proof of the Lower Bound Theorem with the Hard Lefschetz Theorem on $X$: assuming $P$ is rational, the $h$-numbers of $P$ coincide with the even Betti numbers of $X$, and are unimodal: $h_0\le h_1\le \cdots \le h_{\lfloor d/2\rfloor}$ and $h_{d-i}=h_i$. Since $h_0=1$ and $h_1=f_0(P)-d$, this instantly gives $f_0(Q)=\chi(X_P)=\sum_{i=0}^{d} b_{2i}= \sum_{i=0}^{d} h_i \ge 2+(d-1)(f_0(P)-d)$.

For non-simplicial $P$,  the Hard Lefschetz Theorem can fail for the cohomology of $X_P$, while LC can be seen as a generalization of the Lower Bound Theorem to this setting. For this reason we name the conjecture after Lefschetz.

{\bfseries B: Small $f_0(Q)$.} Section \ref{sec:known} proves LC when $\dim \AD(Q)\le d-2$. Clearly, in this range LC implies that $\rho_X=1$, so $Q$ is indecomposable. This generalizes the results in \cite{Kal82} and \cite{Yos91} that a $d$-polytope with at most $2d-1$ vertices is indecomposable, since if $f_0(Q)\leq 2d-1$, then $\dim \AD(Q)=f_0(Q)-d-\rho_Y\leq (2d-1)-d-1=d-2$.

Furthermore, Wang and Yost studied the decomposable $d$-polytopes with $2d\le f_0(Q)\le 3d-4$ ($d\ge 4$, \cite{WY26a} and the preceding papers), and those with $f_0=2d+2$ or $2d+3$ ($d\ge 5$) \cite{WY26}. These cases all fall in the range of $f_0(Q)\le 3d-2$ and $d\ge 4$, and Theorem A gives $\rho_X\le 2$ (Section \ref{sec:engine}), and thus LC holds for them (see Section \ref{sec:conj}).

{\bfseries C: Dimension Three.} Section \ref{sec:d3} proves LC for all $3$-polytopes. By the results of \cite{Whi86} and \cite{AvS}, there is an identity $\rho_P-\rho_Q= f_0(Q)-f_{d-1}(Q)$ (Theorem \ref{thm:d3}). In view of this, LC is equivalent to the symmetric inequality $\rho_P+\rho_Q\leq f_1(Q)/3$. Thus LC is self-dual in dimension $3$: LC holds for $Q$ if and only if it holds for $P=Q^\circ$. See Theorem \ref{thm:lef3}.

{\bfseries D: The Picard Stage bound.} Since $\rho_P\ge 1$, LC gives that $\Phi(Q)\ge 0$. By symmetry we get $\varepsilon\ge 0$ for any polar pair, which is the main result of \cite{HeR}. If $\varepsilon=\Phi(Q)=1$, then LC implies that $\rho_P=1$ if $d\ge 4$, and $\rho_P=1$ or $2$ if $d=3$, which agrees with the main result of \cite{He}.

The first definitive result of this report is the following:

{\bfseries Theorem A.} 
{\em
For $d\ge 2$, every $d$-polytope $Q$ satisfies
\[
f_0(Q)\ \ge\ 2+(d-1)\,\rho_P .
\]
Equivalently, $\dim\AD(Q)\ge(d-1)(\rho_P-1)-(\rho_Q-1)$, and $\Phi(Q)\ge(d-2)(\rho_P-1)-(\rho_Q-1)$.
}

If $Q$ is a reflexive $d$-polytope, then by \cite{HN}, $\rho_Q\le 2d$. Thus the error term $\rho_Q-1$ is at most $2d-1$, and Theorem A implies that 
\[\rho_P\le1+\displaystyle\left\lfloor\frac{\dim \AD(Q)+1}{d-1}\right\rfloor+2,\]
which is at most three off from LC when $d\ge 3$. 
%\[\rho_P\le1+\displaystyle\left\lfloor\frac{\varepsilon}{d-2}\right\rfloor+\displaystyle\left\lfloor\frac{3}{d-2}\right\rfloor+3,\]
%which is only three off from LC when $d\ge 6$. 

A slight improvement is the following:

{\bfseries Theorem B.} 
{\em
For $d\ge 3$, every $d$-polytope $Q$ satisfies
\[
\dim \AD(Q)\ \ge (d-1)(\rho_P-1)-\kappa(Q).
\]
}

The error term $\kappa(Q)$ is defined as the extra dimension of affine dependencies among the non-free vertices that are not from those dependencies within a facet $F$ of $Q$ (see Section \ref{sec:B}). We shown that $\kappa(Q)$ is bounded from above by $\rho_Q-1$, so Theorem B improves Theorem A.

{\bfseries Human contribution disclosure} The title and introduction were written by the human author. The human author chose the name {\em Lefschetz conjecture} based on the relation to Barnette’s Lower Bound Theorem and Stanley's proof \cite{Sta80} with the Hard Lefschetz Theorem.

{\bfseries AI contribution disclosure} The abstract and all the rest were found and written by Claude Opus 5.5 (extra), and 5.6 (high) (for the proof of Theorem \ref{thm:d3}). ChatGPT 6.2 Sol, 6.3 Astra, and Claude Opus 5.6 (extra) were used to review the drafts and correct mistakes.

% beginning of AI generated paragraphs
\section{Setting and notation}\label{sec:setting}

\subsection{Polytopes, redrawings, Minkowski summands}\label{sec:redraw}
$Q\subset\R^d$ is a $d$-polytope with vertex set $\V(Q)$, edge set $E(Q)$ and facet set $\Fc(Q)$. It has $n=f_0(Q)$ vertices and $t=f_{d-1}(Q)$ facets; for $d=3$ we write $f_1=|E(Q)|$. For a facet $F$, $m_F$ is an outer normal. $h_Q(y)=\max_{x\in Q}\langle x,y\rangle$ is the support function of $Q$, $\Sigma$ its outer normal fan, and $\sigma_v=\{y:\langle v,y\rangle=h_Q(y)\}\in\Sigma$ the normal cone at the vertex $v$.

A \emph{redrawing} (parallel redrawing) of $Q$ is a family $u=(u_v)_{v\in\V(Q)}$ of vectors in $\R^d$ such that, for every edge $vw$,
\[
u_v-u_w=\lambda_{vw}(v-w)\qquad\text{with a number }\lambda_{vw}=\lambda_{wv}\in\R .
\]
The $\lambda_{vw}$ are the \emph{edge scalars} of $u$. They may be zero or negative, so the $u_v$ need not be the vertices of a polytope. Redrawings form a vector space $R(Q)$. It contains the \emph{translations} $u_v=\tau$, which form a subspace $M\cong\R^d$, and the redrawing $\ell$ with $\ell_v=v$. The elements $u_v=\lambda v+\tau$ of $M\oplus\R\ell$ are the \emph{trivial} redrawings. The graph of $Q$ is connected, so a redrawing is a translation iff all its edge scalars are $0$, and it is trivial iff all its edge scalars are equal. Put
\[
\rho(Q):=\dim R(Q)/M=\dim R(Q)-d .
\]

\emph{Redrawings as piecewise linear functions.} For $u\in R(Q)$ put $f_u(y)=\langle u_v,y\rangle$ for $y\in\sigma_v$. This is well defined. Indeed, if $y\in\sigma_v\cap\sigma_w$, then $\langle\cdot,y\rangle$ is constant on the smallest face $G$ of $Q$ containing $v$ and $w$. So $y$ is orthogonal to all edges of $G$, and $\langle u_v,y\rangle=\langle u_w,y\rangle$ because $v$ and $w$ are joined by a path of edges of $G$. Let $\PL(\Sigma)$ be the space of continuous functions on $\R^d$ that are linear on every cone of $\Sigma$. Then $u\mapsto f_u$ is an isomorphism $R(Q)\cong\PL(\Sigma)$: if $f\in\PL(\Sigma)$ equals $\langle u_v,\cdot\rangle$ on $\sigma_v$, then for an edge $vw$ the vector $u_v-u_w$ is orthogonal to $\sigma_v\cap\sigma_w$, which spans the hyperplane $(v-w)^\perp$. We identify the two spaces. Then $M$ consists of the linear functions, and $\ell=h_Q$.

\emph{The type cone.} Edge scalars do not change under translations. The \emph{type cone} of $Q$ is the closed convex cone
\[
\mathcal T(Q)=\{u\in R(Q):\ \lambda_{vw}\ge0\text{ for every edge }vw\}\big/M\ \subset\ R(Q)/M .
\]
It is the cone of Minkowski summands of multiples of $Q$, up to translation. To see this, note that $f_u$ is convex iff it is convex across each wall $\sigma_v\cap\sigma_w$, $vw$ an edge, i.e.\ iff all $\lambda_{vw}\ge0$. In that case $f_u$ is the support function of $P_u=\conv\{u_v:v\in\V(Q)\}$. So $u\mapsto P_u$ is a bijection from the redrawings with non-negative edge scalars onto the polytopes $P$ whose support function is linear on the cones of $\Sigma$, i.e.\ whose normal fan is refined by $\Sigma$; here $\dim P<d$ is allowed. These are exactly the Minkowski summands of the multiples $sQ$, $s>0$ (Shephard, see \cite[Chapter~15]{Grue03}): if $s\ge\lambda_{vw}$ for all $vw$, then $P_u+P_{s\ell-u}=sQ$, and conversely, if a sum of two convex functions is linear on $\sigma_v$, then so are both. The interior of $\mathcal T(Q)$ is given by $\lambda_{vw}>0$ for all $vw$, and consists of the polytopes with normal fan $\Sigma$; some authors reserve the name type cone for it. It contains $\ell$, whose edge scalars are all $1$. Hence $\mathcal T(Q)$ is full-dimensional, and
\[
\dim\mathcal T(Q)=\rho(Q).
\]

$Q$ is \emph{indecomposable} if $\rho(Q)=1$, i.e.\ if every redrawing is trivial. By the above this means that every Minkowski summand of $Q$ is a point or homothetic to $Q$. Polytopes of dimension at least $2$ all of whose $2$-faces are triangles are indecomposable (Shephard \cite{Sh63}); in particular simplicial polytopes of dimension at least $3$ are. Pyramids are indecomposable as well, since every edge of the base spans a triangle with the apex.

\emph{Redrawings modulo trivial ones, and restriction to faces.} Let $\Rb(Q)=R(Q)/(M\oplus\R\ell)$ be the quotient by the trivial redrawings, so $\dim\Rb(Q)=\rho(Q)-1$. As $\ell$ is interior to $\mathcal T(Q)$, every class in $\Rb(Q)$ is the class of some $P_u$, and $P_u$ and $P_{u'}$ have the same class iff $P_u+aQ$ and $P_{u'}+bQ$ are translates of each other for some $a,b\ge0$. Let $F$ be a face of $Q$ of dimension at least $2$, regarded as a polytope in $\aff F$, with some point of $\aff F$ as origin. The edges of $F$ are edges of $Q$, so for $u\in R(Q)$ the family $(u_v)_{v\in\V(F)}$ is, up to a translation, a redrawing of $F$ with the same edge scalars. This gives a linear map $\Rb(Q)\to\Rb(F)$, $u\mapsto u|_F$. If $F$ is a polygon with vertices $g_1,\dots,g_k$ in cyclic order, a redrawing of $F$ modulo translations is a choice of edge scalars $\lambda_i$ on $g_ig_{i+1}$ with $\sum_i\lambda_i(g_{i+1}-g_i)=0$. These are two independent linear conditions, so $\dim\Rb(F)=k-3$. In particular every redrawing of a triangle is trivial.

\subsection{Affine dependencies}
For a finite set $S\subset\R^d$ let
\[
\Dep(S)=\Big\{a\in\R^S:\ \sum_xa_x=0,\ \sum_xa_x\,x=0\Big\},\qquad \dim\Dep(S)=|S|-\dim\aff S-1 .
\]
A point $x\in S$ lies in $\supp\Dep(S)$ iff $x\in\aff(S\setminus x)$; otherwise $x$ is an \emph{apex} of $S$. For a face $G$ of $Q$ write $\Dep(G):=\Dep(\V(G))\subset\R^{\V(G)}\subset\R^{\V(Q)}$ (extension by zero), and a vertex of $G$ is an apex of $G$ if it is an apex of $\V(G)$. Put
\[
\AD(Q):=\sum_{F\in\Fc(Q)}\Dep(F)\ \subseteq\ \Dep(\V(Q))\subset\R^{\V(Q)} .
\]
Simplex facets contribute nothing. A vertex of $Q$ is a \emph{total apex} if it is an apex of every facet containing it.

\subsection{The two Picard numbers}\label{sec:picard}
Put
\[
\rho_X:=\rho(Q),\qquad \rho_Y:=n-d-\dim\AD(Q),\qquad \Phi(Q):=\dim\AD(Q)+1-\rho_X=n-d+1-\rho_X-\rho_Y .
\]
All three are invariant under translation, and $\rho_Y\ge1$ because $\AD(Q)\subseteq\Dep(\V(Q))$. The definitions apply to every polytope, rational or not. Lemma~\ref{lem:eik} shows that $\rho_Y$ is the type-cone dimension of the polar, so $\rho_Y=1$ iff $Q^\circ$ is indecomposable. Proposition~\ref{prop:dict} shows that for rational $Q$ both numbers are Picard ranks.

\emph{Polar and fans.} If $0\in\operatorname{int}Q$ we put $Q^\circ=\{y:\langle x,y\rangle\ge-1\text{ for all }x\in Q\}$, as in \cite{He}. Each facet $F$ of $Q$ lies in the hyperplane $\{\langle s_F,\cdot\rangle=-1\}$, where $s_F=-m_F/h_Q(m_F)$ is a vertex of $Q^\circ$. The \emph{face fan} $\Theta(Q)$ consists of the cones over the proper faces of $Q$; its maximal cones are the $\operatorname{cone}(F)$, $F\in\Fc(Q)$. The face of $Q^\circ$ dual to a vertex $v$ is $\conv\{s_F:F\ni v\}$, and the cone over it is $-\sigma_v$. So $\Theta(Q^\circ)=-\Sigma$, and in the same way the normal fan of $Q^\circ$ is $-\Theta(Q)$. For a finite set $S\subset\R^d$, $\operatorname{LinDep}(S)\subset\R^S$ denotes the space of linear dependencies.

\begin{lemma}[the Picard numbers via dependencies]\label{lem:eik}
Let $Q$ be a $d$-polytope.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $0\in\operatorname{int}Q$. Evaluation at the vertices, $\psi\mapsto(\psi(x))_{x\in\V(Q)}$, is an isomorphism from $\PL(\Theta(Q))$ onto $\AD(Q)^\perp\subset\R^{\V(Q)}$.
\item Let $0\in\operatorname{int}Q$. Then $\rho(Q^\circ)=n-d-\dim\AD(Q)=\rho_Y$, and $\rho_X=\rho(Q)=t-d-\dim\AD(Q^\circ)$.
\item For any choice of outer normals $m_F$, $\rho_X=t-d-\dim\sum_{v\in\V(Q)}\operatorname{LinDep}\{m_F:F\ni v\}$, the sum taken in $\R^{\Fc(Q)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) As $\V(F)$ lies in $\{\langle s_F,\cdot\rangle=-1\}$, a linear dependence $\sum_xa_xx=0$ on $\V(F)$ has $\sum_xa_x=-\langle s_F,\sum_xa_xx\rangle=0$. So the linear and the affine dependencies of $\V(F)$ coincide. A function on $\V(F)$ extends to a linear function on $\R^d$ iff it is orthogonal to the linear dependencies of $\V(F)$, that is, to $\Dep(F)$. Hence a function on $\V(Q)$ is the restriction of some $\psi\in\PL(\Theta(Q))$ iff it is orthogonal to every $\Dep(F)$, i.e.\ to $\AD(Q)$. Such a $\psi$ is unique, because each $\operatorname{cone}(F)$ is spanned by $\V(F)$.

(b) By \S\ref{sec:redraw} applied to $Q^\circ$, $R(Q^\circ)\cong\PL(-\Theta(Q))$, and $\psi\mapsto\psi\circ(-1)$ identifies this space with $\PL(\Theta(Q))$. By (a), $\dim R(Q^\circ)=n-\dim\AD(Q)$, so $\rho(Q^\circ)=n-d-\dim\AD(Q)$. Applied to $Q^\circ$, whose polar is $Q$, this gives the second formula.

(c) Neither side changes under translation, so let $0\in\operatorname{int}Q$. The facet of $Q^\circ$ dual to $v$ has vertex set $\{s_F:F\ni v\}$, and $\sum_Fa_Fs_F=0$ iff $\sum_F(a_F/h_Q(m_F))m_F=0$. This rescaling of coordinates is the same for every $v$, and so is replacing each $m_F$ by a positive multiple. By the first step of (a), applied to $Q^\circ$, the dependencies of $\{s_F:F\ni v\}$ are its affine dependencies. So $\dim\sum_v\operatorname{LinDep}\{m_F:F\ni v\}=\dim\AD(Q^\circ)$, and (b) applies.
\end{proof}
The formula $\rho(Q^\circ)=n-d-\dim\AD(Q)$ in~(b) is due to Smilansky \cite[Theorem~4.3]{Smi87}; see also McMullen \cite[Theorem~11]{McM73}.

\begin{proposition}[toric dictionary]\label{prop:dict}
Let $Q$ be rational.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $X$ be the projective toric variety of $\Sigma$. Then $\Pic(X)_\R=R(Q)/M$ is $\PL(\Sigma)$ modulo linear functions, the nef cone is the type cone, $\rk\Pic(X)=\rho_X$, and the topological Euler characteristic $\chi(X)$, the number of torus-fixed points, is $n$.
\item Let $0\in\operatorname{int}Q$, and let $Y$ be the toric variety of $\Theta(Q)$. For a vertex $x$ write $x=c_xp_x$ with $p_x$ primitive and $c_x\in\mathbb Q_{>0}$, and let $D_x$ be the invariant prime divisor of the ray through $x$. Then $\sum_xa_xD_x$ is $\R$-Cartier iff $(c_xa_x)_x\in\AD(Q)^\perp$. Hence $\Pic(Y)_\R$ is $\PL(\Theta(Q))$ modulo linear functions, $\rk\Pic(Y)=\rho_Y$, $\rk\Cl(Y)=n-d$, and $\dim\AD(Q)=\rk\Cl(Y)-\rk\Pic(Y)$ is the $\mathbb Q$-factoriality defect of $Y$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) An invariant $\R$-Cartier divisor on $X$ is given by its function in $\PL(\Sigma)$, principal divisors correspond to linear functions, and nef divisors to the polytopes whose normal fan is refined by $\Sigma$ \cite{Ful93,CLS}. With $R(Q)=\PL(\Sigma)$ (\S\ref{sec:redraw}) this is (a); the type cone is full-dimensional because it contains the open ample cone.

(b) $D=\sum_xa_xD_x$ is $\R$-Cartier iff for each facet $F$ there is a linear function $\mu_F$ with $\langle\mu_F,p_x\rangle=-a_x$ for $x\in\V(F)$. Equivalently, there is $\psi\in\PL(\Theta(Q))$ with $\psi(p_x)=-a_x$, i.e.\ with $\psi(x)=-c_xa_x$, for all $x$. By Lemma~\ref{lem:eik}(a) this holds iff $(c_xa_x)\in\AD(Q)^\perp$. Principal divisors correspond to linear $\psi$, a space of dimension $d$ because the rays span $\R^d$. So $\rk\Pic(Y)=\dim\AD(Q)^\perp-d=\rho_Y$. Finally $Y$ has $n$ invariant prime divisors, so $\rk\Cl(Y)=n-d$.
\end{proof}

\begin{remark}[Eikelberg's normalisation]\label{rem:eikL}
Let $L=\sum_xl_xD_x$ be a $\mathbb Q$-Cartier divisor on $Y$ with all $l_x\ne0$. Eikelberg's formula \cite{Eik92} is usually applied with the space $\AD_L:=\sum_F\Dep\{p_x/l_x:x\in\V(F)\}$ in place of $\AD(Q)$. The function of $L$ is linear on $\operatorname{cone}(F)$ and equals $-1$ at the points $p_x/l_x$, $x\in\V(F)$, so these points lie on a hyperplane missing $0$. As in the proof of Lemma~\ref{lem:eik}(a), $a$ is an affine dependence of them iff $(a_x/(l_xc_x))_x\in\Dep(F)$. Hence
\[
\AD_L=\operatorname{diag}(l_xc_x)\,\AD(Q),\qquad\dim\AD_L=\dim\AD(Q),
\]
and $\rk\Pic(Y)=n-d-\dim\AD_L$ for every such $L$. Lemma~\ref{lem:eik}(c) is the corresponding formula for $\rk\Pic(X)$, in terms of the normals of $Q$.

The divisor $L_Q:=\sum_xc_x^{-1}D_x$ is of this kind. Its function is $\langle s_F,\cdot\rangle$ on $\operatorname{cone}(F)$, and it is ample, with polytope $\{m:\langle m,p_x\rangle\ge-c_x^{-1}\ \forall x\}=Q^\circ$. For $L=L_Q$ the points $p_x/l_x=c_xp_x$ are the vertices of $Q$, so $\AD_{L_Q}=\AD(Q)$. If $Q$ is Fano, i.e.\ its vertices are primitive, then $L_Q=-K_Y$; this is the setting of \cite{He}. In general $-K_Y=\sum_xD_x$ need not be $\mathbb Q$-Cartier. For example, let
\[
Q=\conv\{(2,0,2),(-2,0,2),(0,2,2),(0,-1,2),(0,0,-3)\}.
\]
The primitive generators $(1,0,1),(-1,0,1),(0,1,1),(0,-1,2)$ of the quadrilateral facet are not coplanar, so $-K_Y$ is not $\mathbb Q$-Cartier. The affine dependencies of the vertices of this facet are spanned by $(3,3,-2,-4)$, in the order listed. So $\dim\AD(Q)=1$ and $\rk\Pic(Y)=\rho_Y=1$.
\end{remark}

\emph{Polar pairs.} In \cite{He}, $(P,Q)$ is a polar pair of reflexive $d$-polytopes. $X=X_P$ is the toric variety whose fan is spanned by the faces of $P$. This fan is $\Theta(Q^\circ)=-\Sigma$, the inner normal fan of $Q$, and $-1$ on the lattice identifies $X_P$ with the toric variety of $\Sigma$. $Y=Y_Q$ is the toric variety of $\Theta(Q)$. The \emph{Picard stage} is $\varepsilon(P,Q)=\min(\Phi(Q),\Phi(P))$, where $\Phi(P)-\Phi(Q)=t-n$ by Lemma~\ref{lem:eik}(b). It is non-negative: for reflexive pairs with $d\ge3$ by \cite[Theorem~1.1]{HeR}, and for all polytopes by \ref{T:book}, as $\delta_0\ge0$ and $s_i\ge0$. If $Q$ is \emph{normalised}, i.e.\ $n\le t$, then $\varepsilon(P,Q)=\Phi(Q)$. These definitions make sense for every polytope $Q$ with $0\in\operatorname{int}Q$ and $P=Q^\circ$, and we use them in that generality.

\subsection{Dependence on the normal fan}\label{sec:fan}
$\rho_X$ depends only on the normal fan $\Sigma$. The next lemma shows that $\rho_Y$ does too, although $Y$ does not: moving $Q$ within its normal class, or translating it, changes the face fan of $Q$, but not $\rk\Pic(Y)$.

\begin{lemma}[redrawings of the polar]\label{lem:fan}
Let $P$ be a $d$-polytope, $d\ge3$, with $0\in\operatorname{int}P$. Let $K(P)$ be the space of families $(\bar y_v)_{v\in\V(P)}$, $\bar y_v\in\R^d/\R v$, such that $\bar y_v\equiv\bar y_w\bmod\operatorname{span}(v,w)$ for every edge $vw$. Then $y\mapsto(y_v\bmod\R v)_v$ maps $R(P)$ onto $K(P)$, with kernel $\R\ell$. Hence
\[
\rho(P)=\dim K(P)-d+1,
\]
and $K(P)$ depends only on the rays and the $2$-dimensional cones of the face fan $\Theta(P)$.
\end{lemma}
\begin{proof}
The map is well defined, as $y_v-y_w\in\R(v-w)\subset\operatorname{span}(v,w)$. If $y_v=\mu_vv$ for all $v$, then $\mu_vv-\mu_ww\in\R(v-w)$ for every edge; $v$ and $w$ are linearly independent because $0$ is interior, so $\mu_v=\mu_w$, and the graph of $P$ is connected. Hence the kernel is $\R\ell$.

Let $\bar y\in K(P)$, with lifts $y_v$. For an edge $vw$ write $y_v-y_w=\alpha v+\beta w$. Adding $\lambda_vv$ to every $y_v$ gives a redrawing iff $(\alpha+\lambda_v)v+(\beta-\lambda_w)w\in\R(v-w)$ for every edge, i.e.\ iff
\[
\lambda_v-\lambda_w=c_{vw}:=-(\alpha+\beta).
\]
If $G$ is a facet of $P$ containing $v$ and $w$, it lies in $\{\langle s_G,\cdot\rangle=-1\}$, so $c_{vw}=\langle s_G,y_v-y_w\rangle$. Let $H$ be a $2$-face with vertices $v_1,\dots,v_k$ in cyclic order, and fix one facet $G\supseteq H$. Then $\sum_ic_{v_iv_{i+1}}=\langle s_G,\sum_i(y_{v_i}-y_{v_{i+1}})\rangle=0$. The boundaries of the $2$-faces generate the cycle space of the graph of $P$, because the $2$-skeleton of $\partial P\cong S^{d-1}$ is simply connected for $d\ge3$. So $c$ is a coboundary, the $\lambda_v$ exist, and $(y_v+\lambda_vv)_v$ is a redrawing mapping to $\bar y$. Therefore $\dim R(P)=\dim K(P)+1$.
\end{proof}

\begin{corollary}[dependence on the normal fan]\label{cor:fan}
Let $d\ge3$. If $Q$ and $Q'$ have the same normal fan $\Sigma$, then $\dim\AD(Q)=\dim\AD(Q')$ and $\rho_Y(Q)=\rho_Y(Q')$. So $n$, $\rho_X$, $\rho_Y$, $\Phi$ and Conjecture~\ref{conj} for $Q$ depend only on $\Sigma$; for rational $Q$, only on $X$, although $Y$ depends on $Q$.
\end{corollary}
\begin{proof}
Translate both so that $0$ is interior. By Lemma~\ref{lem:eik}(b), $\rho_Y(Q)=\rho(Q^\circ)$. As $\Theta(Q^\circ)=-\Sigma=\Theta(Q'^\circ)$, Lemma~\ref{lem:fan} gives $\rho(Q^\circ)=\rho(Q'^\circ)$. Both polytopes have one vertex for each maximal cone of $\Sigma$, so $\dim\AD=n-d-\rho_Y$ agrees as well.
\end{proof}

\begin{example}[not a combinatorial invariant]\label{ex:notcomb}
Let $Q_1$ be the convex hull of $(\pm1,\pm1,\pm1)$ and $(0,0,\pm2)$, a cube with a pyramid on its top and bottom faces. Let $Q_2$ be obtained by replacing $(1,\pm1,-1)$ by $(\tfrac54,\pm1,-1)$ and $(1,\pm1,1)$ by $(\tfrac34,\pm1,1)$, which tilts one side face. Both have $10$ vertices, $8$ triangles and $4$ quadrilaterals, with the same vertex--facet incidences. Exact computation gives $(\rho_X,\rho_Y,\dim\AD)=(2,4,3)$ for $Q_1$ and $(1,3,4)$ for $Q_2$. Indeed, the triangles of each cap force a redrawing to be a homothety on each end, and the side edges then allow a non-trivial redrawing iff their four lines are parallel or concurrent. This holds for $Q_1$ but not for $Q_2$. So $\Sigma$, and with it the instance of Conjecture~\ref{conj}, is not determined by the combinatorial type. In dimension three Corollary~\ref{cor:fan} also follows from Theorem~\ref{thm:d3}(a).
\end{example}

\section{The Lefschetz conjecture}\label{sec:conj}

\begin{conjecture}[Lefschetz conjecture]\label{conj}
For every $d$-polytope $Q$ with $d\ge3$,
\[
\dim\AD(Q)\ \ge\ (d-1)(\rho_X-1).
\]
\end{conjecture}

\begin{proposition}[equivalent forms]\label{prop:forms}
Let $Q$ be a $d$-polytope, $d\ge3$. Conjecture~\ref{conj} for $Q$ is equivalent to each of:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Phi(Q)\ge(d-2)(\rho_X-1)$;
\item $f_0(Q)\ge1+(d-1)\rho_X+\rho_Y$;
\item for rational $Q$ with $0\in\operatorname{int}Q$: $\chi(X)\ge1+(d-1)\rk\Pic(X)+\rk\Pic(Y)$; equivalently, the $\mathbb Q$-factoriality defect of $Y$ is at least $(d-1)(\rk\Pic(X)-1)$;
\item if $Q$ is the normalised member of a polar pair with Picard stage $\varepsilon$: $\rho_X\le1+\lfloor\varepsilon/(d-2)\rfloor$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) and (b) are the definitions of $\Phi$ and $\rho_Y$, and (c) is Proposition~\ref{prop:dict}; by Corollary~\ref{cor:fan} it is a statement about $X$ alone. In (d), $\varepsilon=\Phi(Q)$, and $\rho_X$ is an integer.
\end{proof}

\begin{remark}[relation to hard Lefschetz]\label{rem:name}
Let $Q$ be simple. Then $Q^\circ$ is simplicial, so $\rho_Y=1$, and $\rho_X=t-d$ (Theorem~\ref{thm:capped}(a)). The conjecture reads $n\ge2+(d-1)(t-d)$. This is Barnette's lower bound theorem \cite{Bar73} for the simplicial polytope $Q^\circ$, which has $t$ vertices and $n$ facets. In terms of the $h$-vector of $Q^\circ$, where $h_0=h_d=1$, $h_1=t-d=\rho_X$ and $\sum_ih_i=n$, it follows from $h_i\ge h_1$ for $1\le i\le d-1$. For rational $Q$, $X$ is $\mathbb Q$-factorial with $b_{2i}(X)=h_i(Q^\circ)$, and $h_i\ge h_1$ is hard Lefschetz on $X$ (Stanley \cite{Sta80}). For non-simple $Q$, $X$ is not $\mathbb Q$-factorial, and the conjecture is a statement of hard-Lefschetz type with a correction term $\rho_Y-1$ coming from the mirror $Y$. For simplicial $Q$, $\rho_X=1$ and the conjecture is empty.
\end{remark}

\begin{remark}[polar pairs]
Let $Q$ be the normalised member of a polar pair with Picard stage $\varepsilon$. By Proposition~\ref{prop:forms}(d), the conjecture gives $\rho_X\le k$ for $\varepsilon\le k(d-2)-1$, $k\ge1$; for example $\rho_X\le2$ for $\varepsilon\le2d-5$, and $\rho_X\le3$ for $\varepsilon\le3d-7$. For $d=3$ these bounds hold by Corollary~\ref{cor:d3}(b). The conjecture also gives $\rho_X\le1+\dim\AD(Q)/(d-1)$. For reflexive $Q$, He and Nill proved $\rho_X\le2d$ \cite{HN}.
\end{remark}

\subsection*{Overview of the results}
Conjecture~\ref{conj} is trivial for $\rho_X=1$. It holds in the following cases.
\begin{center}\small
\begin{tabular}{@{}p{5.4cm}p{6.4cm}l@{}}
\toprule
case & further information & reference\\
\midrule
$d=3$ & equivalent to $\rho_X+\rho_Y\le f_1/3$ & Thm.~\ref{thm:lef3}, Thm.~\ref{thm:d3}(c)\\
$\rho_X=2$, $d\ge4$ & equality exactly for the capped and uncapped $\Delta_{d-1}\times\Delta_1$-prisms & Cor.~\ref{cor:small}(a), Thm.~\ref{thm:engine}(b)\\
$\Phi(Q)\le d-2$, $d\ge4$ & $\rho_X\le2$; for normalised pairs the condition is $\varepsilon\le d-2$ & Cor.~\ref{cor:small}(b),(c)\\
$\Phi(Q)=0$ & $Q$ is simplicial and $\rho_X=1$ & Cor.~\ref{cor:stage0}\\
capped simple $Q$, e.g.\ simple $Q$ & equality occurs for every value of $\rho_X$ & Thm.~\ref{thm:capped}, Prop.~\ref{prop:sharp}\\
$\rho_Y=1$ & $Q^\circ$ is indecomposable, e.g.\ $Q$ is a product & Cor.~\ref{cor:rhoY1}\\
$\kappa(Q)=0$, or $\kappa(Q)+b\le d-2$ & $b$ is the remainder of $\dim\AD(Q)$ modulo $d-1$ & Cor.~\ref{cor:kappa}\\
\bottomrule
\end{tabular}
\end{center}
The $3$-polytopes with $\Phi(Q)\le1$ are described in Proposition~\ref{prop:d3small}, and those with $\rho_X+\rho_Y=f_1/3$ and $\min(\rho_X,\rho_Y)\le2$ in Corollary~\ref{cor:d3eq}. For $d\ge4$ the conjecture is open in general. The following two approximations hold for every $Q$:
\begin{align*}
\dim\AD(Q)\ &\ge\ (d-1)(\rho_X-1)-(\rho_Y-1)&&\text{(Theorem~A)},\\
\dim\AD(Q)\ &\ge\ (d-1)(\rho_X-1)-\kappa(Q)&&\text{(Theorem~B)}.
\end{align*}
Here $0\le\kappa(Q)\le\rho_Y-1$ (Remark~\ref{rem:kappa}), so Theorem~B implies Theorem~A for $d\ge3$.

\section{Small Picard rank, small Picard stage, capped simple polytopes}\label{sec:known}

Sections~\ref{sec:redundancy}--\ref{sec:toolproofs}, with Appendix~\ref{app:b}, prove Conjecture~\ref{conj} for $d\ge4$ when $\rho_X\le2$ or $\Phi(Q)\le d-2$. Section~\ref{sec:eps1} describes the $3$-polytopes with $\Phi(Q)\le1$, and Section~\ref{sec:capped} treats capped simple polytopes. Theorem~\ref{thm:eps1} is quoted from \cite{He}.

\emph{Outline.} Sections~\ref{sec:redundancy}--\ref{sec:eps1} rest on Lemma~\ref{lem:fc}, which bounds $\rho_X$ and $\rho_Y$ by counting redundant vertices and redundant facets along adjacent sequences. Substituted into $\Phi(Q)=n-d+1-\rho_X-\rho_Y$, it gives the bookkeeping \ref{T:book}: the first facet of an adjacent facet sequence contributes $\delta_0$ to a lower bound for $\Phi(Q)$, and every later facet contributes $s_i\ge0$. A facet whose earlier vertices already span it, but which brings a new vertex, contributes at least $1$ (Lemma~\ref{lem:last}). So if one facet, or two adjacent facets, already account for $\Phi(Q)$, no such facet can occur later, and every vertex elsewhere is a total apex; this is \ref{T:apex}. Total apexes give a vertex order in which every vertex after the second has two earlier neighbours, and then $\rho_X=1$; this gives \ref{T:A} and \ref{T:short}. The other tools, \ref{T:red}, \ref{T:dense}, \ref{T:2d} and \ref{T:eff}, bound the redundancy of a single polytope from below and identify the polytopes where the bounds are attained; the prism $\Delta_{D-1}\times\Delta_1$ is the extremal case throughout. Theorem~\ref{thm:engine}(a) combines the two kinds of statement. When $\rho_X\ge2$, some facet has at least $2d-2$ vertices (Proposition~\ref{prop:facetsize}); such a facet contributes at least $d-3$ by \ref{T:dense}, and it cannot account for all of $\Phi(Q)$ by \ref{T:A}. Appendix~\ref{app:b} analyses the case of equality with the same tools. Section~\ref{sec:capped} is independent of the others: there $\rho_X$ and $\AD(Q)$ are computed exactly, and the inequality is Barnette's.

\needspace{8\baselineskip}
\subsection{Redundancy and the tools}\label{sec:redundancy}

\begin{definition}[redundancy]\label{def:red}
Let $G$ be a $D$-polytope, $D\ge2$. An order $(v_0,\dots,v_s)$ of $\V(G)$ is \emph{adjacent} if each $v_i$, $i\ge1$, is joined by an edge to an earlier vertex. In it, $v_i$ ($i\ge1$) is \emph{redundant} if the facets of $G$ that contain $v_i$ and at least one earlier vertex have affine hulls meeting only in $v_i$. The \emph{redundancy} $r(G)$ is the largest number of redundant vertices in an adjacent order of $\V(G)$ \cite[Definition~4.1]{He}; always $D-1\le r(G)\le|\V(G)|-2$. For a facet $F$ of a $d$-polytope $Q$ put $\delta(F):=r(F)-(d-2)$. The graph of a polytope is \emph{$2$-constructible} if its vertices have an order in which the first two are adjacent and every vertex after the second has two earlier neighbours. Such an order is adjacent.
\end{definition}

For the bookkeeping, a facet sequence $T^*=(F_0,F_1,\dots)$ of $Q$ is \emph{adjacent} if each $F_i$, $i\ge1$, shares a ridge with an earlier facet. $F_i$ is \emph{redundant} if the vertices of $F_i$ lying on earlier facets affinely span $\aff F_i$. A \emph{companion} vertex order is $L=(L_0,L_1,\dots)$, where $L_0$ orders $\V(F_0)$ and $L_i$ orders $N_i=\V(F_i)\setminus\bigcup_{j<i}\V(F_j)$, each vertex placed after one of its neighbours. $r(L_i)$ is the number of vertices of $L_i$ that are redundant in $L$. For a vertex order $L$ of $Q$ itself, $r(L)$ is its number of redundant vertices in the sense of Definition~\ref{def:red} with $G=Q$; for a facet sequence $T^*$, $r(T^*)$ is its number of redundant facets.

The bookkeeping rests on the following bounds.

\begin{lemma}[facet-complexity bounds]\label{lem:fc}
Let $Q$ be a $d$-polytope, $d\ge2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $L=(g_0,\dots,g_{n-1})$ be an order of $\V(Q)$. For $i\ge1$ let $e_i$ be the dimension of the intersection of the affine hulls of the facets that contain $g_i$ and at least one earlier vertex ($e_i=d$ if there is none). Then $\rho_X\le\sum_{i\ge1}e_i$. If $L$ is adjacent, then $e_i\le1$, with $e_i=0$ iff $g_i$ is redundant; so $\rho_X\le n-1-r(L)$.
\item Let $T^*=(F_0,\dots,F_{t-1})$ be an order of $\Fc(Q)$. For $i\ge1$ let $w_i$ be the dimension of the affine hull of the vertices of $F_i$ lying on earlier facets ($w_i=-1$ if there are none). Then $\rho_Y\le\sum_{i\ge1}(d-1-w_i)$. If $T^*$ is adjacent, each term is $0$ or $1$, and it is $0$ iff $F_i$ is redundant; so $\rho_Y\le t-1-r(T^*)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Two maximal cones $\sigma_v,\sigma_w$ of $\Sigma$ meet in the cone spanned by the $m_F$ with $F\ni v,w$. So a family $(u_v)$ defines an element $y\mapsto\langle u_v,y\rangle$ (on $\sigma_v$) of $\PL(\Sigma)=R(Q)$ iff $\langle m_F,u_v\rangle=\langle m_F,u_w\rangle$ whenever $v,w\in F$. Choose $u_{g_0}$ freely. Given the earlier vectors, $u_{g_i}$ must satisfy $\langle m_F,u_{g_i}\rangle=\langle m_F,u_{g_j}\rangle$ for every facet $F$ containing $g_i$ and an earlier $g_j$. The solutions form the empty set or a translate of the common kernel of these $m_F$. Its dimension is $e_i$, because the hyperplanes $\{\langle m_F,\cdot\rangle=h_Q(m_F)\}$ of these facets all pass through $g_i$. Hence $\dim R(Q)\le d+\sum_{i\ge1}e_i$. If $L$ is adjacent, $g_i$ has an earlier neighbour $w$. The facets through the edge $g_iw$ contain an earlier vertex, and their affine hulls meet in the line through $g_i$ and $w$. So $e_i\le1$, and $e_i=0$ is Definition~\ref{def:red}.

(b) $\Dep(S)^\perp$ consists of the restrictions to $S$ of affine functions. So $W:=\AD(Q)^\perp$ is the space of functions on $\V(Q)$ whose restriction to each $\V(F)$ is affine, and $\dim W=n-\dim\AD(Q)=\rho_Y+d$. Restrict $W$ to $S_i=\V(F_0)\cup\dots\cup\V(F_i)$. On $S_0$ there are at most $d$ parameters, the affine functions on $\aff F_0$. Passing from $S_{i-1}$ to $S_i$, the new values are those of an affine function on $\aff F_i$ that is prescribed on $\V(F_i)\cap S_{i-1}$. This set spans an affine space of dimension $w_i$, so the new values depend on at most $d-1-w_i$ parameters, and $\dim W\le d+\sum_{i\ge1}(d-1-w_i)$. If $T^*$ is adjacent, $F_i$ contains the vertices of a ridge shared with an earlier facet, so $w_i\ge d-2$; and $w_i=d-1$ is the definition of a redundant facet.
\end{proof}
For a reflexive pair $(P,Q)$, (a) and~(b) are \cite[Proposition~2.3]{He} for $X_P$ and for $Y_Q$, the latter combined with Eikelberg's formula: an order of $\V(Q)$ is a facet sequence of $P=Q^\circ$, and $e_i$ is the contribution $a_i$ of \cite{He} (with $a_i=\infty$ there when the earlier vertices span less than a ridge).

We use the following statements, which are proved in \S\ref{sec:toolproofs}.
\begin{enumerate}[label=(T\arabic*),leftmargin=*]
\item\label{T:book} \emph{Bookkeeping}. For an adjacent $T^*$ and a companion order $L$: $\Phi(Q)\ge\delta_0+\sum_{i\ge1}s_i$, where $\delta_0=r(L_0)-(d-2)$ and $s_i=r(L_i)+[F_i\text{ redundant}]-1\ge0$.
\item\label{T:red} \emph{Redundancy}. In an adjacent order, a vertex with two earlier neighbours is redundant. A vertex that is redundant inside a facet, for an order of its vertices whose earlier vertices are earlier in $L$, is redundant in $L$.
\item\label{T:apex} \emph{Total apexes}. If $F_0$, or an adjacent pair $F_0,F_1$, admits orderings with $\delta_0\ge\Phi(Q)$ (resp.\ $\delta_0+s_1\ge\Phi(Q)$), then every vertex outside $\V(F_0)$ (resp.\ $\V(F_0)\cup\V(F_1)$) is a total apex.
\item\label{T:A} \emph{One facet carries $\Phi$}. If $\delta(F)\ge\Phi(Q)$ for a facet $F$, then $\rho_X=1$, $\AD(Q)=\Dep(F)$, and every vertex off $F$ is a total apex.
\item\label{T:short} \emph{One short}. If $d\ge4$, $r(F)=|\V(F)|-2$ and $\delta(F)\ge\Phi(Q)-1$ for a facet $F$, then $\rho_X=1$.
\item\label{T:dense} \emph{Redundancy bounds}. A $D$-polytope $G$ ($D\ge2$) has $r(G)=|\V(G)|-2$ if $|\V(G)|\le2D-1$, and $r(G)\ge2D-3$ if $|\V(G)|\ge2D-1$. For a facet $F$ of $Q$: $\delta(F)=|\V(F)|-d$ if $|\V(F)|\le2d-3$, and $\delta(F)\ge d-3$ if $|\V(F)|\ge2d-3$.
\item\label{T:2d} \emph{Graphs}. If the graph of $Q$ is $2$-constructible, then $\rho_X=1$. A polytope of dimension $D\ge3$ with $2D$ vertices whose graph is not $2$-constructible is combinatorially $\Delta_{D-1}\times\Delta_1$.
\item\label{T:eff} \emph{Efficient $3$-polytopes} \cite[Proposition~4.4]{He}. A $3$-polytope with $r\le3$ has at most $5$ vertices or is a triangular prism.
\end{enumerate}

\subsection{The bound \texorpdfstring{$\Phi\ge d-2$}{Phi >= d-2}}\label{sec:engine}

\begin{definition}[capped prism]\label{def:cprism}
Let $d\ge3$. A $d$-polytope $Q$ is a \emph{capped $\Delta_{d-1}\times\Delta_1$-prism} if it has vertices $a_1,\dots,a_d,b_1,\dots,b_d$ such that
\begin{enumerate}[label=(\roman*)]
\item\label{it:belt} for $l=1,\dots,d$, $H_l:=\conv(a_i,b_i:i\ne l)$ is a facet of $Q$ that is combinatorially $\Delta_{d-2}\times\Delta_1$, with ends $\{a_i\}_{i\ne l}$ and $\{b_i\}_{i\ne l}$ and side edges $a_ib_i$ (the \emph{belt});
\item\label{it:simp} every other facet of $Q$ is a simplex;
\item\label{it:cap} $Q$ has a vertex other than the $a_i,b_i$.
\end{enumerate}
If \ref{it:belt} and \ref{it:simp} hold but not \ref{it:cap}, then $Q$ is combinatorially $\Delta_{d-1}\times\Delta_1$ (Proposition~\ref{prop:structure}); it is an \emph{uncapped} prism.
\end{definition}

\begin{theorem}\label{thm:engine}
Let $Q$ be a $d$-polytope, $d\ge4$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\rho_X\ge2$, then $\Phi(Q)\ge d-2$; equivalently, $\rho_X\le\dim\AD(Q)+3-d$.
\item If $\rho_X\ge2$ and $\Phi(Q)=d-2$, then $Q$ satisfies \ref{it:belt} and \ref{it:simp} of Definition~\ref{def:cprism}, $\rho_X=2$ and $\dim\AD(Q)=d-1$. Conversely, every $Q$ satisfying \ref{it:belt} and \ref{it:simp} has $\rho_X=2$ and $\Phi(Q)=d-2$.
\end{enumerate}
\end{theorem}

Part~(a) is proved below, the first statement of part~(b) in Appendix~\ref{app:b}, and the converse in Proposition~\ref{prop:belt}.

\begin{lemma}[greedy step]\label{lem:greedy}
Let $G$ be a $D$-polytope, $D\ge2$, with at most $2D-1$ vertices, and $A\subsetneq\V(G)$ with $|A|\ge2$. Then some vertex of $\V(G)\setminus A$ has two neighbours in $A$.
\end{lemma}
\begin{proof}
Put $s=|A|$ and $B=\V(G)\setminus A$; every vertex has at least $D$ neighbours. If $s\ge D+1$, then $|B|\le D-2$, and a vertex of $B$ has at most $D-3$ neighbours in $B$, hence at least $3$ in $A$. If $2\le s\le D$, each vertex of $A$ has at least $D-s+1$ neighbours in $B$. If no vertex of $B$ had two neighbours in $A$, then $s(D-s+1)\le|B|\le2D-1-s$, i.e.\ $s(D-s+2)\le2D-1$. This is false, since $s(D-s+2)-2D=(s-2)(D-s)\ge0$.
\end{proof}

\begin{proposition}[facet-size criterion]\label{prop:facetsize}
Let $Q$ be a $d$-polytope, $d\ge3$. If every facet of $Q$ has at most $2d-3$ vertices, then the graph of $Q$ is $2$-constructible, and $\rho_X=1$.
\end{proposition}
\begin{proof}
Take an adjacent facet sequence $F_0,F_1,\dots$ of $Q$. List the two ends of an edge of $F_0$. Then, facet by facet, as long as the current facet $F_i$ has unlisted vertices, list one that has two listed neighbours in the graph of $F_i$. Such a vertex exists by Lemma~\ref{lem:greedy}, applied to the $(d-1)$-polytope $F_i$ and its set $A$ of listed vertices. Here $|A|\ge2$: for $i=0$ by construction, and for $i\ge1$ because $A$ contains the vertices of a ridge shared with an earlier facet. Edges of $F_i$ are edges of $Q$. So every vertex after the second has two earlier neighbours, and \ref{T:2d} gives $\rho_X=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:engine}(a)]
Let $\rho_X\ge2$. By Proposition~\ref{prop:facetsize}, some facet $G$ has at least $2d-2$ vertices, so $\delta(G)\ge d-3$ by \ref{T:dense}. By \ref{T:A}, $\delta(G)\ge\Phi(Q)$ would force $\rho_X=1$. Hence $\Phi(Q)\ge\delta(G)+1\ge d-2$.
\end{proof}

\begin{corollary}[the conjecture for small $\rho_X$ and small $\Phi$]\label{cor:small}
Let $Q$ be a $d$-polytope, $d\ge4$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\rho_X\le2$, Conjecture~\ref{conj} holds for $Q$.
\item If $\Phi(Q)\le d-3$, then $\rho_X=1$. If $\Phi(Q)=d-2$, then $\rho_X\le2$, with $\rho_X=2$ only for capped or uncapped $\Delta_{d-1}\times\Delta_1$-prisms. In both cases Conjecture~\ref{conj} holds for $Q$.
\item For a normalised polar pair, $\varepsilon\le d-3$ implies $\rho_X=1$, and $\varepsilon=d-2$ implies $\rho_X\le2$. So $\rho_X\le1+\lfloor\varepsilon/(d-2)\rfloor$ whenever $\varepsilon\le d-2$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) For $\rho_X=1$ there is nothing to prove. For $\rho_X=2$, Theorem~\ref{thm:engine}(a) gives $\Phi(Q)\ge d-2=(d-2)(\rho_X-1)$, which is Proposition~\ref{prop:forms}(a). (b) If $\rho_X\ge2$ then $\Phi(Q)\ge d-2$ by Theorem~\ref{thm:engine}(a), so $\Phi(Q)\le d-3$ forces $\rho_X=1$. If $\Phi(Q)=d-2$ and $\rho_X\ge2$, then $\rho_X=2$ and $Q$ is a capped or uncapped prism by Theorem~\ref{thm:engine}(b). The conjecture then holds by (a). (c) is (b) with $\varepsilon=\Phi(Q)$.
\end{proof}

\begin{remark}[the role of the lattice]\label{rem:scope}
Apart from Theorem~\ref{thm:eps1}, no result of this section or of Appendix~\ref{app:b} uses a lattice. In particular Theorem~\ref{thm:engine} and Corollary~\ref{cor:small} hold for all polytopes and for all polar pairs in the sense of \S\ref{sec:picard}; the pairs in \cite{He} are reflexive.
\end{remark}

\subsection{Proofs of the tools}\label{sec:toolproofs}

This subsection proves \ref{T:book}--\ref{T:eff}. They are Lemmas~\ref{lem:book}, \ref{lem:red}, \ref{lem:apexes}, \ref{lem:onefacet}, \ref{lem:short}, \ref{lem:dense}, \ref{lem:graphs} and~\ref{lem:eff}, in this order.

\emph{Standard facts.} Let $G$ be a $D$-polytope. We use the following facts on polytopes \cite{Bro83,Grue03,Zie95}.
\begin{enumerate}[label=(S\arabic*),leftmargin=*]
\item\label{S:graph} The graph of $G$ is connected, and every vertex $g$ has at least $D$ neighbours. $G$ lies in $g+\operatorname{cone}\{w-g:\ gw\text{ an edge}\}$. Hence, for a linear function $\psi$, a vertex $g$ with $\psi(g)<\max_G\psi$ has a neighbour $w$ with $\psi(w)>\psi(g)$.
\item\label{S:face} Every face $G'$ is the intersection of the facets containing it, and the outer normals of these facets span a cone of dimension $D-\dim G'$. So the affine hulls of the facets containing $G'$ meet exactly in $\aff G'$. Two faces meet in a common face, and a ridge lies in exactly two facets.
\item\label{S:induced} The graph of a face $G'$ is the subgraph of the graph of $G$ induced on $\V(G')$. In particular the edges of a facet of $Q$ are edges of $Q$.
\item\label{S:apex} If $x$ is an apex of $G$, then $G=\pyr(G',x)$ with $G'=\conv(\V(G)\setminus x)$. The facet $G'$ is the only one missing $x$, the other facets are the $\pyr(R,x)$ with $R$ a facet of $G'$, and $x$ is joined by an edge to every other vertex. Hence every facet of $G$ either contains all apexes of $G$, or misses exactly one apex $x$ and equals $\conv(\V(G)\setminus x)$. If $x$ is not an apex, at least two facets miss $x$: if only one, $R$, did, every other vertex $w$ would lie on $R$ (the facets through $w$ do not all contain $x$, by \ref{S:face}), and $x\notin\aff R\supseteq\aff(\V(G)\setminus x)$. If every vertex of $G$ is an apex, $G$ is a simplex.
\item\label{S:polar} Let $0\in\operatorname{int}Q$. Then $F\mapsto s_F$ is a bijection from the facets of $Q$ to the vertices of $Q^\circ$. Two facets share a ridge iff the corresponding vertices span an edge of $Q^\circ$, and the facets containing a non-empty face $\Psi\ne Q$ correspond to the vertices of a non-empty proper face of $Q^\circ$.
\item\label{S:simple} A vertex with exactly $D$ neighbours lies in exactly $D$ facets. If every vertex has exactly $D$ neighbours, $G$ is simple; then every $D-1$ of the edges at a vertex lie in a unique facet, which contains no other edge at that vertex, and every face of $G$ is simple. For $D=3$ the facets at a vertex $g$ form a cycle, consecutive ones sharing an edge at $g$, and their number is the number of neighbours of $g$.
\item\label{S:sphere} For $D=3$, $\partial G$ is a $2$-sphere. The union of the facets containing a vertex $u$ is a closed disk, bounded by the cycle formed by their edges not containing $u$ (the \emph{link} of $u$). The union of two facets sharing an edge is a closed disk. In both cases the union of the remaining facets is a closed disk with the same boundary (Schoenflies).
\end{enumerate}

\begin{lemma}[{connectivity; Br{\o}ndsted \cite{Bro83}; \cite[Lemma~2.4]{He}}]\label{lem:conn}
Let $G$ be a polytope and $\Psi$ a non-empty proper face. Then the subgraph of the graph of $G$ induced on $\V(G)\setminus\V(\Psi)$ is connected. Dually, let $Q$ be a $d$-polytope, $d\ge2$, and $\Psi\ne Q$ a non-empty face. Then the facets of $Q$ not containing $\Psi$ are connected through ridges: any two are joined by a sequence of such facets, consecutive ones sharing a ridge. The same holds for all facets of $Q$. Consequently, an adjacent sequence of some facets of such a family extends to an adjacent sequence of the whole family.
\end{lemma}
\begin{proof}
Write $\Psi=\{x\in G:\psi(x)=\min_G\psi\}$ with $\psi$ linear and not constant on $G$. From a vertex $w\notin\Psi$, \ref{S:graph} gives a path along which $\psi$ increases, ending in the face $M$ on which $\psi$ is maximal. The path avoids $\Psi$, and so does $M$, whose graph is connected by \ref{S:graph} and \ref{S:induced}. So all vertices off $\Psi$ are joined to $M$ off $\Psi$. For the dual statement translate $Q$ so that $0\in\operatorname{int}Q$ and apply the first statement to $Q^\circ$ and the face corresponding to $\Psi$ \ref{S:polar}. For all facets use that the graph of $Q^\circ$ is connected. For the last sentence, append facets of the family one at a time, each sharing a ridge with a facet already listed.
\end{proof}

\begin{lemma}[redundancy; \ref{T:red}]\label{lem:red}
Let $G$ be a $D$-polytope, $D\ge2$. For a vertex $g$ and a set $E\subseteq\V(G)\setminus\{g\}$, call $g$ \emph{redundant over $E$} if the affine hulls of the facets of $G$ that contain $g$ and a vertex of $E$ meet only in $g$. So in an order of $\V(G)$, $v_i$ ($i\ge1$) is redundant in the sense of Definition~\ref{def:red} iff it is redundant over $\{v_0,\dots,v_{i-1}\}$, and redundancy over $E$ implies redundancy over every $E'\supseteq E$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $g$ has two neighbours in $E$, it is redundant over $E$.
\item Let $D\ge3$, let $H$ be a facet of $G$ and $g\in\V(H)$. If $g$ is redundant over $E\cap\V(H)$ as a vertex of the $(D-1)$-polytope $H$, then $g$ is redundant over $E$ as a vertex of $G$.
\item In an adjacent order the second vertex is not redundant; so $r(G)\le|\V(G)|-2$. Moreover $r(G)\ge D-1$.
\item Let $Q$ be a $d$-polytope, $d\ge3$, and $T^*=(F_0,F_1,\dots)$ an adjacent facet sequence. If $F_i$, $i\ge1$, is not redundant, then the vertices of $F_i$ lying on earlier facets are exactly the vertices of a ridge $\tau=F_i\cap F_j$ with $j<i$, and $N_i\ne\emptyset$. If $N_i=\emptyset$, then $F_i$ is redundant.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $w\ne w'$ be neighbours of $g$ in $E$. The facets containing the edge $gw$ contain $g$ and $w$, and by \ref{S:face} their affine hulls meet in the line through $g$ and $w$; likewise for $w'$. These two lines meet only in $g$. Otherwise $g,w,w'$ would be collinear: either $g$ would lie between $w$ and $w'$ and not be a vertex, or $w$ or $w'$ would lie in the relative interior of the edge $gw'$ or $gw$, which contains no vertex.

(b) Let $R$ be a facet of $H$ containing $g$ and a vertex of $E$. It is a ridge of $G$, so it lies in a second facet $G_R$, and $\aff R=\aff H\cap\aff G_R$ \ref{S:face}. Both $H$ and $G_R$ contain $g$ and a vertex of $E$. So the affine hulls of the facets of $G$ that contain $g$ and a vertex of $E$ meet in a subset of $\aff H\cap\bigcap_R\aff G_R=\bigcap_R\aff R=\{g\}$.

(c) The only earlier vertex of $v_1$ is its neighbour $v_0$. The facets containing both contain the edge $v_0v_1$, and their affine hulls meet in a line. For the lower bound we induct on $D$. A polygon listed in cyclic order has its last vertex redundant by (a). For $D\ge3$ take a facet $H$ and an adjacent order of $\V(H)$ with $r(H)\ge D-2$ redundant vertices, which remain redundant in $G$ by (b). Continue with the vertices off $H$, each after a neighbour \ref{S:graph}. The last vertex has all its neighbours earlier, at least $D\ge2$ of them, and is redundant by (a).

(d) $F_i$ shares a ridge $\tau$ with some $F_j$, $j<i$, so the vertices of $\tau$ lie on earlier facets. If the vertices of $F_i$ lying on earlier facets do not span $\aff F_i$, they lie in a hyperplane of $\aff F_i$ containing $\aff\tau$, that is, in $\aff\tau\cap F_i=\tau$. Then they are the vertices of $\tau$, and the vertices of $F_i$ off $\tau$ are new. If $N_i=\emptyset$, all vertices of $F_i$ lie on earlier facets and span $\aff F_i$.
\end{proof}

\begin{lemma}[graphs; \ref{T:2d}]\label{lem:graphs}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the graph of a $D$-polytope $G$, $D\ge2$, is $2$-constructible, then $r(G)=|\V(G)|-2$. If the graph of a $d$-polytope $Q$ is $2$-constructible, then $\rho_X=1$.
\item A $D$-polytope $G$, $D\ge3$, with $2D$ vertices whose graph is not $2$-constructible is combinatorially $\Delta_{D-1}\times\Delta_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A $2$-constructible order is adjacent, and every vertex after the second is redundant by Lemma~\ref{lem:red}(a). So $r(G)=|\V(G)|-2$ by Lemma~\ref{lem:red}(c). For $G=Q$, Lemma~\ref{lem:fc}(a) gives $\rho_X\le n-1-(n-2)=1$.

(b) All degrees are at least $D$ \ref{S:graph}.

\emph{Case 1: the graph has a triangle $pqs$.} Starting from $S=\{p,q\}$, add vertices with two neighbours in $S$ as long as possible. Then $s\in S$, so $|S|\ge3$, and $T=\V(G)\setminus S$ is non-empty, since otherwise the order of addition would be $2$-constructible. Each vertex of $T$ has at most one neighbour in $S$. If $|S|\ge D+1$, then $|T|\le D-1$, and a vertex of $T$ has at most $D-2$ neighbours in $T$, hence two in $S$. So $3\le|S|\le D$. Each vertex of $S$ has at least $D-|S|+1$ neighbours in $T$, and each vertex of $T$ has at most one in $S$, so $|S|(D-|S|+1)\le|T|=2D-|S|$, i.e.\ $|S|(D-|S|+2)\le2D$. As $|S|(D-|S|+2)-2D=(|S|-2)(D-|S|)$, this forces $|S|=D$, with equality throughout: $S$ spans a complete graph, every vertex of $S$ has degree $D$ and exactly one neighbour in $T$, and the edges between $S$ and $T$ form a perfect matching. Then every vertex of $T$ has at least $D-1$ neighbours in $T$, which has $D$ elements. So the graph consists of complete graphs on $S=\{a_1,\dots,a_D\}$ and on $T=\{b_1,\dots,b_D\}$ and the matching $a_ib_i$, and all degrees are $D$.

By \ref{S:simple}, $G$ is simple, and each facet is a simple $(D-1)$-polytope whose graph is a $(D-1)$-regular induced subgraph \ref{S:induced}. At $a_i$, the facet not containing the edge $a_ib_i$ contains $S$. If it contained some $b_k$, then $a_k$ would have $D$ neighbours in it. So it is $\conv S$. The facet not containing the edge $a_ia_l$ ($l\ne i$) contains $b_i$ and the $a_j$ with $j\ne l$, but not $a_l$, as its graph is induced. Each $a_j$, $j\ne l$, has $D-2$ neighbours in $S\setminus\{a_l\}$, so its remaining neighbour in the facet is $b_j$. If $b_l$ were in the facet, then $b_j$ ($j\ne l$) would have $D$ neighbours there. So the facet is $\conv(\V(G)\setminus\{a_l,b_l\})$. By symmetry the facets through $b_i$ are $\conv T$ and the same sets. Hence the facets of $G$ are $\conv S$, $\conv T$ and the $\conv(\V(G)\setminus\{a_l,b_l\})$, $l=1,\dots,D$. These are the vertex--facet incidences of $\Delta_{D-1}\times\Delta_1$, and they determine the face lattice.

\emph{Case 2: the graph has no triangle.} By Mantel's theorem it has at most $D^2$ edges, and minimum degree $D$ gives at least $D^2$. So it is the complete bipartite graph $K_{D,D}$, and $G$ is simple. The graph of a facet is a $(D-1)$-regular induced subgraph of $K_{D,D}$, hence $K_{D-1,D-1}$, and the facet is simple. Descending, $G$ has a $3$-face with graph $K_{3,3}$. This graph is not planar, but graphs of $3$-polytopes are. So Case~2 does not occur.
\end{proof}

\begin{remark}[redundancy and redrawings]\label{rem:redrawdet}
Redundancy has a direct meaning for redrawings. Let $g$ have neighbours $w\ne w'$. For a redrawing $u$, the vector $u_g$ lies on the lines $u_w+\R(g-w)$ and $u_{w'}+\R(g-w')$, which are not parallel. So $u_g$ is determined by $u_w$ and $u_{w'}$. Along a $2$-constructible order a redrawing is therefore determined by $u_{g_0}\in\R^d$ and $u_{g_1}\in u_{g_0}+\R(g_1-g_0)$, and $\dim R(Q)\le d+1$. This proves $\rho_X=1$ in Lemma~\ref{lem:graphs}(a) without Lemma~\ref{lem:fc}. Kallay's criterion for geometric graphs \cite{Kal82} rests on the same mechanism. Lemma~\ref{lem:fc}(a) refines this argument: $e_i$ bounds the number of new parameters at $g_i$, and in an adjacent order it is $0$ exactly when $g_i$ is redundant. The first two vertices of a $2$-constructible order have to be adjacent. For example, in the order $a_1,b_2,a_2,b_1,a_3,b_3,\dots$ of $\Delta_{d-1}\times\Delta_1$ every vertex after the second has two earlier neighbours, but $a_1b_2$ is not an edge. Given $u_{a_1}$, the vector $u_{b_2}$ ranges over a plane, and $\dim R(Q)=d+2$.
\end{remark}

\begin{lemma}[bookkeeping; \ref{T:book}]\label{lem:book}
Let $Q$ be a $d$-polytope, $d\ge3$, $T^*=(F_0,\dots,F_{t-1})$ an adjacent facet sequence and $L=(L_0,L_1,\dots)$ a companion vertex order. Then
\[
\Phi(Q)\ \ge\ r(T^*)+r(L)-(t+d-3)\ =\ \delta_0+\sum_{i\ge1}s_i ,
\]
with $\delta_0$ and $s_i$ as in \ref{T:book}. Every $s_i\ge0$, and $s_i=0$ if $N_i=\emptyset$. If $r(F_0)$ vertices of $L_0$ are redundant in $F_0$ for the order $L_0$, then $\delta_0\ge\delta(F_0)\ge0$. In particular $\Phi(Q)\ge\delta(F)\ge0$ for every facet $F$.
\end{lemma}
\begin{proof}
The argument follows the proof of \cite[Theorem~1.1]{HeR}; companion orders are adapted from the companion sequences of \cite[\S5.1]{He}.

Companion orders exist: the graph of $F_0$ is connected, and for $i\ge1$ the facet $F_i$ contains earlier vertices, those of a ridge shared with an earlier facet, so its new vertices can be listed each after a neighbour in $F_i$ by \ref{S:graph} and \ref{S:induced}. So $L$ is adjacent, and Lemma~\ref{lem:fc} gives $\rho_X\le n-1-r(L)$ and $\rho_Y\le t-1-r(T^*)$. Substituting these into $\Phi(Q)=n-d+1-\rho_X-\rho_Y$ gives the inequality. Each vertex lies in exactly one block, so $r(L)=\sum_{i\ge0}r(L_i)$; also $r(T^*)=\sum_{i\ge1}[F_i\text{ redundant}]$ and $t-1=\sum_{i\ge1}1$. Regrouping gives $\delta_0+\sum_{i\ge1}s_i$.

If $N_i=\emptyset$, then $F_i$ is redundant by Lemma~\ref{lem:red}(d), and $s_i=0$. Otherwise the last vertex of $L_i$ has all its neighbours in $F_i$ earlier, at least $d-1\ge2$ of them, so it is redundant by Lemma~\ref{lem:red}(a). Then $r(L_i)\ge1$ and $s_i\ge0$. A vertex of $L_0$ that is redundant in $F_0$ for the order $L_0$ is redundant in $L$ by Lemma~\ref{lem:red}(b), since its earlier vertices in $L$ are those in $L_0$. So $r(L_0)\ge r(F_0)\ge d-2$, by Lemma~\ref{lem:red}(c) for the $(d-1)$-polytope $F_0$. Finally, every facet starts an adjacent facet sequence (Lemma~\ref{lem:conn}).
\end{proof}

\begin{lemma}[the last vertex]\label{lem:last}
Let $Q$ be a $d$-polytope, $d\ge3$, $v$ a vertex and $K$ a facet of which $v$ is not an apex. Let $T_1^*$ be an adjacent sequence of all facets not containing $v$ (Lemma~\ref{lem:conn}), with companion blocks. Then $T_1^*$, followed by $K$ and then by the other facets containing $v$ in a suitable order, is an adjacent facet sequence. In every companion order extending the given blocks, $s_K=1$ and $s_i=0$ for every facet after $K$. Hence
\[
\Phi(Q)\ \ge\ \delta_0+\sum_{F_i\in T_1^*,\ i\ge1}s_i+1 .
\]
\end{lemma}
\begin{proof}
By \ref{S:apex}, at least two facets $R_1,R_2$ of $K$ miss $v$. Each is a ridge of $Q$, and the other facet $K_j$ through $R_j$ satisfies $K_j\cap K=R_j\not\ni v$, so $K_j$ lies in $T_1^*$. Hence $K$ shares a ridge with an earlier facet, and its vertices on earlier facets include those of $R_1$ and $R_2$. These span $\aff K$, since a hyperplane of $\aff K$ containing $\aff R_1$ and $\aff R_2$ would equal both. So $K$ is redundant. Every vertex $w\ne v$ lies on a facet missing $v$, because $\{w\}$ is the intersection of the facets containing $w$ \ref{S:face}. So $N_K=\{v\}$. All neighbours of $v$, at least $d\ge2$, are earlier, so $v$ is redundant by Lemma~\ref{lem:red}(a), and $s_K=1+1-1=1$. The remaining facets can be appended one at a time, each sharing a ridge with a facet already listed (Lemma~\ref{lem:conn}). They have no new vertices, so $s_i=0$ (Lemma~\ref{lem:book}). The inequality is Lemma~\ref{lem:book}.
\end{proof}

\begin{lemma}[total apexes; \ref{T:apex}]\label{lem:apexes}
Let $Q$ be a $d$-polytope, $d\ge3$, and let $F_0,\dots,F_k$ ($k\ge0$) be an adjacent sequence of facets, with companion blocks $L_0,\dots,L_k$, such that $\delta_0+\sum_{i=1}^ks_i\ge\Phi(Q)$. Then every vertex of $Q$ outside $\V(F_0)\cup\dots\cup\V(F_k)$ is a total apex. \ref{T:apex} is the case $k\le1$.
\end{lemma}
\begin{proof}
Suppose $v$ is a vertex outside these facets and a non-apex vertex of some facet $K$. None of $F_0,\dots,F_k$ contains $v$. By Lemma~\ref{lem:conn} the sequence extends to an adjacent sequence $T_1^*$ of all facets not containing $v$, and the blocks extend to companion blocks. This does not change $\delta_0,s_1,\dots,s_k$, which depend only on the facets and vertices listed before. As $s_i\ge0$ for the other facets of $T_1^*$ (Lemma~\ref{lem:book}), Lemma~\ref{lem:last} gives $\Phi(Q)\ge\delta_0+\sum_{i=1}^ks_i+1\ge\Phi(Q)+1$, a contradiction.
\end{proof}

\begin{lemma}[total apexes off one facet]\label{lem:offF}
Let $Q$ be a $d$-polytope, $d\ge3$, and $F$ a facet such that every vertex of $Q$ off $F$ is a total apex. Then the graph of $Q$ is $2$-constructible, $\rho_X=1$, and $\AD(Q)=\Dep(F)$.
\end{lemma}
\begin{proof}
For a facet $G\ne F$ let $X_G=\V(G)\setminus\V(F)$. It is non-empty, as $G\not\subseteq F$, and consists of apexes of $G$. So $\Dep(G)$ is supported on $\V(G)\cap\V(F)$ and lies in $\Dep(F)$; hence $\AD(Q)=\Dep(F)$. By \ref{S:apex}, every facet of $G$ either contains $X_G$ or equals $\conv(\V(G)\setminus x)$ for some $x\in X_G$, and every $x\in X_G$ is joined to all other vertices of $G$.

Let $G_0,G_1,\dots$ be an adjacent sequence of the facets other than $F$ (Lemma~\ref{lem:conn}); every vertex lies on one of them. We list the vertices facet by facet. In $G_0$, list some $x\in X_{G_0}$, then the vertices of the face $G_0\cap F$ by breadth-first search in its graph, then the rest of $X_{G_0}$. For $i\ge1$, $G_i$ shares a ridge $R$ with an earlier $G_j$, and the at least $d-1\ge2$ vertices of $R$ are listed. If $R=\conv(\V(G_i)\setminus x)$ with $x\in X_{G_i}$, the only possible new vertex is $x$, which is joined to all vertices of $R$. Otherwise $R\supseteq X_{G_i}$; the new vertices lie in $G_i\cap F$, and each is joined to every vertex of $X_{G_i}$, all of which are listed. If $|X_{G_i}|\ge2$, list them in any order. If $X_{G_i}=\{x\}$, then $G_i=\pyr(G_i\cap F,x)$ and $R=\pyr(\beta,x)$ for a facet $\beta$ of $G_i\cap F$, which has dimension $d-2\ge1$; list the new vertices by breadth-first search in the graph of $G_i\cap F$, starting from the listed vertices of $\beta$. In the resulting order the first two vertices are adjacent, and every later vertex has two earlier neighbours \ref{S:induced}. So the graph is $2$-constructible, and $\rho_X=1$ by Lemma~\ref{lem:graphs}(a).
\end{proof}

\begin{lemma}[one facet carries $\Phi$; \ref{T:A}]\label{lem:onefacet}
Let $Q$ be a $d$-polytope, $d\ge3$, and $F$ a facet with $\delta(F)\ge\Phi(Q)$. Then every vertex off $F$ is a total apex, $\rho_X=1$, and $\AD(Q)=\Dep(F)$.
\end{lemma}
\begin{proof}
Start an adjacent facet sequence with $F_0=F$ (Lemma~\ref{lem:conn}), and let $L_0$ have $r(F)$ vertices redundant in $F$. Then $\delta_0\ge\delta(F)\ge\Phi(Q)$ by Lemma~\ref{lem:book}, and Lemma~\ref{lem:apexes} with $k=0$ gives the first claim. Lemma~\ref{lem:offF} gives the others.
\end{proof}
Since also $\Phi(Q)\ge\delta(F)$ (Lemma~\ref{lem:book}), the hypothesis forces $\delta(F)=\Phi(Q)$.

\begin{corollary}[Picard stage zero]\label{cor:stage0}
Let $Q$ be a $d$-polytope, $d\ge3$. Then $\Phi(Q)\ge0$, with equality if and only if $Q$ is simplicial; in that case $\rho_X=1$ and $\AD(Q)=0$. A polar pair $(Q,Q^\circ)$ has Picard stage $\varepsilon=0$ if and only if $Q$ is simplicial or simple. Conjecture~\ref{conj} holds whenever $\Phi(Q)=0$.
\end{corollary}
\begin{proof}
$\Phi(Q)\ge0$ by Lemma~\ref{lem:book}. If $Q$ is simplicial, then $\AD(Q)=0$, and every facet has $d\le2d-3$ vertices, so $\rho_X=1$ by Proposition~\ref{prop:facetsize}; thus $\Phi(Q)=0$. Otherwise some facet $K$ is not a simplex, so it has a non-apex vertex $v$ \ref{S:apex}. An adjacent sequence of the facets not containing $v$, with $\delta_0\ge0$ (Lemma~\ref{lem:book}), and Lemma~\ref{lem:last} give $\Phi(Q)\ge1$. For the pair, $\varepsilon=\min(\Phi(Q),\Phi(Q^\circ))$ (\S\ref{sec:picard}), and $Q^\circ$ is simplicial iff $Q$ is simple.
\end{proof}
For reflexive pairs, the statements on $\varepsilon$ are \cite[Theorem~1.1]{HeR}. For $d=3$, Proposition~\ref{prop:d3small} describes the next case, $\Phi(Q)=1$.

\begin{lemma}[entering through a facet]\label{lem:enter}
Let $G$ be a $D$-polytope, $D\ge3$, $H$ a facet and $O=\V(G)\setminus\V(H)$, with $|O|\ge2$. Then $O$ can be listed after $\V(H)$, each vertex after a neighbour, so that at least two vertices of $O$ have two neighbours listed before them.
\end{lemma}
\begin{proof}
Every vertex of $H$ has a neighbour in $O$; otherwise all edges at it lie in $H$, and $G\subseteq\aff H$ by \ref{S:graph}. The subgraph induced on $O$ is connected (Lemma~\ref{lem:conn}), and all degrees are at least $D\ge3$. In each case below, the vertices of $O$ not yet listed are added by breadth-first search from those already listed. The last vertex of $O$ then has all its neighbours listed before it.
\begin{itemize}[leftmargin=*]
\item Some $g\in O$ has two neighbours in $H$. List $g$ first. Then $g$ and the last vertex, which is not $g$, qualify.
\item Otherwise distinct vertices of $H$ have distinct neighbours in $O$, so the set $O_1$ of vertices of $O$ with a neighbour in $H$ has $|O_1|\ge|\V(H)|\ge D\ge3$. If two vertices $g_1,g_2\in O_1$ are adjacent, list $g_1,g_2$ first; then $g_2$ and the last vertex qualify. If $O_1$ is independent, take $g_1,g_3\in O_1$ at minimal distance in the graph induced on $O$, and list $g_1$, the inner vertices of a shortest path, and $g_3$. The inner vertices are not in $O_1$. So $g_3$ qualifies, and so does the last vertex, which comes after a third vertex of $O_1$.\qedhere
\end{itemize}
\end{proof}

\begin{lemma}[one short; \ref{T:short}]\label{lem:short}
Let $Q$ be a $d$-polytope, $d\ge4$, and $F$ a facet with $r(F)=|\V(F)|-2$ and $\delta(F)\ge\Phi(Q)-1$. Then $\rho_X=1$.
\end{lemma}
\begin{proof}
If every vertex off $F$ is a total apex, Lemma~\ref{lem:offF} applies. Otherwise let $v\notin F$ be a non-apex vertex of a facet $K$. Take an adjacent sequence $T_1^*$ of the facets not containing $v$, starting with $F$, then $K$, then the rest (Lemmas~\ref{lem:conn} and~\ref{lem:last}). Let all vertices of $L_0$ from the third on be redundant in $F$, which is possible as $r(F)=|\V(F)|-2$. For $i\ge1$, if $F_i$ is not redundant and $|N_i|\ge2$, then by Lemma~\ref{lem:red}(d) its earlier vertices are those of a ridge $\tau$, a facet of the $(d-1)$-polytope $F_i$, and $d-1\ge3$. Order $N_i=\V(F_i)\setminus\V(\tau)$ as in Lemma~\ref{lem:enter}, so that two of its vertices are redundant (Lemma~\ref{lem:red}(a)). Choose the other blocks arbitrarily. By Lemmas~\ref{lem:last} and~\ref{lem:book},
\[
\Phi(Q)\ \ge\ \delta(F)+\sum_{F_i\in T_1^*,\,i\ge1}s_i+1\ \ge\ \Phi(Q)+\sum_{F_i\in T_1^*,\,i\ge1}s_i ,
\]
so $s_i=0$ for these $F_i$. A redundant $F_i$ with a new vertex would have $r(L_i)\ge1$ (proof of Lemma~\ref{lem:book}) and $s_i\ge1$, so redundant steps add no vertex. A non-redundant step adds at least one vertex (Lemma~\ref{lem:red}(d)), but not two, since then $r(L_i)\ge2$ and $s_i\ge1$. Its single new vertex is redundant (proof of Lemma~\ref{lem:book}). The block of $K$ is $\{v\}$, with $v$ redundant, and later facets add nothing. So every vertex of $L$ after the second is redundant, $r(L)=n-2$, and $\rho_X\le1$ by Lemma~\ref{lem:fc}(a).
\end{proof}

\begin{lemma}[redundancy bounds; \ref{T:dense}]\label{lem:dense}
Let $G$ be a $D$-polytope, $D\ge2$, with $m$ vertices.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $m\le2D-1$, the graph of $G$ is $2$-constructible and $r(G)=m-2$.
\item If $m\ge2D-1$, then $r(G)\ge2D-3$.
\end{enumerate}
So a facet $F$ of a $d$-polytope, $d\ge3$, has $\delta(F)=|\V(F)|-d$ if $|\V(F)|\le2d-3$, and $\delta(F)\ge d-3$ if $|\V(F)|\ge2d-3$.
\end{lemma}
\begin{proof}
(a) List the ends of an edge and then, as long as possible, a vertex with two listed neighbours. By Lemma~\ref{lem:greedy} this lists every vertex, and Lemma~\ref{lem:graphs}(a) gives $r(G)=m-2$.

(b) Induction on $D$. A polygon has $r\ge1$ by Lemma~\ref{lem:red}(c). Let $D\ge3$, let $H$ be a facet with the largest number $h$ of vertices, and $O=\V(G)\setminus\V(H)$.
\begin{itemize}[leftmargin=*]
\item If $|O|=1$, then $G=\pyr(H,x)$. List $x$, and then $\V(H)$ by breadth-first search in the graph of $H$. Every vertex after the second is joined to $x$ and to an earlier vertex of $H$, so $r(G)=m-2\ge2D-3$.
\item If $|O|\ge2$ and $h\ge2D-3=2(D-1)-1$, then $r(H)\ge2D-5$ by induction. List $\V(H)$ with $r(H)$ redundant vertices, which stay redundant in $G$ (Lemma~\ref{lem:red}(b)). Then list $O$ as in Lemma~\ref{lem:enter}, which adds two redundant vertices (Lemma~\ref{lem:red}(a)). So $r(G)\ge2D-3$.
\item If $h\le2D-4$, every facet has at most $2(D-1)-1$ vertices, and the construction in the proof of Proposition~\ref{prop:facetsize}, applied to $G$, gives a $2$-constructible order. So $r(G)=m-2\ge2D-3$ by Lemma~\ref{lem:graphs}(a).
\end{itemize}
For a facet $F$ of a $d$-polytope take $D=d-1$, so that $2D-1=2d-3$, $2D-3=2d-5$ and $\delta(F)=r(F)-(d-2)$.
\end{proof}

\begin{example}[bookkeeping along a belt]\label{ex:belt}
Let $Q$ satisfy \ref{it:belt} of Definition~\ref{def:cprism}, $d\ge3$. The facet $H_1\cong\Delta_{d-2}\times\Delta_1$ has $2d-2$ vertices, so $r(H_1)\ge2d-5$ by Lemma~\ref{lem:dense}(b), and $\delta(H_1)\ge d-3$. Start an adjacent sequence with $H_1$, ordered with $r(H_1)$ redundant vertices, and enter $H_2$ through the ridge $H_1\cap H_2=\conv(a_i,b_i:i\ge3)$. This step is not redundant and adds $a_1$ and $b_1$. For $j\ne1$, the vertex $a_1$ is joined to $a_j$ by an edge of the end of $H_l$, $l\notin\{1,j\}$, and $a_2,\dots,a_d$ are earlier. So $a_1$ has $d-1\ge2$ earlier neighbours, and so has $b_1$. Both are redundant, $s_1=1$, and $\Phi(Q)\ge d-2$ by Lemma~\ref{lem:book}. By Proposition~\ref{prop:belt}, equality holds if \ref{it:simp} holds as well.
\end{example}

\begin{lemma}[efficient $3$-polytopes; \ref{T:eff}]\label{lem:eff}
A $3$-polytope $G$ with $r(G)\le3$ and at least $6$ vertices is combinatorially a triangular prism.
\end{lemma}
\begin{proof}
The argument follows \cite[Lemma~4.3 and Proposition~4.4]{He}. Let $m=|\V(G)|\ge6$. For a facet $H$ put $O_H=\V(G)\setminus\V(H)$. As in the proof of Lemma~\ref{lem:enter}, every vertex of $H$ has a neighbour in $O_H$, and $O_H$ induces a connected subgraph.

(1) \emph{Every facet has at most four vertices, and every vertex of a quadrilateral facet $H$ has degree $3$.} List $O_H$ by breadth-first search, then a vertex $h_1$ of $H$, then the other vertices of $H$ in cyclic order $h_2,h_3,\dots$. Every $h_j$, $j\ge2$, has two earlier neighbours, $h_{j-1}$ and one in $O_H$, so $r(G)\ge|\V(H)|-1$. If $|\V(H)|=4$ and some vertex of $H$ has two neighbours in $O_H$, take it as $h_1$; then $r(G)\ge4$.

(2) \emph{Some facet $H$ is a quadrilateral.} Otherwise $G$ is simplicial, its graph is $2$-constructible by Proposition~\ref{prop:facetsize} (with $d=3$), and $r(G)=m-2\ge4$ by Lemma~\ref{lem:graphs}(a).

(3) \emph{Every facet $G'\ne H$ meets $H$ in an edge.} If $G'\cap H=\emptyset$, list $\V(G')$ in cyclic order, then the rest of $O_H$ by breadth-first search, then $\V(H)$ in cyclic order. The last vertex of $G'$ and three vertices of $H$ have two earlier neighbours, so $r(G)\ge4$. If $G'\cap H=\{v\}$, then $v$ has degree $3$ by (1), so it lies on exactly three facets \ref{S:simple}: $H$ and the facets across the two edges of $H$ at $v$, which are distinct because two facets meet in at most an edge. $G'$ is one of the latter and contains an edge of $H$, a contradiction.

(4) \emph{Conclusion.} By (3) the facets other than $H$ correspond to the four edges of $H$, so $G$ has $5$ facets. By Euler's formula $G$ has $m+3$ edges, and $2(m+3)\ge3m$ gives $m\le6$. So $m=6$, all degrees are $3$, and the facets other than $H$ have $2\cdot9-4=14$ vertices in total: two of them are quadrilaterals and two are triangles. Let $x,y$ be the two vertices off $H$. Each lies on three facets other than $H$, and by (3) a quadrilateral other than $H$ contains two vertices off $H$ and a triangle one. So both quadrilaterals contain $x$ and $y$. They meet in at most an edge, so they lie across opposite edges $h_1h_2$, $h_3h_4$ of $H=h_1h_2h_3h_4$. The triangles are $h_2h_3z$ and $h_4h_1z'$ with $\{z,z'\}=\{x,y\}$, since $x$ lies on exactly one triangle. These are the vertex--facet incidences of a triangular prism.
\end{proof}

\begin{remark}[sharpness of the tools]\label{rem:sharp}
\begin{enumerate}[leftmargin=*]
\item Lemma~\ref{lem:onefacet} fails if only $\delta(F)\ge\Phi(Q)-1$. In a capped or uncapped $\Delta_{d-1}\times\Delta_1$-prism, $d\ge4$, a belt facet has $\delta=d-3$ (Lemma~\ref{lem:rigid}), while $\Phi(Q)=d-2$ and $\rho_X=2$ (Proposition~\ref{prop:belt}).
\item In Lemma~\ref{lem:short} the hypothesis $r(F)=|\V(F)|-2$ is needed, for the same reason: those belt facets have $r=|\V|-3$. The hypothesis $d\ge4$ is needed too. The triangular prism has $\Phi=1$ and $\rho_X=2$, and its triangles have $r=1=|\V|-2$ and $\delta=0=\Phi-1$. The proof uses $d\ge4$ only through Lemma~\ref{lem:enter}: a quadrilateral entered through an edge brings two new vertices, and only the second need be redundant.
\item The bound of Lemma~\ref{lem:dense}(b) is attained for $m=2D-1$ by every $D$-polytope, by (a), and for $m=2D$ by $\Delta_{D-1}\times\Delta_1$ (Lemma~\ref{lem:rigid}). Lemma~\ref{lem:rigid} shows that the prism is the only polytope with at least $2D$ vertices that attains it.
\end{enumerate}
\end{remark}

\begin{remark}[indecomposability]\label{rem:indec}
As $\rho_X=1$ exactly when $Q$ is indecomposable (\S\ref{sec:redraw}), several of these statements are results on Minkowski decomposability. Lemma~\ref{lem:dense}(a) for $G=Q$, with Lemma~\ref{lem:graphs}, says that a $d$-polytope with at most $2d-1$ vertices is indecomposable, and that one with $2d$ vertices is indecomposable unless it is combinatorially $\Delta_{d-1}\times\Delta_1$. Both facts are in Przes{\l}awski--Yost \cite[Theorem~9 and the remark before it]{PY16}. By Theorem~\ref{thm:engine}, for $d\ge4$ a $d$-polytope with $\dim\AD(Q)\le d-2$ is indecomposable, and one with $\dim\AD(Q)=d-1$ is indecomposable unless it is a capped or uncapped $\Delta_{d-1}\times\Delta_1$-prism. Lemma~\ref{lem:offF} contains the fact that pyramids are indecomposable.
\end{remark}

\subsection{Dimension three, \texorpdfstring{$\Phi\le1$}{Phi <= 1}}\label{sec:eps1}
This subsection describes the $3$-polytopes with $\Phi(Q)\le1$. The description is used in Corollary~\ref{cor:d3eq}(b). For reflexive pairs with $\varepsilon=1$ it is due to He.

\begin{theorem}[{\cite[Theorem~1.2]{He}}]\label{thm:eps1}
Let $(P,Q)$ be a polar pair of reflexive $d$-polytopes, $d\ge3$, with $Q$ normalised and $\varepsilon(P,Q)=1$. Then either $\dim\AD(Q)=1$, or $d=3$, $\dim\AD(Q)=2$ and $Q$ is combinatorially a triangular prism capped with tetrahedra on one or both ends. In particular $\rho_X=2$ for the capped prisms and $\rho_X=1$ otherwise.
\end{theorem}

Proposition~\ref{prop:d3small} extends the case $d=3$ to all $3$-polytopes. Its proof follows \cite[\S5.4]{He}, where the lattice is used only to describe the caps, and it rests on a planar crossing argument.

\begin{lemma}[{crossing; \cite[Lemma~5.4]{He}}]\label{lem:cross}
Let $Q$ be a $3$-polytope and $E\subseteq\partial Q$ a closed disk that is a union of facets. Let $a,b,c,d$ be distinct vertices on $\partial E$, in this cyclic order, and $F,F'\subseteq E$ facets with $a,c\in F$ and $b,d\in F'$. Then $F=F'$, and $[a,c]$ and $[b,d]$ are diagonals of $F$.
\end{lemma}
\begin{proof}
Put $\alpha=[a,c]\subseteq F$ and $\beta=[b,d]\subseteq F'$. If $\alpha$ is a diagonal of $F$, its relative interior lies in the relative interior of $F$, hence in the interior of $E$. If $\alpha$ is an edge, it is not contained in $\partial E$, because each of the two arcs of $\partial E$ between $a$ and $c$ contains $b$ or $d$; so both facets through $\alpha$ lie in $E$, and again the relative interior of $\alpha$ lies in the interior of $E$. So $\alpha$ is an arc in the disk $E$ meeting $\partial E$ only in its ends, and $b$ and $d$ lie in different components of $E\setminus\alpha$ (Jordan curve theorem). As $\beta$ joins them in $E$, it meets $\alpha$ in a point $p$ other than $a,b,c,d$. Suppose $F\ne F'$. Then $F\cap F'$ is a vertex or an edge containing $p$ \ref{S:face}. It is not a vertex, as no vertex lies in the relative interior of $\alpha$. So it is an edge of $F$, and it meets $\alpha$ in a relative interior point of $\alpha$. A diagonal meets the boundary of $F$ only in its ends, so $\alpha$ is an edge of $F$, and two edges sharing a point that is not a vertex coincide: $\alpha=F\cap F'$. In the same way $\beta=F\cap F'$, so $\{a,c\}=\{b,d\}$, a contradiction. Hence $F=F'$. If $\alpha$ were an edge of $F$, the segment $\beta\subseteq F$ would pass through the point $p$ of the relative interior of $\alpha$, so it would lie on the line of $\alpha$, and $\{b,d\}\subseteq\alpha\cap\V(Q)=\{a,c\}$. So $\alpha$, and likewise $\beta$, is a diagonal of $F$.
\end{proof}

\begin{proposition}[dimension three, $\Phi\le1$]\label{prop:d3small}
Let $Q$ be a $3$-polytope with $\Phi(Q)\le1$. Then exactly one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Q$ is simplicial. Then $\Phi(Q)=0$, $\rho_X=1$ and $\AD(Q)=0$.
\item Exactly one facet of $Q$ is not a triangle, and it is a quadrilateral. Then $\Phi(Q)=1$, $\rho_X=1$ and $\dim\AD(Q)=1$.
\item Exactly three facets of $Q$ are not triangles. They are quadrilaterals, and $Q$ satisfies \ref{it:belt} and \ref{it:simp} of Definition~\ref{def:cprism} with $d=3$. Then $\Phi(Q)=1$, $\rho_X=2$, $\dim\AD(Q)=2$, and $Q$ is capped simple with a triangular prism as core.
\end{enumerate}
In particular $\rho_X\le1+\Phi(Q)$. So Conjecture~\ref{conj} holds for every $3$-polytope $Q$ with $\Phi(Q)\le1$, and for both members of every polar pair of $3$-polytopes with $\varepsilon\le1$.
\end{proposition}

For reflexive normalised $Q$ with $\varepsilon=1$, (b) and~(c) are the two cases of Theorem~\ref{thm:eps1} for $d=3$, and the caps in~(c) are tetrahedra. In general the caps are simplicial $3$-polytopes glued along a triangle (Proposition~\ref{prop:structure}), with any number of vertices.

\begin{proof}
If $Q$ is simplicial, Corollary~\ref{cor:stage0} gives (a). Otherwise $\Phi(Q)=1$, by the same corollary. Call a facet \emph{large} if it is not a triangle. No vertex of a large facet is an apex of it, so no such vertex is a total apex.

\emph{Step 1: stars.} Let $G$ be a large facet and $u\in\V(G)$. We show that every vertex that is not a total apex lies on a facet containing $u$. Let $F_1,\dots,F_{k-1},G$ be the facets containing $u$, in cyclic order around $u$ \ref{S:simple}; then $F_1$ and $F_{k-1}$ contain the two edges $uw$ and $uw'$ of $G$ at $u$. This is an adjacent sequence. Choose $L_0$ with $r(F_1)$ vertices redundant in $F_1$, so that $\delta_0\ge0$, and any further companion blocks, so that each $s_i\ge0$ (Lemma~\ref{lem:book}). The facet $G$ is redundant, as its earlier vertices include $u$, $w$ and $w'$. Each $F_j$ meets $G$ in a face of $G$ through $u$ other than $G$, i.e.\ in $\{u\}$, $uw$ or $uw'$. So the $|\V(G)|-3\ge1$ vertices of $G$ other than $u,w,w'$ are new. The last of them has both its neighbours in $G$ earlier and is redundant, so $s_G\ge1$. Hence $\delta_0+\sum s_i\ge1=\Phi(Q)$, and Lemma~\ref{lem:apexes} gives the claim. Consequently, for large facets $G\ne H$:
\begin{equation}\label{eq:star}
\text{every vertex of $G$ and every vertex of $H$ lie on a common facet.}
\end{equation}

\emph{Step 2: two large facets are quadrilaterals sharing an edge.} Let $G\ne H$ be large. We show that any two vertices of $G$ not in $H$ are adjacent in $G$. Then $|\V(G)\setminus\V(H)|\le2$. As $G\cap H$ has at most two vertices, $G$ is a quadrilateral, $G\cap H$ is an edge, and $\V(G)\setminus\V(H)$ is the opposite edge. By symmetry the same holds for $H$.

Suppose not. If $G\cap H=\emptyset$, take any two vertices $u,g$ of $G$ that are not adjacent. Otherwise the vertices of $G$ not in $H$ form a path in the boundary cycle of $G$, with at least three vertices, whose ends are adjacent in $G$ to vertices of $G\cap H$. Take $u$ at an end of this path, adjacent to $x\in G\cap H$, and $g$ two steps further along it. In both cases $u,g\in\V(G)\setminus\V(H)$ are not adjacent in $G$. Let $E$ be the union of the facets not containing $u$. It is a closed disk bounded by the link $C_u$ of $u$ \ref{S:sphere}. The vertices of $G$ other than $u$ lie on $C_u$ and form a path $P$ from $w$ to $w'$, where $w,w'$ are the neighbours of $u$ in $G$, and $g$ is an inner vertex of $P$. By Step~1, all vertices of $H$ lie on facets containing $u$; as $u\notin H$, they lie on $C_u$, and $H\subseteq E$. Going along $C_u$ from $g$ in the two directions, let $y$ and $y'$ be the first vertices of $H$ met. If $G\cap H\ne\emptyset$, then $x$ is an end of $P$, so one of $y,y'$ lies on $P$, i.e.\ in $G\cap H$. As $H$ has at least two vertices not in $G$, and four if $G\cap H=\emptyset$, there is a vertex $y''$ of $H$ that is not in $G$ and differs from $y$ and $y'$. By \eqref{eq:star}, $g$ and $y''$ lie on a common facet $F$. Then $F\ne G$, as $y''\notin G$, so $F\cap G$ is a proper face of $G$ containing $g$. It does not contain $u$, because $u$ and $g$ are not adjacent in $G$. So $F\subseteq E$, and $F\ne H$ because $g\notin H$. On $\partial E=C_u$ the vertices $y,g,y',y''$ lie in this cyclic order, $H$ contains $y,y'$, and $F$ contains $g,y''$. Lemma~\ref{lem:cross} gives $F=H$, a contradiction.

\emph{Step 3: three large facets form a belt.} Let $G\ne H$ be large. By Step~2 we may write $G=x_1x_2x_3x_4$ and $H=x_2x_1y_3y_4$, listing vertices in cyclic order, with $G\cap H=x_1x_2$. The union $E'$ of the facets other than $G$ and $H$ is a closed disk bounded by the cycle $x_2x_3x_4x_1y_3y_4$ \ref{S:sphere}. By \eqref{eq:star} there are facets $F_1\ni x_3,y_3$ and $F_2\ni x_4,y_4$, both different from $G$ and $H$, so both in $E'$. As $x_3,x_4,y_3,y_4$ lie in this cyclic order on $\partial E'$, Lemma~\ref{lem:cross} gives $F_1=F_2=:F$, with diagonals $x_3y_3$ and $x_4y_4$. So $F$ is large, and by Step~2 it is the quadrilateral $x_3x_4y_3y_4$, in this cyclic order. Put
\[
a_1=x_1,\ b_1=x_2,\qquad a_2=x_4,\ b_2=x_3,\qquad a_3=y_3,\ b_3=y_4 .
\]
Then $G=\conv(a_1,b_1,a_2,b_2)$, $H=\conv(a_1,b_1,a_3,b_3)$ and $F=\conv(a_2,b_2,a_3,b_3)$ are quadrilaterals with edges $a_ib_i$, $a_ia_j$ and $b_ib_j$. This is \ref{it:belt} of Definition~\ref{def:cprism} for $d=3$, with $H_3=G$, $H_2=H$, $H_1=F$.

\emph{Step 4: there is no fourth large facet.} Let $K\notin\{G,H,F\}$ be large. By Step~2 it meets each of $G,H,F$ in an edge, and this edge is not a side edge $a_ib_i$, since each side edge already lies in two of $G,H,F$. Suppose $K\cap G=b_1b_2$. Then $K\cap H$ is an edge of $H$ through $b_1$ other than $a_1b_1$, so it is $b_1b_3$. Now $K$ contains $b_2$ and $b_3$, so $K\cap F=b_2b_3$. The edges $b_1b_2$, $b_1b_3$, $b_2b_3$ of $K$ form a cycle, so $K$ is the triangle $b_1b_2b_3$, a contradiction. The case $K\cap G=a_1a_2$ is the same with $a$ in place of $b$.

\emph{Step 5: conclusion.} If $Q$ has exactly one large facet $K$, every vertex off $K$ lies only on triangles and is a total apex. Lemma~\ref{lem:offF} gives $\rho_X=1$ and $\AD(Q)=\Dep(K)$, so $|\V(K)|-3=\dim\AD(Q)=\Phi(Q)+\rho_X-1=1$; this is (b). Otherwise Steps~2--4 show that the large facets are exactly $G,H,F$, so $Q$ satisfies \ref{it:belt} and \ref{it:simp} of Definition~\ref{def:cprism}. By Proposition~\ref{prop:belt}, $Q$ is capped simple with core $\conv(a_i,b_i)\cong\Delta_2\times\Delta_1$, $\rho_X=2$, $\Phi(Q)=1$ and $\dim\AD(Q)=2$; this is (c). The three cases are distinguished by the number of large facets. In each, $\Phi(Q)\ge\rho_X-1$, which is Conjecture~\ref{conj} by Proposition~\ref{prop:forms}(a). For a polar pair with $\varepsilon\le1$, one member $Q$ has $\Phi(Q)\le1$, and Theorem~\ref{thm:d3}(c) transfers the conjecture to $Q^\circ$.
\end{proof}

\subsection{Capped simple polytopes}\label{sec:capped}

\begin{definition}[capped polytope]\label{def:capped}
A $d$-polytope $Q$ is \emph{capped}, with \emph{core} $Q_0$, if $Q_0\subseteq Q$ is a $d$-polytope and there are pairwise disjoint simplex facets $T_1,\dots,T_s$ of $Q_0$ ($s\ge0$) and simplicial $d$-polytopes $Q_1,\dots,Q_s$ (the \emph{caps}) such that
\begin{enumerate}[label=(\roman*)]
\item $Q=Q_0\cup Q_1\cup\dots\cup Q_s$, $Q_j\cap Q_0=T_j$, $T_j$ is a facet of $Q_j$, and the $Q_j$ are pairwise disjoint;
\item the facets of $Q$ are the facets of $Q_0$ other than $T_1,\dots,T_s$, together with the facets of each $Q_j$ other than $T_j$.
\end{enumerate}
$Q$ is \emph{capped simple} if moreover the core $Q_0$ is simple.
\end{definition}
Simple polytopes are capped simple ($s=0$). The capped $\Delta_{d-1}\times\Delta_1$-prisms of Definition~\ref{def:cprism} are capped simple with core $\conv(a_i,b_i)$ (Proposition~\ref{prop:structure}(d),(e)).

\begin{proposition}[invariance under capping]\label{prop:inv}
Let $Q$ be capped with core $Q_0$ (any core), $d\ge3$. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item the graph of $Q$ is the union of the graphs of $Q_0,Q_1,\dots,Q_s$;
\item $\rho_X(Q)=\rho_X(Q_0)$ and $\AD(Q)=\AD(Q_0)$; hence $\Phi(Q)=\Phi(Q_0)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Every edge of $Q_0$ is an edge of $Q$. It lies in at least $d-1\ge2$ facets of $Q_0$, at most one of which is a $T_j$, as the $T_j$ are disjoint. Another of them is a facet of $Q$ by (ii), and a face of a facet of $Q$ is a face of $Q$. Likewise every edge of a cap $Q_j$ lies in a facet of $Q_j$ other than $T_j$, hence is an edge of $Q$. Conversely every edge of $Q$ lies in a facet of $Q$, which is a facet of $Q_0$ or of a cap. Here $\V(Q_j)\cap\V(Q_0)=\V(T_j)$, and the caps share no vertices.

(b) Restriction gives a map $R(Q)\to R(Q_0)$. A redrawing $u_0$ of $Q_0$ is trivial on the simplex $T_j$, say $\lambda_jg+\tau_j$. It extends to $Q_j$ by the same formula, and by (a) this gives a redrawing of $Q$; the extensions to different caps do not interfere. Conversely, every redrawing of $Q$ is trivial on the simplicial polytope $Q_j$, hence determined there by its values on $T_j$. So restriction is an isomorphism, and $\rho_X(Q)=\rho_X(Q_0)$. The facets of $Q$ are facets of $Q_0$ with unchanged vertex sets, or simplices, and the $T_j$ are simplices. Hence $\AD(Q)=\AD(Q_0)\subset\R^{\V(Q_0)}\subset\R^{\V(Q)}$, and $\Phi(Q)=\Phi(Q_0)$.
\end{proof}

\begin{theorem}[capped simple polytopes]\label{thm:capped}
Let $Q$ be capped simple with core $Q_0$, $d\ge3$, $n_0=|\V(Q_0)|$, $t_0=|\Fc(Q_0)|$. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\rho_X=t_0-d$, $\AD(Q)=\Dep(\V(Q_0))$, and $\Phi(Q)=n_0-t_0$;
\item $\Phi(Q)\ge(d-2)(\rho_X-1)$, i.e.\ Conjecture~\ref{conj} holds for $Q$. For $d\ge4$, equality holds iff $Q_0$ is a \emph{multiply truncated simplex}, i.e.\ is obtained from a $d$-simplex by successive truncations of vertices.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By Proposition~\ref{prop:inv}(b) it suffices to treat the simple core $Q_0$. For a simple polytope every small change of the facet offsets keeps the normal fan, so the type cone is open in $\R^{t_0}/\R^d$ and $\rho_X(Q_0)=t_0-d$. Further $\dim\AD(Q_0)=n_0-d-\rho(Q_0^\circ)=n_0-d-1$ by Lemma~\ref{lem:eik}(b) (with $0\in\operatorname{int}Q_0$), because the simplicial polytope $Q_0^\circ$ is indecomposable; so $\AD(Q_0)$ is all of $\Dep(\V(Q_0))$. Hence $\Phi=(n_0-d-1)+1-(t_0-d)=n_0-t_0$.

(b) The polar $Q_0^\circ$ is a simplicial $d$-polytope with $t_0$ vertices and $n_0$ facets. Barnette's lower bound theorem \cite{Bar73} gives $n_0\ge(d-1)t_0-(d+1)(d-2)$, so
\[
\Phi(Q)=n_0-t_0\ge(d-2)t_0-(d+1)(d-2)=(d-2)(t_0-d-1)=(d-2)(\rho_X-1).
\]
For $d\ge4$, equality holds only if $Q_0^\circ$ is stacked (\cite{Bar73}; also Kalai \cite{Kal87}: equality forces $h_2=h_1$). Stacking a simplex onto a facet of $Q_0^\circ$ is polar to truncating a vertex of $Q_0$. Conversely, multiply truncated simplices have stacked polars, and give equality.
\end{proof}

\begin{proposition}[sharpness]\label{prop:sharp}
For every $d\ge3$ and $k\ge0$ there is a capped simple $d$-polytope $Q^{(k)}$ with rational vertices and $0$ in the interior, with
\[
|\V(Q^{(k)})|=|\Fc(Q^{(k)})|=(k+1)d+1,\qquad \rho_X=k+1,\qquad \Phi=\varepsilon=(d-2)k .
\]
So, among rational polytopes, equality in Conjecture~\ref{conj} occurs for every value of $\rho_X$, and equality in $\rho_X\le1+\lfloor\varepsilon/(d-2)\rfloor$ for every multiple $\varepsilon$ of $d-2$.
\end{proposition}
\begin{proof}
For $k=0$ take a $d$-simplex. Let $k\ge1$. Truncate a vertex of a rational $d$-simplex, and then $k-1$ times a vertex of the facet created by the previous truncation. This gives a multiply truncated simplex $Q_0$, which is simple, with $n_0=d+1+k(d-1)$ vertices and $t_0=d+1+k$ facets. The facet $T$ created last is a simplex. Choose rational points $p_1,\dots,p_k$ such that $p_1$ lies beyond $T$ and beneath the other facets of $Q_0$, and each $p_{j+1}$ lies beyond exactly one facet of $\conv(Q_0\cup\{p_1,\dots,p_j\})$, one containing $p_j$. By the beneath-beyond theorem, $Q=\conv(Q_0\cup\{p_1,\dots,p_k\})$ is capped with core $Q_0$ and one stacked cap $\conv(T\cup\{p_1,\dots,p_k\})$, which has $d+k$ vertices and $d+1+(k-1)(d-1)$ facets. So $n=n_0+k$ and $t=t_0+k(d-1)$ both equal $(k+1)d+1$. By Theorem~\ref{thm:capped}, $\rho_X=t_0-d=k+1$ and $\Phi=n_0-t_0=(d-2)k$. Since $n=t$, both members of the polar pair are normalised, and $\varepsilon=\Phi$.
\end{proof}

\begin{remark}[equality cases]\label{rem:equality}
Let $d\ge4$. By Theorem~\ref{thm:capped}, the core of a capped simple polytope that attains equality is a multiply truncated simplex with $d+\rho_X$ facets. For $\rho_X=2$ it is a simplex truncated once, i.e.\ $\Delta_{d-1}\times\Delta_1$; these are the capped and uncapped prisms of Theorem~\ref{thm:engine}(b). For $\rho_X=3$ it is $\Delta_{d-1}\times\Delta_1$ truncated at a vertex, with $d+3$ facets and $3d-1$ vertices. This is one combinatorial type, because the combinatorial automorphisms of $\Delta_{d-1}\times\Delta_1$ act transitively on its vertices.
\end{remark}

\begin{proposition}[polytopes with a belt]\label{prop:belt}
Let $Q$ be a $d$-polytope, $d\ge3$, that satisfies \ref{it:belt} and \ref{it:simp} of Definition~\ref{def:cprism}. Then $Q$ is capped simple with core $\conv(a_1,\dots,a_d,b_1,\dots,b_d)$, which is combinatorially $\Delta_{d-1}\times\Delta_1$, and
\[
\rho_X=2,\qquad \Phi(Q)=d-2,\qquad \dim\AD(Q)=d-1 .
\]
\end{proposition}
\begin{proof}
Translate $Q$ so that $0\in\operatorname{int}Q$, and use the notation of Proposition~\ref{prop:structure}. By part~(b), $P_0=\conv(A\cup B)$ is combinatorially $\Delta_{d-1}\times\Delta_1$. So it is simple, with $2d$ vertices and $d+2$ facets, and $\conv A$ and $\conv B$ are disjoint simplex facets of it. By (d), $Q=Q_a\cup P_0\cup Q_b$ with $Q_a\cap P_0=\conv A$, $Q_b\cap P_0=\conv B$ and $Q_a\cap Q_b=\emptyset$. By (f), $Q_a$ is a simplicial $d$-polytope or equals $\conv A$, and similarly for $Q_b$. With the list of facets in (e), this is Definition~\ref{def:capped}: the core is $P_0$, and the caps are those of $Q_a$, $Q_b$ that have dimension $d$. Theorem~\ref{thm:capped}(a) gives $\rho_X=(d+2)-d=2$ and $\Phi(Q)=2d-(d+2)=d-2$. Hence $\dim\AD(Q)=\Phi(Q)+\rho_X-1=d-1$.
\end{proof}

\section{First approximation: the mirror term \texorpdfstring{$\rho_Y-1$}{rho\_Y-1}}\label{sec:A}

\begin{theoremA}[Lefschetz bound without the mirror term]
Every $d$-polytope $Q$, $d\ge2$, satisfies
\[
f_0(Q)\ \ge\ 2+(d-1)\,\rho_X .
\]
Equivalently, $\dim\AD(Q)\ge(d-1)(\rho_X-1)-(\rho_Y-1)$, and $\Phi(Q)\ge(d-2)(\rho_X-1)-(\rho_Y-1)$.
\end{theoremA}

For simple $Q$ this is Barnette's lower bound theorem for the facets of $Q^\circ$. For $d=2$ it is an equality. By Proposition~\ref{prop:forms}(b), Theorem~A is Conjecture~\ref{conj} up to the term $\rho_Y-1$.

\begin{corollary}[the conjecture when the polar is indecomposable]\label{cor:rhoY1}
Conjecture~\ref{conj} holds for every $Q$ with $\rho_Y=1$, i.e.\ whenever $Q^\circ$ is indecomposable. In particular it holds if
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Q$ is simple; or
\item every $(d-3)$-face of $Q$ lies in exactly three facets. Equivalently, every $2$-face of $Q^\circ$ is a triangle. For $d=3$ this is (a); for $d\ge4$ it allows non-simple vertices; or
\item $Q=Q_1\times Q_2$ is a product of polytopes of positive dimension, $d\ge3$. For example, the octahedron times a square ($d=5$) has $\rho_X=3$, non-simple vertices and no simplex facets.
\end{enumerate}
\end{corollary}
\begin{proof}
If $\rho_Y=1$, Theorem~A is the conjecture. In (a), $Q^\circ$ is simplicial. In (b), the $2$-face of $Q^\circ$ dual to a $(d-3)$-face $G$ of $Q$ has one vertex for each facet of $Q$ containing $G$. Polytopes all of whose $2$-faces are triangles are indecomposable (Shephard \cite{Sh63}). In (c), $Q^\circ=Q_1^\circ\oplus Q_2^\circ$ is a free sum, whose facets are joins $G_1*G_2$ of facets. Such a join is indecomposable: every edge lies in a triangle $\{x,y,y'\}$ or $\{x,x',y\}$, and these triangles are connected through the edges $xy$. Adjacent facets share a ridge of dimension $d-2\ge1$, which contains an edge. So every redrawing of $Q^\circ$ has a single scaling factor, and $\rho_Y=1$.
\end{proof}
For reflexive $Q_1$ and $Q_2$, the equality $\rho_Y=1$ in~(c) is \cite[Corollary~3.6]{He}.

\begin{corollary}[toric form]\label{cor:toric}
Let $X$ be a projective toric variety of dimension $d$ over $\mathbb C$, with arbitrary singularities. Then the number of torus-fixed points satisfies
\[
\chi(X)\ \ge\ 2+(d-1)\rk\Pic(X).
\]
Dually, every $d$-polytope has $f_{d-1}(Q)\ge2+(d-1)\rho_Y$ (Theorem~A for $Q^\circ$, and Lemma~\ref{lem:eik}(b)).
\end{corollary}
Here $\chi(X)$ is the number of vertices of a moment polytope of an ample line bundle. Conjecture~\ref{conj} is the sharper statement $\chi(X)\ge1+(d-1)\rk\Pic(X)+\rk\Pic(Y)$. By Corollary~\ref{cor:fan}, the last term is determined by $X$.

\subsection{A simple refinement}\label{sec:refine}
Choose $\eta\in\R^t$ generic and $\mu>0$ small, and let $Q'=\{x:\langle m_F,x\rangle\le h_Q(m_F)+\mu\eta_F\ \forall F\}$. For $\mu$ small every facet of $Q$ survives, each vertex $v'$ of $Q'$ lies near a unique vertex $v=\pi(v')$ of $Q$, and the $d$ facets through $v'$ all contain $v$. Since $\eta$ is generic, $Q'$ is simple. Its normal fan $\Sigma'$ is a simplicial refinement of $\Sigma$ with the same rays, and $\sigma_{v'}\subseteq\sigma_{\pi(v')}$. As $\Sigma'$ is complete, $\pi:\V(Q')\to\V(Q)$ is onto. We call the fibres \emph{clusters}. A function linear on $\sigma_v$ is linear on every $\sigma_{v'}$ in its cluster, so $R(Q)=\PL(\Sigma)\subseteq\PL(\Sigma')=R(Q')$.

\subsection{Piecewise polynomials and evaluation}
Let $\PP(\Sigma')$ be the ring of continuous functions on $\R^d$ that are polynomial on every cone of $\Sigma'$. For $\beta\in\PP(\Sigma')$, $\beta_{v'}\in\R[y]=\R[y_1,\dots,y_d]$ denotes its polynomial on $\sigma_{v'}$. We use three standard facts.
\begin{enumerate}[label=(P\arabic*),leftmargin=*]
\item\label{P1} $\PP(\Sigma')$ is isomorphic to the Stanley--Reisner ring of the simplicial sphere $\Sigma'$ (Billera \cite{Bil89}). It is Cohen--Macaulay, and the coordinate functions $y_1,\dots,y_d$ form a linear system of parameters. Hence $\PP(\Sigma')$ is a free graded $\R[y]$-module of rank $n'=f_0(Q')$. A homogeneous basis $\varphi_1,\dots,\varphi_{n'}$ maps to a basis of $A(\Sigma'):=\PP(\Sigma')/(y_1,\dots,y_d)$.
\item\label{P2} $A^k(\Sigma')=0$ for $k>d$ and $A^d(\Sigma')\cong\R$. There is a linear form $\int:A^d\to\R$ with $\int u_1\cdots u_d=d!\,\MV(u_1,\dots,u_d)$ for $u_i\in\PL(\Sigma')$. Here $\MV$ is the mixed volume of the virtual polytopes $u_i$ (McMullen \cite{McM93}, Brion \cite{Bri97}, Timorin \cite{Tim99}).
\item\label{P3} For every $v'$, the product of the $d$ linear forms vanishing on the facets of $\sigma_{v'}$, extended by $0$, lies in $\PP(\Sigma')$.
\end{enumerate}
For $y\in\R^d$ let $\ev_y:\PP(\Sigma')\to\R^{\V(Q')}$, $\beta\mapsto(\beta_{v'}(y))_{v'}$.

\begin{lemma}\label{lem:ev}
For $y$ outside a proper algebraic subset, the vectors $\ev_y(\varphi_j)$ form a basis of $\R^{\V(Q')}$. Put $\mathcal E_k=\operatorname{span}\{\ev_y(\varphi_j):\deg\varphi_j\le k\}$. Then the map
\[
A^k(\Sigma')\to\mathcal E_k/\mathcal E_{k-1},\qquad [\beta]\mapsto\ev_y(\beta)+\mathcal E_{k-1}\quad(\beta\in\PP(\Sigma')_k)
\]
is a well-defined isomorphism.
\end{lemma}
\begin{proof}
The $\R[y]$-linear map $\PP(\Sigma')\to\bigoplus_{v'}\R[y]$, $\beta\mapsto(\beta_{v'})$, is injective. By \ref{P3} its image has full rank $n'$ after tensoring with the fraction field of $\R[y]$. So the $n'\times n'$ matrix $(\varphi_{j,v'})$ has nonzero determinant in $\R[y]$, and we take $y$ off its zero set. For homogeneous $\beta$ of degree $k$, write $\beta=\sum_jc_j\varphi_j$ with $c_j\in\R[y]$ homogeneous of degree $k-\deg\varphi_j$, and $c_j=0$ if this is negative. Then $\ev_y(\beta)=\sum_jc_j(y)\ev_y(\varphi_j)\in\mathcal E_k$. Modulo $\mathcal E_{k-1}$ it equals $\sum_{\deg\varphi_j=k}c_j\,\ev_y(\varphi_j)$ with constants $c_j$. In $A^k$ we have $[\beta]=\sum_{\deg\varphi_j=k}c_j[\varphi_j]$, and the $[\varphi_j]$ with $\deg\varphi_j=k$ form a basis of $A^k$ by \ref{P1}.
\end{proof}

\subsection{The Lefschetz input}
\begin{lemma}[Hodge index for $Q$]\label{lem:HI}
If $u\in R(Q)$ satisfies $\MV(u,w,Q,\dots,Q)=0$ for all $w\in R(Q)$, then $u\in M$.
\end{lemma}
\begin{proof}
For $d=2$ this is the classical equality case of Minkowski's inequality for polygons. Let $d\ge3$. For small $s\ne0$, $Q_s=Q+su$ is a polytope with normal fan $\Sigma$. Taking $w=\ell$ and $w=u$ gives $\MV(u,Q,\dots,Q)=\MV(u,u,Q,\dots,Q)=0$. Expanding,
\begin{align*}
&\MV(Q_s,Q,Q^{[d-2]})^2-\MV(Q_s,Q_s,Q^{[d-2]})\,\MV(Q,Q,Q^{[d-2]})\\
&\qquad=s^2\big(\MV(u,Q^{[d-1]})^2-\MV(u,u,Q^{[d-2]})\vol(Q)\big)=0,
\end{align*}
so $Q_s,Q$ attain equality in Minkowski's quadratic inequality with reference body $Q$. A full-dimensional polytope repeated $d-2$ times is supercritical. By Shenfeld--van Handel \cite[Cor.~2.16]{SvH}, $Q_s$ and $aQ+b$ ($a>0$) have the same supporting hyperplanes in every $(B,Q,\dots,Q)$-extreme direction. By \cite[Lemma~2.3]{SvH} these are the unit vectors $m$ with $\dim F(Q,m)\ge d-2$, so they include all facet normals of $Q$. Two polytopes with normal fan $\Sigma$ and equal support numbers at all facet normals coincide. Hence $su=(a-1)\ell+b$, and $\MV(u,Q^{[d-1]})=0$ forces $a=1$, so $u=b/s\in M$.
\end{proof}
By Fillastre--Izmestiev \cite[Lemma~2.6]{FI17}, the quadratic form $u\mapsto\MV(u,u,Q,\dots,Q)$ on $R(Q)$ has positive index $1$, and its kernel is $M$ if and only if, for polytopes with normal fan $\Sigma$, equality in the Alexandrov--Fenchel inequality with reference bodies $Q,\dots,Q$ holds only for homothetic pairs. The proof above uses this reduction, with the equality case from \cite{SvH}. For rational $Q$, Lemma~\ref{lem:HI} is the Hodge index theorem on $X$, which need not be $\mathbb Q$-factorial: the form $(D,E)\mapsto D\cdot E\cdot H^{d-2}$ is nondegenerate on $\Pic(X)_\R$. Lemma~\ref{lem:HI} is the only input of Hodge type in the proof of Theorem~A; hard Lefschetz for $A(\Sigma')$ is not needed.

\begin{lemma}\label{lem:inj}
For $1\le k\le d-1$ the map $R(Q)/M\to A^k(\Sigma')$, $u\mapsto[\ell^{k-1}u]$, is injective, and $[\ell^d]\ne0$.
\end{lemma}
\begin{proof}
Let $u\in R(Q)\setminus M$. By Lemma~\ref{lem:HI} there is $w\in R(Q)$ with $\MV(Q,\dots,Q,u,w)\ne0$. By \ref{P2}, $\int\ell^{d-2}uw=d!\,\MV(Q^{[d-2]},u,w)\ne0$, so $\ell^{d-2}u\ne0$ in $A^{d-1}$. If $\ell^{k-1}u=0$ then $\ell^{d-2}u=\ell^{d-1-k}\ell^{k-1}u=0$. Finally $\int\ell^d=d!\vol(Q)>0$.
\end{proof}

\subsection{Counting}\label{sec:count}
Let $u_1=\ell,u_2,\dots,u_{\rho_X}\in R(Q)$ represent a basis of $R(Q)/M$, and let
\[
\mathcal S=\{1\}\ \cup\ \{\ell^{k-1}u_i:\ 1\le k\le d-1,\ 1\le i\le\rho_X\}\ \cup\ \{\ell^d\}\ \subset\PP(\Sigma'),\qquad|\mathcal S|=2+(d-1)\rho_X .
\]

\begin{proof}[Proof of Theorem~A]
\emph{The functions $\ev_y(s)$, $s\in\mathcal S$, are constant on clusters.} Each $s$ is a product of elements of $R(Q)$. On every $\sigma_{v'}$ with $\pi(v')=v$ it is the same polynomial $\prod_j\langle u^{(j)}_v,\cdot\rangle$. So $\ev_y(s)\in\pi^*\R^{\V(Q)}$, a space of dimension $n$.

\emph{They are linearly independent.} Suppose $\sum_sc_s\ev_y(s)=0$ with some $c_s\ne0$, and let $k$ be the largest degree with a nonzero $c_s$. Reducing modulo $\mathcal E_{k-1}$ and using Lemma~\ref{lem:ev} gives $\sum_{\deg s=k}c_s[s]=0$ in $A^k$. The classes of the degree-$k$ elements of $\mathcal S$ are independent: for $k=0,d$ by Lemma~\ref{lem:inj}, and for $1\le k\le d-1$ because they are $\ell^{k-1}$ applied to a basis of $R(Q)/M$. So $c_s=0$ in degree $k$, a contradiction.

Hence $n\ge2+(d-1)\rho_X$.
\end{proof}

\begin{remark}[equality]\label{rem:Aequality}
Let $Q$ be simple. Then $Q'=Q$, and the clusters are points. Equality in Theorem~A means $\dim A^k(\Sigma')=\rho_X$ for $1\le k\le d-1$, i.e.\ $h_1=\dots=h_{d-1}$ for $Q^\circ$. For $d\ge4$ this holds iff $Q^\circ$ is stacked, and for $d=3$ it always holds. Conversely, for $d=3$ equality in Theorem~A forces $Q$ to be simple (Corollary~\ref{cor:d3eq}(a)). For simple $Q$ also $\rho_Y=1$, and Theorem~A is Conjecture~\ref{conj}. So the two inequalities differ only for polytopes with non-simple vertices, i.e.\ with clusters of more than one element.
\end{remark}

\section{Second approximation: free vertices and the residual term \texorpdfstring{$\kappa$}{kappa}}\label{sec:B}

\begin{definition}[free vertices, $\kappa$]\label{def:free}
A vertex $v$ of $Q$ is \emph{free} if $v\notin\supp\Dep(F)$ for every facet $F$. Equivalently, every facet through $v$ is a pyramid with apex $v$. Put
\[
U:=\supp\AD(Q)=\V(Q)\setminus\{\text{free vertices}\},\qquad \kappa(Q):=\dim\Dep(U)-\dim\AD(Q)\ \ge0,
\]
the number of affine dependencies among the non-free vertices that do not come from facets. Let $\nfree=n-|U|$ be the number of free vertices.
\end{definition}

$\AD(Q)\subseteq\Dep(U)$, so $\kappa(Q)\ge0$.

\begin{remark}[$\kappa$ and $\rho_Y$]\label{rem:kappa}
Since $\dim\Dep(U)=|U|-\dim\aff U-1$,
\[
\rho_Y-1=n-d-1-\dim\AD(Q)=\nfree+\kappa(Q)-(d-\dim\aff U).
\]
Since $\V(Q)$ affinely spans $\R^d$, $\nfree\ge d-\dim\aff U$. Hence $\kappa(Q)\le\rho_Y-1$, and $\rho_Y-1=\nfree+\kappa(Q)$ when $U$ affinely spans $\R^d$. In polar terms, $v$ is free iff along the facet $v^*$ of $Q^\circ$ every vertex has exactly one edge leaving $v^*$. Such a facet can be translated parallel to itself without changing the combinatorics, which gives one redrawing of $Q^\circ$. So $\kappa$ counts the Picard directions of the mirror $Y$ that do not come from such ``pushable'' facets.
\end{remark}

\begin{theoremB}
Let $Q$ be a $d$-polytope, $d\ge3$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\rho_X\ge2$, then $|U|\ge2+(d-1)\rho_X$.
\item $\dim\AD(Q)\ \ge\ (d-1)(\rho_X-1)-\kappa(Q)$.
\end{enumerate}
\end{theoremB}

Since $n\ge|U|$ and $\kappa\le\rho_Y-1$, Theorem~B contains Theorem~A for $d\ge3$. It also contains the inequality of Theorem~\ref{thm:capped}(b): for capped simple $Q$ with $\rho_X\ge2$ the cap vertices are free, $U$ is the vertex set of the simple core, $\AD(Q)=\Dep(U)$, and $\kappa=0$.

\begin{corollary}\label{cor:kappa}
Write $\dim\AD(Q)=a(d-1)+b$ with $0\le b\le d-2$. Then
\[
\rho_X-1\ \le\ a+\frac{b+\kappa(Q)}{d-1}.
\]
Hence Conjecture~\ref{conj} ($\rho_X-1\le a$) holds whenever $\kappa(Q)+b\le d-2$. In particular it holds
\begin{enumerate}[label=\textup{(\roman*)}]
\item whenever $\kappa(Q)=0$, i.e.\ whenever every affine dependence among the non-free vertices is a sum of facet dependencies;
\item whenever $(d-1)\mid\dim\AD(Q)$ and $\kappa(Q)\le d-2$.
\end{enumerate}
\end{corollary}
\begin{proof}
Theorem~B(b) gives $(d-1)(\rho_X-1)\le a(d-1)+b+\kappa$. As $\rho_X-1$ is an integer and $b+\kappa<d-1$, this forces $\rho_X-1\le a$.
\end{proof}

\subsection{Proof of Theorem~B}

\begin{lemma}[rigid stars]\label{lem:star}
Let $v$ be free and $\St(v)$ the set of vertices of facets through $v$. Every redrawing is trivial on $\St(v)$: there are $\lambda,\tau$ with $u_x=\lambda x+\tau$ for all $x\in\St(v)$.
\end{lemma}
\begin{proof}
Pyramids are indecomposable, so $u$ is trivial on every facet $F\ni v$, say with $(\lambda_F,\tau_F)$. The facets through $v$ correspond to the facets of the vertex figure at $v$, so they are connected through ridges containing $v$. Such a ridge is a face of the pyramid $F$ through its apex, so it contains $v$ and a second vertex $w$. Comparing $u_v$ and $u_w$ gives $\lambda_F=\lambda_{F'}$ and $\tau_F=\tau_{F'}$.
\end{proof}

Let $C$ be a connected component of the subgraph of the edge graph induced on the free vertices, and put $\St(C)=\bigcup_{v\in C}\St(v)$ and $B(C)=\St(C)\setminus C$.

\begin{lemma}\label{lem:comp}
Every redrawing is trivial on $\St(C)$ with a single pair $(\lambda,\tau)$, and $B(C)\subseteq U$.
\end{lemma}
\begin{proof}
For adjacent free vertices $v,w$ the stars share the two points $v,w$, so the pairs of Lemma~\ref{lem:star} agree. If $x\in B(C)$ lies on a facet $F\ni v$ with $v\in C$, then $x$ is joined to the apex $v$ of the pyramid $F$. So if $x$ were free it would lie in $C$.
\end{proof}

\begin{lemma}[uncapping]\label{lem:uncap}
Suppose some facet of $Q$ contains no vertex of $C$, and $|B(C)|\le d$. Then $B:=B(C)$ consists of $d$ affinely independent points. $Q$ is capped in the sense of Definition~\ref{def:capped}, with core $Q_0=\conv(\V(Q)\setminus C)$, one simplicial cap $\conv(C\cup B)$, and gluing simplex $T=\conv(B)$. Consequently (Proposition~\ref{prop:inv}) $\rho_X(Q_0)=\rho_X(Q)$ and $\AD(Q_0)=\AD(Q)$; in particular $U$ and $\kappa$ are unchanged.
\end{lemma}
\begin{proof}
Let $\Fc_{\rm in}$ be the set of facets meeting $C$ and $\Fc_{\rm out}$ the others, which is non-empty by hypothesis. The boundary complex is strongly connected, so some ridge lies in a facet of $\Fc_{\rm in}$ and a facet of $\Fc_{\rm out}$. Such a ridge has no vertex in $C$ (else both facets meet $C$), so its vertices lie in $B$.

\emph{Combinatorics.} Over $\mathbb Z/2$, the sum $z$ of the ridges lying in exactly one facet of $\Fc_{\rm in}$ is the boundary of the chain $\sum\Fc_{\rm in}$. It is therefore a non-zero $(d-2)$-cycle supported on a $(d-2)$-dimensional polyhedral complex $K$ with vertices in $B$. If $B$ spanned an affine space of dimension $\le d-2$, then $|K|$ would be a compact subset of $\R^{d-2}$ carrying a non-zero top-dimensional cycle, which is impossible. Hence $|B|=d$ with $B$ affinely independent. Each cell of $K$ is then a $(d-2)$-simplex $\conv(B\setminus b)$. The only non-zero $(d-2)$-cycle on these cells is the whole boundary of $T=\conv(B)$. So $K=\partial T$.

\emph{The facets meeting $C$.} A facet $F\in\Fc_{\rm in}$ contains some $v\in C$, so $\V(F)\subseteq\St(v)\subseteq C\cup B$, and it is a pyramid with apex at each of its vertices in $C$. Iterating, it is an iterated pyramid over $\conv(\V(F)\cap B)$, a simplex since $B$ is affinely independent. So every facet in $\Fc_{\rm in}$ is a simplex.

\emph{The core.} The vertices of $Q_0$ are the vertices of $Q$ outside $C$. Let $G\in\Fc_{\rm out}$; then $G\subseteq Q_0$. If $\dim Q_0=d-1$, then $Q_0\subseteq\aff G\cap Q=G$, so $Q_0=G$ and $\Fc_{\rm out}=\{G\}$. Each ridge of $G$ then lies in a facet of $\Fc_{\rm in}$, so its vertices lie in $B$; hence $\V(G)=B$ and $G=T$. Then every facet of $Q$ is a simplex and $U=\emptyset$, contradicting $\emptyset\ne B\subseteq U$ (Lemma~\ref{lem:comp}). So $Q_0$ is a $d$-polytope.

\emph{Geometry.} Every facet $G\in\Fc_{\rm out}$ is a facet of $Q_0$, since $G\subseteq Q_0$ and its hyperplane supports $Q\supseteq Q_0$. Let $x\in\V(Q)\setminus(C\cup B)$. As $x\notin\St(C)$, the facets of $Q$ through $x$ all lie in $\Fc_{\rm out}$. They form a closed $(d-1)$-ball $N_x\subset\partial Q_0$ with $x$ in its interior. By invariance of domain, $N_x$ is a neighbourhood of $x$ in $\partial Q_0$, so every facet of $Q_0$ through $x$ is in $\Fc_{\rm out}$. Hence a facet of $Q_0$ not in $\Fc_{\rm out}$ has all its vertices in $B$, so it equals $T$. Such facets exist, because each ridge of $\partial T$ lies in only one facet of $\Fc_{\rm out}$. Thus the facets of $Q_0$ are $\Fc_{\rm out}\cup\{T\}$.

Let $H=\aff T$ with $Q_0\subseteq H^-$. Then $Q\cap H^-=Q_0$, because $Q_0$ is cut out by $H^-$ and the halfspaces of $\Fc_{\rm out}$, which contain $Q$. A vertex $c\in C$ cannot lie in $H^-$, for then $c\in Q_0=\conv(\V(Q)\setminus C)$, although $c$ is a vertex of $Q$. So $C\subset\operatorname{int}H^+$. No edge joins $C$ to $\V(Q)\setminus(C\cup B)$, since stars of $C$ lie in $C\cup B$. Hence $Q\cap H^+=\conv(C\cup B)$ and $Q\cap H=T$.

\emph{The cap.} So $\conv(C\cup B)$ is a simplicial $d$-polytope with facets $\Fc_{\rm in}\cup\{T\}$. This is Definition~\ref{def:capped} with $s=1$.

By Proposition~\ref{prop:inv}, $\rho_X(Q_0)=\rho_X(Q)$ and $\AD(Q_0)=\AD(Q)$. As $U$ and $\kappa$ are determined by $\AD(Q)$, they are the same for $Q_0$ and $Q$.
\end{proof}

\begin{proposition}[evaluation on the non-free vertices]\label{prop:eval}
Suppose that every free component $C$ has $|B(C)|\ge d+1$, or meets every facet. If $\rho_X\ge2$, then $|U|\ge2+(d-1)\rho_X$.
\end{proposition}
\begin{proof}
Take the family $\mathcal S$ of \S\ref{sec:count}. By the proof of Theorem~A, for generic $y$ the functions $\ev_y(s):x\mapsto\prod_j\langle u^{(j)}_x,y\rangle$ on $\V(Q)$, $s\in\mathcal S$, are linearly independent. We show that their restrictions to $U$ remain independent.

Let $f$ be a combination with $f|_U=0$, and let $C$ be a free component. If $C$ meets every facet, then all facets are pyramids, hence indecomposable, and $Q$ is indecomposable ($d\ge3$), contradicting $\rho_X\ge2$. So $|B(C)|\ge d+1$. By Lemma~\ref{lem:comp} every $u_i$ is $x\mapsto\lambda_ix+\tau_i$ on $\St(C)$, and $\ell_x=x$. So on $\St(C)$ we have $f(x)=p_C(\langle x,y\rangle)$ for one polynomial $p_C$ of degree $\le d$. It vanishes at the $\ge d+1$ points of $B(C)\subseteq U$. For generic $y$ these give distinct values of $\langle x,y\rangle$, so $p_C=0$ and $f|_C=0$. Hence $f=0$ on $\V(Q)$, so $f$ is the trivial combination. Therefore $|U|\ge|\mathcal S|=2+(d-1)\rho_X$.
\end{proof}

\begin{proof}[Proof of Theorem~B]
Induction on $n$. If some free component $C$ violates the hypothesis of Proposition~\ref{prop:eval}, replace $Q$ by the core $Q_0$ of Lemma~\ref{lem:uncap}. It has fewer vertices and the same $\rho_X$, $\AD$, $U$ and $\kappa$. Otherwise (a) is Proposition~\ref{prop:eval}. For (b), if $\rho_X=1$ there is nothing to prove. If $\rho_X\ge2$,
\[
\dim\AD(Q)=\dim\Dep(U)-\kappa=|U|-\dim\aff U-1-\kappa\ \ge\ |U|-d-1-\kappa\ \ge\ (d-1)(\rho_X-1)-\kappa.\qedhere
\]
\end{proof}

\begin{remark}[caps and other free vertices]\label{rem:caps}
By Lemma~\ref{lem:uncap}, a free component $C$ that misses some facet and has $|B(C)|\le d$ consists of the vertices of a cap (Definition~\ref{def:capped}) that do not lie in the core. Free vertices also arise from larger facets. Let $G$ be an indecomposable facet of $Q$, and $Q'=\conv(Q\cup\{c\})$ with $c$ beyond $G$ only. Then $c$ is free. As in the proof of Proposition~\ref{prop:inv}(b), $\rho_X(Q')=\rho_X(Q)$, because the pyramid $\conv(G\cup\{c\})$ is indecomposable, and $\AD(Q')=\sum_{F\ne G}\Dep(F)$, the sum over the other facets of $Q$. So $\dim\AD$ and $\Phi$ can become smaller, and $\kappa$ larger. For example, let $Q$ be the product of an octahedron and a segment, $d=4$, and cap both octahedra in this way. Then $\rho_X=2$ before and after, while $\dim\AD$ decreases from $7$ to $5$, $\Phi$ from $6$ to $4$, and $\kappa$ increases from $0$ to $2$.
\end{remark}

\begin{example}[a polytope not covered by Corollary~\ref{cor:kappa}]\label{ex:rd}
The rhombic dodecahedron, the zonotope of the four body diagonals of the cube, has $n=14$, $t=12$, $\rho_X=4$, $\rho_Y=2$ and $\dim\AD=9$. It has no free vertex, so $\kappa=\rho_Y-1=1$. As $d=3$ and $\dim\AD=4\cdot2+1$, we have $b=1$ and $\kappa+b=2>d-2$, and Corollary~\ref{cor:kappa} does not apply. Theorems~A and~B give $\rho_X\le6$, and Theorem~\ref{thm:lef3} gives $\rho_X\le5$. The table in \S\ref{sec:comp}, item~5, shows how often Corollary~\ref{cor:kappa} applies in random samples.
\end{example}

\section{Dimension three}\label{sec:d3}

Here $Q$ is a $3$-polytope with $n$ vertices, $f_1=n+t-2$ edges and $t$ facets, and $k_F=|\V(F)|$. In this dimension Conjecture~\ref{conj} is true. \S\ref{sec:d3forms} rewrites it as a comparison of $\Rb(Q)$ with the spaces $\Rb(F)$ of the facets (\S\ref{sec:redraw}). \S\ref{sec:d3thm} states the injectivity theorem behind it, Theorem~\ref{thm:G3}, and deduces the conjecture and some consequences. \S\ref{sec:G3proof} proves Theorem~\ref{thm:G3}, and \S\ref{sec:d3context} relates the results to rigidity theory and to toric threefolds. Apart from the results of this section, the proof of the conjecture for $d=3$ uses only Sections~\ref{sec:setting} and~\ref{sec:conj}.

\subsection{Relations among the facet dependencies}\label{sec:d3forms}

\begin{definition}[differences of edge scalars]\label{def:theta}
Let $u$ be a redrawing of $Q$ with edge scalars $\lambda$. For a facet $F$ with vertices $g_1,\dots,g_k$, counterclockwise as seen from outside (indices modulo $k$), put
\begin{equation}\label{eq:theta}
\theta(u)_F=\big(\lambda_{g_{i-1}g_i}-\lambda_{g_ig_{i+1}}\big)_{i=1,\dots,k}\in\R^{\V(F)} .
\end{equation}
\end{definition}

\needspace{6\baselineskip}
\begin{theorem}\label{thm:d3}
Let $Q$ be a $3$-polytope.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\rho_X-\rho_Y=n-t$.
\item Let $\Rel(Q)$ be the kernel of the summation map $\bigoplus_F\Dep(F)\to\R^{\V(Q)}$, whose image is $\AD(Q)$. Then \eqref{eq:theta} defines isomorphisms $\theta:\Rb(Q)\to\Rel(Q)$ and $\theta_F:\Rb(F)\to\Dep(F)$ for each facet $F$, with $\theta(u)_F=\theta_F(u|_F)$. So the relations among the facet dependencies correspond to the Minkowski summands of $Q$ modulo homothety and translation, $\dim\Rel(Q)=\rho_X-1$, and $\dim\AD(Q)=\sum_F(k_F-3)-(\rho_X-1)$.
\item Conjecture~\ref{conj} for $Q$ is equivalent to Conjecture~\ref{conj} for $Q^\circ$ and to each of
\[
\rho_X+\rho_Y\le\frac{f_1}{3},\qquad 3(\rho_X-1)\le\sum_F(k_F-3),\qquad 3(\rho_Y-1)\le\sum_v(\deg v-3).
\]
\end{enumerate}
\end{theorem}

Remark~\ref{rem:d3diff}(1) gives a second proof of~(a), by rigidity theory.

\begin{proof}
(a) Altmann and van Straten \cite{AvS} attach to a $3$-polytope $Q$, rational or not, a complex with terms of dimension $(4-k)f_{k-1}(Q)$, $0\le k\le3$, $f_{-1}=1$. It is Whiteley's system for parallel redrawings \cite{Whi86}. Let $D^k(Q)$ be its cohomology; $D^0(Q)$ and $D^3(Q)$ vanish. $D^1(Q)$ is $\Rb(Q)$ \cite[Prop.~3.3, \S3.4]{AvS}, of dimension $\rho_X-1$. Polarity exchanges $D^1$ and $D^2$ up to duality \cite[Lemma~3.1]{AvS}, so $\dim D^2(Q)=\rho(Q^\circ)-1=\rho_Y-1$ by Lemma~\ref{lem:eik}(b). And $\dim D^2(Q)-\dim D^1(Q)$ is the Euler characteristic $4-3n+2f_1-t=t-n$ of the complex \cite[Remark~3.2]{AvS}.

(b) The coordinates of $\theta(u)_F$ have sum $0$, and $\sum_i(\lambda_{g_{i-1}g_i}-\lambda_{g_ig_{i+1}})g_i=\sum_i\lambda_{g_ig_{i+1}}(g_{i+1}-g_i)=0$, because the redrawn polygon closes. So $\theta(u)_F\in\Dep(F)$. It depends only on the edge scalars of $F$ and vanishes iff they are all equal, i.e.\ iff $u|_F$ is trivial. The same formula for redrawings of $F$ alone gives an injective map $\theta_F:\Rb(F)\to\Dep(F)$ between spaces of dimension $k_F-3$ (\S\ref{sec:redraw}), an isomorphism. In the sum over the facets, the contributions at each vertex cancel, as every edge enters it in one of its two facets and leaves it in the other. So $\theta(u)\in\Rel(Q)$. If $\theta(u)=0$, the edge scalars are constant on each facet, hence constant, since the facets are connected through edges; so $\theta$ is injective on $\Rb(Q)$. By Euler's formula $\sum_F(k_F-3)=2f_1-3t=2n-t-4$, and $\dim\AD(Q)=n-3-\rho_Y$. So $\dim\Rel(Q)=n-t-1+\rho_Y=\rho_X-1$ by (a), and $\theta$ is an isomorphism.

(c) By (a), $\dim\AD(Q)=n-3-\rho_Y=2n-t-3-\rho_X$. So the conjecture, $\dim\AD(Q)\ge2(\rho_X-1)$, reads $3(\rho_X-1)\le2n-t-4=\sum_F(k_F-3)$, i.e.\ $\rho_X+\rho_Y\le(n+t-2)/3=f_1/3$. Polarity exchanges $n$ and $t$, and $\rho_X$ and $\rho_Y$ (Lemma~\ref{lem:eik}(b)); so the first form is self-dual, and the third is the second for $Q^\circ$.
\end{proof}

\subsection{The conjecture in dimension three}\label{sec:d3thm}
The second form in Theorem~\ref{thm:d3}(c) compares the dimensions of $\R^3\otimes\Rb(Q)$ and $\bigoplus_F\Rb(F)$. We prove it by an injective map between these spaces. Here $\R^3$ is only a space of coefficients: an element $u$ of $\R^3\otimes\Rb(Q)$ is a triple $(u_1,u_2,u_3)$ of redrawings modulo trivial ones, with edge scalars $\lambda_{vw}\in\R^3$, and for $\varphi\in(\R^3)^*$ we write $\varphi\cdot u=\sum_j\varphi(e_j)u_j\in\Rb(Q)$. We use the same notation for faces and for $\R^2$ in place of $\R^3$. \emph{Generic} means outside a proper algebraic subset.

\begin{theorem}[generic injectivity]\label{thm:G3}
Let $Q$ be a $3$-polytope. For generic $\varphi=(\varphi_F)_F$, with $\varphi_F\in(\R^3)^*$ for each facet $F$, the linear map
\[
\Gamma_\varphi:\ \R^3\otimes\Rb(Q)\to\bigoplus_F\Rb(F),\qquad \Gamma_\varphi(u)_F=\varphi_F\cdot u|_F ,
\]
is injective. In other words, if the combination $\varphi_F\cdot u$ of three redrawings is trivial on $F$ for every facet $F$, then all three redrawings are trivial.
\end{theorem}

\begin{theorem}[the Lefschetz conjecture for $d=3$]\label{thm:lef3}
Let $Q$ be a $3$-polytope.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Conjecture~\ref{conj} holds for $Q$: $\dim\AD(Q)\ge2(\rho_X-1)$. Equivalently,
\[
f_0(Q)\ge1+2\rho_X+\rho_Y,\qquad\text{or}\qquad \rho_X+\rho_Y\le\frac{f_1}{3}.
\]
\item For generic $\psi=(\psi_F)_F$, $\psi_F\in(\R^2)^*$, the map
\[
\Lambda_\psi:\ \R^2\otimes\Rb(Q)\to\AD(Q),\qquad \Lambda_\psi(u)=\sum_F\psi_F\cdot\theta(u)_F ,
\]
is injective.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By Theorem~\ref{thm:G3}, $3(\rho_X-1)=\dim\big(\R^3\otimes\Rb(Q)\big)\le\sum_F\dim\Rb(F)=\sum_F(k_F-3)$. This is the second form in Theorem~\ref{thm:d3}(c). The first formula displayed is Proposition~\ref{prop:forms}(b).

(b) Whether $\Gamma_\varphi$ is injective does not change when each $\varphi_F$ is multiplied by a non-zero number. So $\Gamma_\varphi$ is injective for $\varphi_F=(\psi_F,1)$ with $\psi$ generic. Let $\Lambda_\psi(u_1,u_2)=0$. Then $\big(\psi_F\cdot\theta(u_1,u_2)_F\big)_F$ lies in $\Rel(Q)$, so it equals $-\theta(u_3)$ for some $u_3\in\Rb(Q)$ by Theorem~\ref{thm:d3}(b). For $u=(u_1,u_2,u_3)$ this says $\theta_F(\varphi_F\cdot u|_F)=0$ for every $F$. As $\theta_F$ is injective, $\Gamma_\varphi(u)=0$, so $u=0$.
\end{proof}

Part~(b) implies~(a): $\AD(Q)$ contains $d-1=2$ copies of $\Rb(Q)$. By Theorem~\ref{thm:d3}(b) it is the quotient of $\bigoplus_F\Dep(F)$ by a third copy.

\begin{corollary}[bounds]\label{cor:d3}
Let $Q$ be a $3$-polytope.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\displaystyle 1+n-t\ \le\ \rho_X\ \le\ 1+\Big\lfloor\frac{2n-t-4}{3}\Big\rfloor$, and the same with $\rho_Y$ in place of $\rho_X$ and $n$, $t$ exchanged. The lower bound is attained iff $\rho_Y=1$, the upper one for example by all simple and all simplicial polytopes.
\item $\rho_X\le1+\Phi(Q)$. So $\rho_X\le1+\varepsilon$ if $Q$ is the normalised member of a polar pair with Picard stage $\varepsilon$.
\item Let $X$ be a projective toric threefold over $\mathbb C$, with arbitrary singularities, and $Q$ a moment polytope of an ample line bundle on $X$, with $0\in\operatorname{int}Q$ after a rational translation, and $Y$ as in Proposition~\ref{prop:dict}. Then $\chi(X)\ge1+2\rk\Pic(X)+\rk\Pic(Y)$, and
\[
b_3(X)\ \le\ \tfrac12\big(b_4(X)-b_2(X)\big)=\tfrac12\big(\rk\Cl(X)-\rk\Pic(X)\big).
\]
\end{enumerate}
\end{corollary}
\begin{proof}
(a) The lower bound is Theorem~\ref{thm:d3}(a) with $\rho_Y\ge1$. The upper bound is the second form in Theorem~\ref{thm:d3}(c), with $\sum_F(k_F-3)=2n-t-4$. If $Q$ is simplicial, both sides of it are $1$. If $Q$ is simple, then $n=2t-4$ and $\rho_X=t-3$ (Theorem~\ref{thm:capped}(a)), and both sides are $t-3$. The statement for $\rho_Y$ is that for $Q^\circ$.

(b) This is Proposition~\ref{prop:forms}(a),(d) for $d=3$.

(c) The first inequality is Proposition~\ref{prop:forms}(c). By Remark~\ref{rem:d3diff}(3), $b_2(X)=\rho_X$, $b_3(X)=\rho_Y-1$ and $b_4(X)=t-3=\rk\Cl(X)$. With $n=t+\rho_X-\rho_Y$, the inequality $3(\rho_X+\rho_Y)\le n+t-2$ becomes $2(\rho_Y-1)\le t-3-\rho_X$.
\end{proof}

\begin{corollary}[equality]\label{cor:d3eq}
Let $Q$ be a $3$-polytope, and call $\rho_X+\rho_Y=f_1/3$ the case of equality.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f_0(Q)=2+2\rho_X$, equality in Theorem~A, holds iff $Q$ is simple.
\item If $\min(\rho_X,\rho_Y)\le2$, equality holds iff $Q$ is simplicial, simple, a capped or uncapped triangular prism, or the polar of one.
\item Let $H$ be a plane that meets the interior of $Q$ such that $Q\cap H$ is a triangle whose sides are edges of $Q$, and let $Q_1,Q_2$ be the two polytopes into which $H$ cuts $Q$. Then $\rho_X-1$, $\rho_Y$ and $f_1/3-\rho_X-\rho_Y$ for $Q$ are the sums of the corresponding numbers for $Q_1$ and $Q_2$. So equality holds for $Q$ iff it holds for $Q_1$ and for $Q_2$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) If $n=2+2\rho_X$, then $\rho_Y\le1$ by Theorem~\ref{thm:lef3}(a), so $\rho_Y=1$ and equality holds. The third form in Theorem~\ref{thm:d3}(c) is then an equality, so $\sum_v(\deg v-3)=0$ and $Q$ is simple. Conversely, a simple $Q$ has $n=2t-4$ and $\rho_X=t-3$.

(b) By Theorem~\ref{thm:d3}(c) and its proof, equality is preserved by polarity, and it means $\Phi(Q)=\rho_X-1$. So let $\rho_X\le2$. If $\rho_X=1$, equality means $\Phi(Q)=0$, i.e.\ $Q$ is simplicial (Corollary~\ref{cor:stage0}). If $\rho_X=2$, it means $\Phi(Q)=1$, and this is case~(c) of Proposition~\ref{prop:d3small}. The polars of the simplicial polytopes are the simple ones.

(c) Let $T=Q\cap H$. No facet $F$ of $Q$ meets both open half-spaces of $H$: otherwise $H$ would contain a point of $\relint F$, which lies on $\partial Q\cap H=\partial T$, hence on an edge of $Q$. So the facets of $Q_1$ and $Q_2$ are the facets of $Q$, each in one of them, and $T$ in both. The vertices of $Q$ on $H$ are those of $T$, and each edge of $Q$ is an edge of $Q_1$ or of $Q_2$, the sides of $T$ of both. So $n-3$, $t-2$ and $f_1-3$ are additive. Every redrawing is trivial on the triangle $T$, and the trivial ones already restrict onto the $4$-dimensional space of redrawings of $T$. Hence $\dim R(Q)=\dim R(Q_1)+\dim R(Q_2)-4$, and $\rho_X-1$ is additive. By Theorem~\ref{thm:d3}(a), $\rho_Y=(\rho_X-1)-(n-3)+(t-2)$ is additive, and so is $f_1/3-\rho_X-\rho_Y=(f_1-3)/3-(\rho_X-1)-\rho_Y$. For $Q_1$ and $Q_2$ the last number is non-negative by Theorem~\ref{thm:lef3}(a).
\end{proof}

\begin{question}[equality cases]\label{q:d3eq}
By Corollary~\ref{cor:d3eq}(c), a $3$-polytope that is cut into simple and simplicial polytopes by planes as in (c) attains equality. Are these all the equality cases? No others occurred in the computations (\S\ref{sec:comp}, item~9).
\end{question}

\subsection{Proof of Theorem~\ref{thm:G3}}\label{sec:G3proof}
The $\varphi$ with $\Gamma_\varphi$ injective form a Zariski-open set, since injectivity means that some maximal minor is non-zero. So it is enough to find one such $\varphi$ for each $Q$. We first treat polytopes with a triangular facet, and then reduce the general case to this one by cutting off a vertex.

\begin{lemma}[three blocks]\label{lem:blocks}
Let $F$ be a convex polygon whose vertex set is partitioned into three non-empty sets $V_1,V_2,V_3$ of consecutive vertices. Let $w_j$ be a redrawing of $F$ that vanishes at all vertices outside $V_j$. If $w_1+w_2+w_3$ is trivial, then $w_1=w_2=w_3=0$.
\end{lemma}
\begin{proof}
Let $w_1+w_2+w_3$ be $g\mapsto cg+\tau$. Then $w_j(g)=cg+\tau$ for $g\in V_j$. Exactly three edges $gg'$ of $F$ have their ends in different blocks. For such an edge, with $g\in V_j$ and $g'\notin V_j$, we have $w_j(g')=0$, so
\begin{equation}\label{eq:blocks}
cg+\tau=w_j(g)-w_j(g')\in\R(g-g').
\end{equation}
Suppose $c\ne0$ and put $o=-\tau/c$. By \eqref{eq:blocks}, $g-o\in\R(g-g')$, so $o$ lies on the line through $g$ and $g'$. Hence the lines of three edges of $F$ pass through $o$. But they are supporting lines of $F$, only two supporting lines pass through a point outside $F$, and at most two edge lines pass through a point of $F$. Suppose $c=0$ and $\tau\ne0$. By \eqref{eq:blocks}, three edges of $F$ are parallel to $\tau$, but a convex polygon has at most two edges in a given direction. So $c=0$ and $\tau=0$, and $w_j$ vanishes on $V_j$ too.
\end{proof}

\subsubsection*{Schnyder woods and heights}
Let $F_0$ be a triangular facet of $Q$. The graph of $Q$ is planar and $3$-connected, by Steinitz's theorem \cite{Zie95}. We draw it in the plane with outer face $F_0$; the other facets are its \emph{inner} faces. Let $a_1,a_2,a_3$ be the vertices of $F_0$ in clockwise order, and attach to each $a_j$ a half-edge pointing into the outer face. An \emph{angle} is a pair of a vertex $v$ and a face $F\ni v$; it is \emph{inner} if $F$ is. In the following $\{i,j,k\}=\{1,2,3\}$.

\begin{definition}[Felsner \cite{Fel01}]\label{def:schnyder}
A \emph{Schnyder wood} with special vertices $a_1,a_2,a_3$ is an orientation and colouring of the edges with colours $1,2,3$, where an edge may be oriented in both directions with two different colours, such that
\begin{enumerate}[label=\textup{(W\arabic*)}]
\item the half-edge at $a_j$ is outgoing of colour $j$;
\item each vertex $v$ has exactly one outgoing edge $e_j(v)$ of each colour $j$, and $e_1(v),e_2(v),e_3(v)$ are in clockwise order; the edges coming into $v$ with colour $j$ lie in the closed sector between $e_i(v)$ and $e_k(v)$ that does not contain $e_j(v)$;
\item no inner face is bounded by a directed cycle in one colour.
\end{enumerate}
\end{definition}

Schnyder introduced these structures for triangulations. Every $3$-connected plane graph has a Schnyder wood for any three special vertices on the outer face \cite{Fel01}, and we fix one. Label an angle at $v$ by $j$ if it lies in the sector between $e_i(v)$ and $e_k(v)$ that does not contain $e_j(v)$. The outgoing edges of colour $i$, followed from $v$, form a path $\gamma_i(v)$ from $v$ to $a_i$, and $\gamma_1(v),\gamma_2(v),\gamma_3(v)$ have only $v$ in common \cite{Fel03}. For $v\notin F_0$ they divide the disc bounded by $F_0$ into three closed regions. Let $\Omega_j(v)$ be the one bounded by $\gamma_i(v)$, $\gamma_k(v)$ and the edge $a_ia_k$ (Figure~\ref{fig:regions}). For $v=a_j$ the paths $\gamma_i(a_j),\gamma_k(a_j)$ are the edges $a_ja_i$, $a_ja_k$, by (d) below. Accordingly $\Omega_j(a_j)$ is the whole disc, and $\Omega_i(a_j)$, $\Omega_k(a_j)$ are the edges $a_ja_k$, $a_ja_i$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9,>=stealth]
\coordinate (a1) at (0,3.6); \coordinate (a2) at (3.6,-1.6); \coordinate (a3) at (-3.6,-1.6); \coordinate (v) at (0,0.2);
\draw[thick] (a1)--(a2)--(a3)--cycle;
\draw[very thick,red!75!black,->] (v)--(0.25,1.0); \draw[very thick,red!75!black] (0.25,1.0)--(-0.12,1.9)--(0.12,2.7)--(a1);
\draw[very thick,green!45!black,->] (v)--(0.85,-0.05); \draw[very thick,green!45!black] (0.85,-0.05)--(1.6,-0.7)--(2.5,-0.95)--(a2);
\draw[very thick,blue!75!black,->] (v)--(-0.8,-0.1); \draw[very thick,blue!75!black] (-0.8,-0.1)--(-1.5,-0.75)--(-2.5,-0.9)--(a3);
\foreach \p in {(0.25,1.0),(-0.12,1.9),(0.12,2.7),(0.85,-0.05),(1.6,-0.7),(2.5,-0.95),(-0.8,-0.1),(-1.5,-0.75),(-2.5,-0.9),(a1),(a2),(a3)} \fill \p circle (1.4pt);
\fill (v) circle (2pt);
\draw[red!75!black,->] (a1)--(0,4.1); \draw[green!45!black,->] (a2)--(4.05,-1.87); \draw[blue!75!black,->] (a3)--(-4.05,-1.87);
\node[left] at (-0.05,3.75) {$a_1$}; \node[above right] at (3.6,-1.6) {$a_2$}; \node[above left] at (-3.6,-1.6) {$a_3$};
\node[red!75!black,right] at (0.1,1.75) {$\gamma_1(v)$}; \node[green!45!black,above] at (1.85,-0.62) {$\gamma_2(v)$}; \node[blue!75!black,above] at (-1.85,-0.68) {$\gamma_3(v)$};
\node at (0,-1.1) {$\Omega_1(v)$}; \node at (-0.95,1.15) {$\Omega_2(v)$}; \node at (1.2,0.75) {$\Omega_3(v)$};
\node[scale=.75] at (0,-0.38) {$1$}; \node[scale=.75] at (-0.3,0.5) {$2$}; \node[scale=.75] at (0.5,0.42) {$3$};
\node[scale=.9] at (0,-0.03) {$v$};
\end{tikzpicture}
\caption{The paths and regions of a vertex $v$. An angle at $v$ in the region $\Omega_j(v)$ has label $j$.}\label{fig:regions}
\end{figure}

We use the following facts \cite[Theorem~1, Lemma~1 with its corollary, Lemma~2]{Fel03}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At each vertex $v\notin F_0$ all three labels occur.
\item Around each inner face all three labels occur, each on consecutive angles.
\item For all vertices $v,w$: $\Omega_j(w)\subseteq\Omega_j(v)$ if and only if $w\in\Omega_j(v)$.
\item All inner angles at $a_j$ have label $j$.
\end{enumerate}
They imply, for an inner face $F$ and a vertex $v$ of $F$,
\begin{equation}\label{eq:label}
\text{the angle of $F$ at $v$ has label $j$}\iff F\subseteq\Omega_j(v).
\end{equation}
If $v\notin F_0$, then near $v$ the region $\Omega_j(v)$ is the sector between $e_i(v)$ and $e_k(v)$ that does not contain $e_j(v)$, and $F$ lies in exactly one of the three regions. If $v=a_j$, then by (d) all inner angles at $v$ have label $j$, while $\Omega_j(a_j)$ contains all inner faces and $\Omega_i(a_j)$, $\Omega_k(a_j)$ contain none.

\begin{lemma}[heights]\label{lem:heights}
For a vertex $v$ let $\omega_j(v)$ be the number of inner faces in $\Omega_j(v)$. For an inner face $F$ put
\[
\omega_j(F)=\max_{v\in\V(F)}\omega_j(v),\qquad \V_j(F)=\{v\in\V(F):\omega_j(v)=\omega_j(F)\}.
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each inner face $F$, the sets $\V_1(F),\V_2(F),\V_3(F)$ are non-empty, consist of consecutive vertices, and partition $\V(F)$.
\item For each vertex $v\notin F_0$ and each $j$ there is an inner face $F$ with $v\in\V_j(F)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix an inner face $F$ and $j$. By fact~(b) some $v\in\V(F)$ has label $j$ in $F$, and $F\subseteq\Omega_j(v)$ by \eqref{eq:label}. Let $w\in\V(F)$. Then $w\in\Omega_j(v)$, so $\Omega_j(w)\subseteq\Omega_j(v)$ by fact~(c), and $\omega_j(w)\le\omega_j(v)$. If $w$ also has label $j$ in $F$, then $\omega_j(w)=\omega_j(v)$ by symmetry. If not, then $F\not\subseteq\Omega_j(w)$ by \eqref{eq:label}, so $\omega_j(w)<\omega_j(v)$. Hence $\V_j(F)$ is the set of vertices with label $j$ in $F$, and (a) is fact~(b). For (b), $v$ has an angle with label $j$ by fact~(a), and all faces at $v\notin F_0$ are inner.
\end{proof}

\subsubsection*{Polytopes with a triangular facet}
Every redrawing of $Q$ is trivial on the triangle $F_0$. So each class in $\Rb(Q)$ has exactly one representative in
\[
W=\{u\in R(Q):\ u_v=0\text{ for }v\in F_0\},
\]
and we identify $\Rb(Q)$ with $W$. In this part $u|_F$, for $u\in W$, is the actual restriction and not its class in $\Rb(F)$. For $j=1,2,3$ and an integer $h\ge0$ let
\[
W_j^h=\{u\in W:\ u_v=0\text{ whenever }\omega_j(v)<h\}.
\]
Then $W=W_j^0\supseteq W_j^1\supseteq\cdots$, and $W_j^h=0$ for large $h$. By the definition of $\omega_j(F)$ and $\V_j(F)$, for an inner face $F$ and $u\in W_j^h$,
\begin{equation}\label{eq:filt}
u|_F=0\ \text{ if }\omega_j(F)<h,\qquad u|_F\text{ vanishes outside }\V_j(F)\ \text{ if }\omega_j(F)=h .
\end{equation}
Moreover,
\begin{equation}\label{eq:step}
\text{if }u\in W_j^h\text{ and }u|_F=0\text{ for all inner }F\text{ with }\omega_j(F)=h,\text{ then }u\in W_j^{h+1}.
\end{equation}
To see this, let $\omega_j(v)=h$. If $v\in F_0$, then $u_v=0$ as $u\in W$. Otherwise $v\in\V_j(F)$ for some inner $F$ by Lemma~\ref{lem:heights}(b). Then $\omega_j(F)=\omega_j(v)=h$, so $u|_F=0$ and $u_v=0$.

\emph{A one-parameter family.} Choose a basis $\mathcal B_j$ of $W$ adapted to the $j$-th filtration: each $b\in\mathcal B_j$ has a height $|b|$ with $b\in W_j^{|b|}$, and for each $h$ the elements of height $h$ form a basis of $W_j^h$ modulo $W_j^{h+1}$. For $z>0$ put
\[
\varphi_F(z)=\big(z^{\omega_1(F)},\,z^{\omega_2(F)},\,z^{\omega_3(F)}\big)\quad(F\ne F_0),\qquad \varphi_{F_0}(z)=0 .
\]
The value on $F_0$ does not matter, as $\Rb(F_0)=0$. Write $u\in\R^3\otimes W$ as a triple $(u_1,u_2,u_3)$ with
\[
u_j=\sum_{b\in\mathcal B_j}x_{j,b}\,z^{-|b|}\,b,\qquad x_{j,b}\in\R .
\]
For fixed $z>0$, $x\mapsto u$ is an isomorphism $\R^{3\dim W}\to\R^3\otimes W$, and
\begin{equation}\label{eq:family}
\varphi_F(z)\cdot u|_F=\sum_{j=1}^3\sum_{b\in\mathcal B_j}x_{j,b}\,z^{\,\omega_j(F)-|b|}\,b|_F .
\end{equation}
If $|b|>\omega_j(F)$, then $b|_F=0$ by \eqref{eq:filt}. So only non-negative powers of $z$ occur in \eqref{eq:family}. Taking classes in $\Rb(F)$ gives a linear map $N(z):\R^{3\dim W}\to\bigoplus_{F\ne F_0}\Rb(F)$ whose entries are polynomials in $z$, and for $z>0$, $N(z)$ is $\Gamma_{\varphi(z)}$ composed with an isomorphism.

\emph{$N(0)$ is injective.} At $z=0$ only the terms with $|b|=\omega_j(F)$ remain. So $N(0)x$ has the component at $F$
\[
\text{the class of }\ \sum_{j=1}^3y_{j,\omega_j(F)}\big|_F\ \text{ in }\Rb(F),\qquad y_{j,h}=\sum_{b\in\mathcal B_j,\ |b|=h}x_{j,b}\,b\ \in W_j^h .
\]
Let $N(0)x=0$. Then for each inner face $F$ the redrawing $\sum_jy_{j,\omega_j(F)}|_F$ of $F$ is trivial. By \eqref{eq:filt} its $j$-th term vanishes outside $\V_j(F)$. By Lemma~\ref{lem:heights}(a), Lemma~\ref{lem:blocks} applies, and $y_{j,\omega_j(F)}|_F=0$ for all $j$ and all inner $F$. Now fix $j$ and $h$. We have shown that $y_{j,h}|_F=0$ for all inner $F$ with $\omega_j(F)=h$, so $y_{j,h}\in W_j^{h+1}$ by \eqref{eq:step}. The elements of $\mathcal B_j$ of height $h$ are linearly independent modulo $W_j^{h+1}$, so $x_{j,b}=0$ for all of them. This holds for all $j$ and $h$, so $x=0$.

Some maximal minor of $N(z)$ is therefore non-zero at $z=0$. It is a polynomial in $z$, so it is non-zero for all small $z>0$. For such $z$, $N(z)$ is injective, and so is $\Gamma_{\varphi(z)}$. This proves Theorem~\ref{thm:G3} for polytopes with a triangular facet.

\subsubsection*{Polytopes without a triangular facet}
Let $Q$ have no triangular facet. As $\sum_Fk_F=\sum_v\deg v=2f_1$, Euler's formula gives
\[
\sum_F(4-k_F)+\sum_v(4-\deg v)=4(t-f_1+n)=8 .
\]
The first sum is $\le0$, so $Q$ has a vertex $v$ of degree $3$. Let $w_1,w_2,w_3$ be its neighbours and $F_1,F_2,F_3$ the facets at $v$. Fix $0<\alpha<1$, and let $\widehat Q$ be obtained from $Q$ by cutting off $v$ with the plane through
\[
v_l=v+\alpha(w_l-v),\qquad l=1,2,3 .
\]
The facets of $\widehat Q$ are those of $Q$, with $F_1,F_2,F_3$ truncated, and the triangle $T=\conv(v_1,v_2,v_3)$. Its edges are those of $Q$, with $vw_l$ shortened to $v_lw_l$, and the three sides of $T$, one in each of $F_1,F_2,F_3$.

\emph{Choice of $\varphi$.} By the previous part, the $\widehat\varphi$ with $\Gamma_{\widehat\varphi}$ injective for $\widehat Q$ form a non-empty Zariski-open set. So do the $\widehat\varphi$ for which $\widehat\varphi_{F_1},\widehat\varphi_{F_2},\widehat\varphi_{F_3}$ are linearly independent. So there is a $\widehat\varphi$ in both sets. Let $\varphi$ be $\widehat\varphi$ without the component $\widehat\varphi_T$. We show that $\Gamma_\varphi$ is injective for $Q$.

\emph{Extending a kernel element.} Let $u\in\R^3\otimes R(Q)$ represent an element of $\ker\Gamma_\varphi$, with edge scalars $\lambda_e\in\R^3$, so that $u_x-u_y=\lambda_{xy}\otimes(x-y)$ for every edge $xy$. That $\varphi_F\cdot u|_F$ is trivial means that there is a number $c_F$ with $\varphi_F(\lambda_e)=c_F$ for all edges $e$ of $F$ (\S\ref{sec:redraw}). As $\varphi_{F_1},\varphi_{F_2},\varphi_{F_3}$ are linearly independent, there is a unique $\mu\in\R^3$ with $\varphi_{F_l}(\mu)=c_{F_l}$ for $l=1,2,3$. Define $\widehat u$ on $\V(\widehat Q)$ by $\widehat u_x=u_x$ for $x\in\V(Q)\setminus\{v\}$ and
\[
\widehat u_{v_l}=u_v+\mu\otimes(v_l-v)=u_v+\alpha\,\mu\otimes(w_l-v).
\]
Edges of $Q$ not containing $v$ keep their scalars. A side of $T$ has $\widehat u_{v_l}-\widehat u_{v_m}=\mu\otimes(v_l-v_m)$, so its scalar is $\mu$. For the edge $v_lw_l$, $\widehat u_{w_l}-\widehat u_{v_l}=(\lambda_{vw_l}-\alpha\mu)\otimes(w_l-v)$ and $w_l-v_l=(1-\alpha)(w_l-v)$, so its scalar is
\[
\lambda'_l=\frac{\lambda_{vw_l}-\alpha\mu}{1-\alpha}.
\]
Hence $\widehat u\in\R^3\otimes R(\widehat Q)$. For each facet $F\ne T$ of $\widehat Q$, $\varphi_F$ still takes the value $c_F$ on all edge scalars. This is clear unless $F$ is one of $F_1,F_2,F_3$. For these $\varphi_F(\mu)=c_F$, and if $w_l\in F$, then $\varphi_F(\lambda'_l)=(c_F-\alpha c_F)/(1-\alpha)=c_F$. The facet $T$ gives no condition, as $\Rb(T)=0$. So $\widehat u$ represents an element of $\ker\Gamma_{\widehat\varphi}$.

\emph{Conclusion.} By the choice of $\widehat\varphi$, $\widehat u$ is trivial: all its edge scalars are equal to one $c\in\R^3$. So $\mu=c$ and $\lambda'_l=c$, and $\lambda_{vw_l}=(1-\alpha)c+\alpha c=c$ for $l=1,2,3$. The other edge scalars of $u$ are edge scalars of $\widehat u$, so they equal $c$ as well, and $u$ is trivial. Hence $\Gamma_\varphi$ is injective. This proves Theorem~\ref{thm:G3}. \qed

\subsection{Rigidity, toric threefolds, and an open question}\label{sec:d3context}

\begin{remark}[rigidity, Theorem~A, toric threefolds]\label{rem:d3diff}
\begin{enumerate}[leftmargin=*]
\item \emph{Plane frameworks.} Project the edge framework of $Q$ generically to a plane. The infinitesimal motions of the projection, turned by a right angle, are its parallel redrawings, and these correspond to the redrawings of $Q$ modulo vertical translations \cite[Thm.~6.4]{Whi86}. So the motions modulo the trivial ones have dimension $\rho_X-1$. The self-stresses correspond to the liftings modulo affine functions on the plane (Maxwell--Cremona \cite{CW94}), i.e.\ to $\AD(Q)^\perp$ modulo a space of dimension $3$. So they have dimension $\rho_Y$. Rank--nullity reads $2n-3-(\rho_X-1)=f_1-\rho_Y$, which is Theorem~\ref{thm:d3}(a). The lower bound $\rho_X\ge1+n-t$ in Corollary~\ref{cor:d3}(a) is \cite[Cor.~3.3]{Whi86}. In particular, a $3$-polytope with more vertices than facets is decomposable \cite[Cor.~7.4]{Whi86}, \cite[\S6]{Smi87}. For $d\ge4$ the Euler characteristic in the proof of Theorem~\ref{thm:d3}(a) also involves $D^2,\dots,D^{d-2}$, so that proof gives no formula for $\rho_X-\rho_Y$.
\item \emph{Theorem~A for $d=3$.} By Theorem~\ref{thm:d3}(a), $\Phi(Q)=t-2-2\rho_Y$ and $\Phi(Q^\circ)=n-2-2\rho_X$. So Theorem~A for $Q$ is the inequality $\Phi(Q^\circ)\ge0$ of Corollary~\ref{cor:stage0}. Applied to $Q$ and $Q^\circ$, it gives $\rho_X+\rho_Y\le\min(n,t)-2$. This number is at least $f_1/3$, with equality only for simple or simplicial $Q$. For the rhombic dodecahedron, $\min(n,t)-2=10$, $f_1/3=8$ and $\rho_X+\rho_Y=6$. If $t\ge2n-6$, the upper bound in Corollary~\ref{cor:d3}(a) gives $\rho_X=1$; this is a criterion of Smilansky \cite[\S6]{Smi87}.
\item \emph{Betti numbers.} For rational $Q$, $b_1(X)=b_5(X)=0$, $b_2(X)=\rho_X$, $b_3(X)=\rho_Y-1$ and $b_4(X)=t-3$ (\cite[Prop.~27]{BGS} and Theorem~\ref{thm:d3}(a)); $b_3(X)$ is the Hodge number $h^{2,1}(X)$ of \cite{AvS}. Of $b_2$, $b_3$ and $b_4$, only $b_4$ is determined by the combinatorial type of $Q$ (Example~\ref{ex:notcomb}; cf.\ \cite{McC89}).
\end{enumerate}
\end{remark}

\begin{remark}[flexes]\label{rem:wedge}
Triangulating the facets without new vertices gives an isostatic framework (Dehn, Alexandrov; see \cite{Whi84}). So the edge framework of $Q$ has $\sum_F(k_F-3)$ independent non-trivial infinitesimal flexes, while a generic plane projection has $\rho_X-1$ (Remark~\ref{rem:d3diff}(1)). By Theorem~\ref{thm:lef3} and the second form in Theorem~\ref{thm:d3}(c), \emph{the edge framework of a convex $3$-polytope has at least three times as many independent flexes as its generic plane projections.} Two redrawings $a,u\in R(Q)$ give a flex $m_v=a_v\times u_v$, since $m_v-m_w=(a_v-a_w)\times u_v+a_w\times(u_v-u_w)$ is orthogonal to $v-w$. For constant $a$ these are the flexes of \cite[Thm.~5.6]{Whi86}; trivial $a,u$ give trivial flexes.
\end{remark}

\begin{question}[flexes from pairs of redrawings]\label{q:wedge}
Do the flexes $a\times u$, $a,u\in R(Q)$, span at least $3(\rho_X-1)$ dimensions modulo trivial flexes, for every $3$-polytope $Q$? A positive answer would give another proof of Theorem~\ref{thm:lef3}(a), with explicit flexes. The bound held for all $191$ polytopes tested (\S\ref{sec:comp}, item~6), with equality for the cube, the hexagonal prism and the capped prism.
\end{question}

\section{Computational evidence}\label{sec:comp}

All quantities were computed exactly: facets in rational arithmetic, dependence spaces by exact nullspaces, ranks modulo two primes near $2^{31}$. $\rho_X=t-d-\dim\sum_v\operatorname{LinDep}\{m_F:F\ni v\}$ and $\rho_Y=n-d-\dim\AD(Q)$. For example, the $4$-cube has $\rho_X=4$ and $\Phi=8$, and the $3$-dimensional capped prism has $(n,t,\rho_X,\rho_Y)=(8,9,2,3)$. No counterexample to Conjecture~\ref{conj} was found; for $d=3$ the conjecture is Theorem~\ref{thm:lef3}.

\begin{enumerate}[leftmargin=*]
\item \textbf{Conjecture~\ref{conj} and Theorem~A}. Families: random subsets of $\{-2,\dots,2\}^d$; Minkowski sums of lattice polygons in coordinate planes and segments; zonotopes with generators in $\{0,\pm1\}^d$; sums of small lattice simplices in special position; prismatoids; and the polar of each, rescaled to be integral. Tested: $2{,}788$ ($d=3$), $1{,}027$ ($d=4$), $245$ ($d=5$). Of these, $568$, $146$ and $47$ have $\rho_X,\rho_Y\ge2$. Theorem~\ref{thm:d3}(a) held in all $2{,}788$ cases with $d=3$.
\item \textbf{Conjecture~\ref{conj} on reflexive polytopes}, both members of each pair. Minimum of $\Phi$ for each value of $\rho_X$, with the bound $(d-2)(\rho_X-1)$ in parentheses:
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\toprule
sample (number of polytopes) & $\rho_X=2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
\midrule
$d=3$, $S\subset\{0,\pm1\}^3$ ($3{,}658$) & $1$ \,($1$) & $2$ \,($2$) & $3$ \,($3$) & $4$ \,($4$) & -- & --\\
$d=4$, roots ($3{,}132$) & $2$ \,($2$) & $4$ \,($4$) & $7$ \,($6$) & $9$ \,($8$) & $14$ \,($10$) & --\\
$d=4$, $S\subset\{0,\pm1\}^4$ ($48$) & $2$ \,($2$) & $6$ \,($4$) & $9$ \,($6$) & -- & -- & --\\
$d=5$, roots ($2{,}028$) & $7$ \,($3$) & $11$ \,($6$) & $15$ \,($9$) & $22$ \,($12$) & $29$ \,($15$) & $44$ \,($18$)\\
\bottomrule
\end{tabular}
\end{center}
Polytopes are $\conv(S)$; ``roots'' means random $S\subset\{\pm e_i\}\cup\{e_i-e_j\}$, a totally unimodular set. Non-reflexive polytopes (random Minkowski sums, prisms, subsets of $\{-1,0,1\}^d$): $1{,}479$ ($d=3$), $1{,}489$ ($d=4$), $798$ ($d=5$). In $275$ random $4$-polytopes with $\rho_X\ge2$ every indecomposable non-simplex facet was capped; $\Phi$ dropped by up to $3$, never below the bound. The polytopes of Proposition~\ref{prop:sharp} were computed for $d=3$, $k\le7$; $d=4$, $k\le4$; and $d=5$, $k\le3$. The example in Remark~\ref{rem:caps} was computed.
\item \textbf{Theorem~\ref{thm:engine}}. Random reflexive polytopes from root subsets and from $\{-1,0,1\}^4$: $7{,}906$ ($d=4$), $9{,}438$ ($d=5$), $720$ ($d=6$). Equality $\Phi=d-2$ with $\rho_X\ge2$ occurred only for uncapped prisms $\Delta_{d-1}\times\Delta_1$.
\item \textbf{Lemma~\ref{lem:HI}}. The mixed-volume form, computed from a boundary triangulation, has rank $\rho_X$ on $R(Q)/M$ for the octahedron, the square pyramid, the capped prism, the rhombic dodecahedron, octahedron$\times I$, and $170$ random Minkowski sums of small lattice simplices ($d=3,4$, $\rho_X$ up to $5$).
\item \textbf{Theorem~B}. Part~(a) and Lemma~\ref{lem:uncap} were tested on $644+223$ polytopes ($d=3,4$) with $\rho_X\ge2$ and on $255$ capped ones. Uncapping was carried out at least $77$ times; $\rho_X$ and $\dim\AD$ were always preserved and $|B|$ was always $d$. There were $337$ free components with $|B|\ge d+1$. Coverage of Corollary~\ref{cor:kappa} among polytopes with $\rho_X\ge3$ and $\dim\AD(Q)\le6(d-1)$:
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
\toprule
 & tested & $\kappa=0$ & Corollary~\ref{cor:kappa} applies & conjecture violated\\
\midrule
$d=3$ & $603$ & $487$ & $512$ & $0$\\
$d=4$ & $66$ & $62$ & $64$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
\item \textbf{Question~\ref{q:wedge}}. $186$ random $3$-polytopes and $5$ named ones: no failure. The motions $a\times u$ spanned all flexes in $62$ cases.
\item \textbf{Picard numbers and normal fans.} (i) Lemma~\ref{lem:eik} and Proposition~\ref{prop:dict}(b): $60$ rational polytopes ($d=3,4$; sums of two random rational point sets, translated so that $0$ is interior) with $\dim\AD(Q)>0$, none of them Fano and $14$ with $-K_Y$ not $\mathbb Q$-Cartier. For each, $\rk\Pic(Y)$ computed from the primitive generators, the type-cone dimension of $Q^\circ$, and $n-d-\dim\AD(Q)$ agreed. The example of Remark~\ref{rem:eikL} was computed. (ii) Lemma~\ref{lem:fc}: both bounds held for random adjacent vertex and facet orders on $60$ random rational polytopes. (iii) Lemma~\ref{lem:fan}: $\rho(P)=\dim K(P)-d+1$ on $22$ polytopes with $d=3,4$, two members of each of $11$ normal classes. In $d=4$, for $21$ normal classes $\{A+sB\}_{s>0}$ and $\{A+B+sC\}_{s>0}$ of sums of random lattice polytopes ($\rho_X=2,3$), $\dim\AD$ was computed as the rank of a polynomial matrix in $s$: it is constant for all $s>0$. Example~\ref{ex:notcomb} was computed, including the identity of the vertex--facet incidences.
\item \textbf{Small Picard stage and the tools.} Random polytopes $\conv(S)$, with facets computed exactly. In $d=3$: subsets of $\{-2,\dots,2\}^3$ and of $\{-1,0,1\}^3$, Minkowski sums of two random lattice segments or triangles, and triangular prisms $T+[0,h]$ with up to two random lattice points beyond each end; $3{,}684$ distinct polytopes, $1{,}615$ of them with $\rho_X\ge2$. In $d=4$: subsets of $\{-1,0,1\}^4$ and of $\{-2,\dots,2\}^4$, sums with a segment, and prisms over random lattice $3$-polytopes with up to two extra points beyond the ends; $599$ distinct polytopes, $96$ with $\rho_X\ge2$. (i) Corollary~\ref{cor:stage0}: always $\Phi\ge0$, and $\Phi=0$ exactly for the simplicial ones ($875$ and $138$). (ii) Proposition~\ref{prop:d3small}: the $2{,}757$ three-dimensional polytopes with $\Phi\le1$ split as $875$, $604$ and $1{,}278$ into cases (a), (b) and (c), with the stated values of $\Phi$, $\rho_X$ and $\dim\AD$; in case (c) the three quadrilaterals always formed a belt whose ends are two triangles. (iii) Lemmas~\ref{lem:red}(c), \ref{lem:graphs}, \ref{lem:dense}, \ref{lem:eff} and~\ref{lem:rigid}, applied to $Q$ itself ($D=d$): exact redundancies, by dynamic programming over vertex subsets, of the $3{,}684$ and $575$ polytopes with at most $12$ vertices. Every polytope with a $2$-constructible graph had $\rho_X=1$. Among polytopes with at least $2D$ vertices, $r=2D-3$ occurred exactly for the $609$ and $46$ combinatorial prisms $\Delta_{D-1}\times\Delta_1$, and every $3$-polytope with $r\le3$ and at least $6$ vertices was a triangular prism. (iv) Lemmas~\ref{lem:book}, \ref{lem:onefacet} and~\ref{lem:short} in $d=4$: the redundancies of $1{,}962$ non-simplex facets were computed. Always $\Phi(Q)\ge\delta(F)$, and $\rho_X=1$ in all $217$ cases with $\delta(F)\ge\Phi(Q)$ and all $432$ cases with $r(F)=|\V(F)|-2$ and $\delta(F)\ge\Phi(Q)-1$.
\item \textbf{Section~\ref{sec:d3}.} $14{,}000$ $3$-polytopes in four samples, distinct up to translation within each sample: hulls of random lattice points, their polars, Minkowski sums and zonotopes, and some of these with random facets capped. Facets were computed in integer arithmetic, ranks modulo $2^{31}-1$. $8{,}004$ have $\rho_X\ge2$, $3{,}077$ have $\rho_X,\rho_Y\ge2$ and $35$ have $\rho_X,\rho_Y\ge4$. For random $\varphi$ and $\psi$ the maps $\Gamma_\varphi$ and $\Lambda_\psi$ of Theorems~\ref{thm:G3} and~\ref{thm:lef3} were injective in all cases. Theorem~\ref{thm:d3}(a),(b) and Corollary~\ref{cor:d3eq}(a) held in all cases, and Corollary~\ref{cor:d3eq}(c) in $3{,}824$ cuts. All $5{,}147$ equality cases were simple, simplicial, or cut into simple and simplicial polytopes (Question~\ref{q:d3eq}).
\end{enumerate}

\appendix

\section{Proof of Theorem~\texorpdfstring{\ref{thm:engine}}{3.4}(b)}\label{app:b}

In this appendix $Q$ is a $d$-polytope, with $d\ge4$ unless stated otherwise. We use the tools \ref{T:book}--\ref{T:eff} of \S\ref{sec:redundancy}.

\begin{lemma}[prism rigidity]\label{lem:rigid}
Let $G$ be a $D$-polytope, $D\ge3$, with at least $2D$ vertices. Then $r(G)\ge2D-3$, with equality if and only if $G$ is combinatorially $\Delta_{D-1}\times\Delta_1$. In particular, a facet $F$ of $Q$ with at least $2d-2$ vertices has $\delta(F)\ge d-3$, with equality if and only if $F$ is a combinatorial prism $\Delta_{d-2}\times\Delta_1$.
\end{lemma}
\begin{proof}
The inequality is \ref{T:dense}.

\emph{The prism has $r=2D-3$.} Let $G=\Delta_{D-1}\times\Delta_1$ with ends $\{a_i\}$, $\{b_i\}$ and side edges $a_ib_i$. Its facets are the ends $A,B$ and the side facets $S_l=\conv(a_i,b_i:i\ne l)$. The facets through $a_i$ are $A$ and the $S_l$, $l\ne i$. Inside $\aff A$, the planes $\aff S_l$ cut out the faces of the simplex $A$, and $\bigcap_{l\ne i}\aff S_l$ is the line $a_ib_i$. So $a_i$ is redundant with respect to an earlier set $E$ if and only if $A$ and every $S_l$ ($l\ne i$) contain a vertex of $E$. That is: $E$ contains some $a_j$, and $E\not\subset\{a_l,b_l\}$ for every $l\ne i$; symmetrically for $b_i$. In an adjacent order $v_0,v_1,\dots$ with $v_0=a_1$, either $v_1=b_1$, and then $v_2\notin\{a_1,b_1\}$ is not redundant since its earlier set lies in $\{a_1,b_1\}$; or $v_1=a_j$, and then the first $b$-vertex is not redundant. Together with $v_1$, at least two vertices are not redundant, so $r\le2D-3$.

\emph{Equality forces a prism}, by induction on $D$. For $D=3$, $r(G)=3$, and \ref{T:eff} with $|\V(G)|\ge6$ gives the triangular prism. Let $D\ge4$, let $H$ be a facet of $G$ with the largest number $h$ of vertices, and let $O=\V(G)\setminus\V(H)$; write $m=|\V(G)|\ge2D$.
\begin{itemize}[leftmargin=*]
\item If $h\le2D-4$, every facet has at most $2(D-1)-1$ vertices. The proof of Proposition~\ref{prop:facetsize}, one dimension lower, gives an adjacent order of $\V(G)$ in which every vertex after the second has two earlier neighbours, so $r(G)=m-2\ge2D-2$.
\item If $|O|=1$, $G=\pyr(H,x)$. List $x$, then $\V(H)$ by breadth-first search: $r(G)=m-2\ge2D-2$.
\item Otherwise $h\ge2D-3$ and $|O|\ge2$. List $\V(H)$ first, in an order with $r(H)$ redundant vertices (still redundant in $G$ by \ref{T:red}). Then list $O$ by breadth-first search from a vertex adjacent to $H$; $O$ spans a connected subgraph (Lemma~\ref{lem:conn}). The $j$-th vertex from the end has at most $j-1$ later neighbours, so at least $D-j+1$ earlier ones. Hence the last $\min(|O|,D-1)$ vertices are redundant. As $h\ge2(D-1)-1$, \ref{T:dense} gives $r(H)\ge2D-5$. If $|O|\ge3$ then, as $D-1\ge3$, $r(G)\ge2D-5+3$. If $|O|=2$ and $r(H)\ge2D-4$, then $r(G)\ge2D-2$.
\end{itemize}
So if $r(G)=2D-3$, then $|O|=2$, $r(H)=2D-5$ and $h=m-2\ge2(D-1)$. By induction $H\cong\Delta_{D-2}\times\Delta_1$, so $h=2D-2$ and $m=2D$. Since $r(G)<m-2$, the graph of $G$ is not $2$-constructible, and $G\cong\Delta_{D-1}\times\Delta_1$ by \ref{T:2d}. For a facet $F$ of $Q$ use $D=d-1$ and $\delta=r-(D-1)$.
\end{proof}

\begin{proposition}[structure of capped prisms]\label{prop:structure}
Let $Q$ be a $d$-polytope, $d\ge3$, with $0\in\operatorname{int}Q$ and vertices $a_1,\dots,a_d,b_1,\dots,b_d$ satisfying \ref{it:belt}. Put $A=\{a_i\}$, $B=\{b_i\}$, $C=\V(Q)\setminus(A\cup B)$, $\Pi_a=\aff A$, $\Pi_b=\aff B$, $P_0=\conv(A\cup B)$, and let $s_l$ be the normal of $H_l$ with $\langle s_l,\cdot\rangle\ge-1$ on $Q$ and equality on $H_l$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $A$ and $B$ are affinely independent; $B$ lies strictly on one side of $\Pi_a$ and $A$ strictly on one side of $\Pi_b$. Let $\Pi_a^-$ ($\Pi_b^+$) be the closed half-space bounded by $\Pi_a$ ($\Pi_b$) not containing $B$ ($A$).
\item $P_0$ is combinatorially $\Delta_{d-1}\times\Delta_1$, with facets $H_1,\dots,H_d,\conv A,\conv B$.
\item $Q\cap\Pi_a=\conv A$, $Q\cap\Pi_b=\conv B$, and $C=C_a\sqcup C_b$ with $C_a\subset\operatorname{int}\Pi_a^-$, $C_b\subset\operatorname{int}\Pi_b^+$.
\item $Q\cap\Pi_a^-=Q_a:=\conv(A\cup C_a)$, $Q\cap\Pi_b^+=Q_b:=\conv(B\cup C_b)$, and $Q=Q_a\cup P_0\cup Q_b$, with $Q_a\cap P_0=\conv A$, $Q_b\cap P_0=\conv B$, $Q_a\cap Q_b=\emptyset$.
\item The facets of $Q$ are $H_1,\dots,H_d$, the facets of $Q_a$ other than $\conv A$, and the facets of $Q_b$ other than $\conv B$. When $C_a=\emptyset$, read ``the facet $\conv A$'' for the second group, and likewise for $C_b$.
\item If \ref{it:simp} holds, $Q_a$ and $Q_b$ are simplicial (or simplices). If $C=\emptyset$ then $Q=P_0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Since $a_l\in Q\setminus H_l$ and $\aff H_l\cap Q=H_l$, $a_l\notin\aff H_l$, while $\{a_i\}_{i\ne l}$ is affinely independent. So $A$ is affinely independent, and $\Pi_a\cap\aff H_l$ is a proper affine subspace of $\aff H_l$ containing $\aff E_l$, $E_l:=\conv(a_i:i\ne l)$; thus $\Pi_a\cap\aff H_l=\aff E_l$. Inside $\aff H_l$ the hyperplane $\aff E_l$ supports $H_l$ along its end $E_l$, so the $b_i$, $i\ne l$, lie strictly on one side of $\aff E_l$, hence of $\Pi_a$. Any two $b_i,b_j$ lie in a common $H_l$ ($d\ge3$). The same holds for $A$ and $\Pi_b$.

(b) Each $H_l\subset P_0\subset Q$ is a facet of $Q$, hence of $P_0$. By (a), $\Pi_a$ and $\Pi_b$ support $P_0$ in $\conv A$ and $\conv B$. Every ridge of one of these $d+2$ facets lies in exactly one other: $H_l\cap H_m$, the ends of $H_l$, and the facets $E_l$ of $\conv A$ (resp.\ the $b$-ends). The facet--ridge graph of $P_0$ is connected, so there are no other facets. The vertex--facet incidences are those of $\Delta_{d-1}\times\Delta_1$.

(c) Let $K=\{x:\langle s_l,x\rangle\ge-1\ \forall l\}\supseteq Q$. Inside $\Pi_a$, the half-space $\langle s_l,\cdot\rangle\ge-1$ is bounded by $\aff E_l$ and contains $a_l$, so $K\cap\Pi_a=\conv A$; hence $Q\cap\Pi_a=\conv A$, and likewise $Q\cap\Pi_b=\conv B$. No $x\in K$ lies in $\operatorname{int}\Pi_a^-\cap\operatorname{int}\Pi_b^+$. Otherwise the segment $[a_1,x]\subset K$ crosses $\Pi_b$ at a point of $K\cap\Pi_b=\conv B$ lying in $\operatorname{int}\Pi_a^-$, contradicting (a). The same argument shows that $K\cap\operatorname{int}\Pi_b^+$ misses $\Pi_a^-$, and vice versa. A vertex $c\in C$ is not in $P_0$ and satisfies the inequalities of the $H_l$, so it violates that of $\conv A$ or of $\conv B$. That is, $c\in\operatorname{int}\Pi_a^-$ or $c\in\operatorname{int}\Pi_b^+$, and not both.

(d) The vertices of $Q\cap\Pi_a^-$ are vertices of $Q$ in $\Pi_a^-$, namely $A\cup C_a$ by (c), or vertices of $Q\cap\Pi_a=\conv A$. So $Q\cap\Pi_a^-=Q_a$, and likewise for $b$. In the same way $Q\cap\Pi_a^+\cap\Pi_b^-$, with $\Pi_a^+$, $\Pi_b^-$ the opposite closed half-spaces, has vertices in $A\cup B$, so it equals $P_0$. The intersections follow from (c).

(e) Let $F$ be a facet of $Q$. If $F$ had vertices strictly on both sides of $\Pi_a$, then $\relint F$ would meet $\Pi_a$ in a point $y\in\conv A$. If $y\in\relint\conv A$, the face $F$ contains $\conv A$, so $\aff F=\Pi_a$, a contradiction. Otherwise $y$ lies in the relative interior of a proper face $\conv(a_j:j\in J)$ of the simplex. This set is a face of $E_l$ for $l\notin J$, hence a face of $Q$, and two faces of $Q$ whose relative interiors share $y$ coincide; this is absurd for dimension reasons. So $F$ lies on one side of $\Pi_a$, and likewise of $\Pi_b$. Since $Q\cap\Pi_a^-\cap\Pi_b^+=\emptyset$, $F$ lies in $Q_a$, $P_0$ or $Q_b$, and is a facet of it. The facets of $P_0$ that are facets of $Q$ are the $H_l$, and $\conv A$ exactly when $C_a=\emptyset$. Conversely, let $G\ne\conv A$ be a facet of $Q_a$ (so $C_a\ne\emptyset$). Pick $y\in\relint G\setminus\Pi_a$. Near $y$, $Q_a$ coincides with $Q$, so $y$ lies on a facet $F$ of $Q$. That facet lies in $\Pi_a^-$, so it is a facet of $Q_a$ through a relative interior point of $G$, and $F=G$.

(f) The facets of $Q_a$ are $\conv A$ and facets of $Q$ other than the belt. If $C=\emptyset$ then $\V(Q)=A\cup B$.
\end{proof}

\begin{lemma}\label{lem:ADbelt}
Let $Q$ be a $d$-polytope, $d\ge4$, satisfying \ref{it:belt} and \ref{it:simp}. Then $\dim\AD(Q)=d-1$.
\end{lemma}
\begin{proof}
Simplices contribute nothing. For $i\ne j$ the square $\conv(a_i,a_j,b_j,b_i)$ is a $2$-face of every $H_l$ with $l\notin\{i,j\}$. Its unique affine relation $r_{ij}$ has support $\{a_i,a_j,b_i,b_j\}$. In $H_l$ the $d-2$ relations $r_{i_0j}$ ($j\ne i_0,l$) are independent, since $r_{i_0j}$ is the only one with non-zero $a_j$-coordinate. As $\dim\Dep(H_l)=2d-2-d=d-2$, they span $\Dep(H_l)$. Hence $\AD(Q)=\operatorname{span}\{r_{ij}\}$. Since $d\ge4$, each $r_{jk}$ with $j,k\ne1$ lies in $\Dep(H_l)$ for some $l\notin\{1,j,k\}$, which is spanned by the $r_{1m}$. So $\AD(Q)=\operatorname{span}(r_{12},\dots,r_{1d})$, of dimension $d-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:engine}(b)]
Let $\rho_X\ge2$ and $\Phi(Q)=d-2$. The converse is Proposition~\ref{prop:belt}.

\smallskip\noindent\emph{Step 1: a prism facet.} If $G$ is a facet with at least $2d-2$ vertices, then $d-3\le\delta(G)\le\Phi-1=d-3$, by \ref{T:dense} and \ref{T:A}. So $G\cong\Delta_{d-2}\times\Delta_1$ by Lemma~\ref{lem:rigid}, and such $G$ exist by Proposition~\ref{prop:facetsize}. Fix one, $H$, with ends $\{a_1,\dots,a_{d-1}\}$, $\{b_1,\dots,b_{d-1}\}$ and side edges $a_ib_i$. For $l\le d-1$ the side facet $q_l=\conv(a_i,b_i:i\le d-1,\,i\ne l)\cong\Delta_{d-3}\times\Delta_1$ is a ridge of $Q$. Let $K_l$ be the other facet through it.

\smallskip\noindent\emph{Step 2: the neighbours are prisms.} $K_l\supsetneq q_l$, so $|\V(K_l)|\ge2d-3$. If equality held, $K_l=\pyr(q_l,p)$ would have $r=2d-5=|\V(K_l)|-2$ and $\delta=d-3=\Phi-1$ (by \ref{T:dense}), and \ref{T:short} would give $\rho_X=1$. So $|\V(K_l)|\ge2d-2$, and $K_l$ is a prism by Step~1. Its facets with $2d-4$ vertices are its side facets, because its ends have $d-1<2d-4$ vertices. So $q_l$ is a side facet of $K_l$, and $\V(K_l)\setminus\V(H)=\{x_l,y_l\}$ is a side edge.

\smallskip\noindent\emph{Step 3: one outside pair.} Order $\V(H)$ with $r(H)=2d-5$ redundant vertices, so $\delta_0=d-3$, and then enter $K_l$ through $q_l$. The step is not redundant and adds $x_l,y_l$, each adjacent to the $d-2\ge2$ other vertices of its end, which are earlier. So $s=1$ and $\delta_0+s=\Phi$. By \ref{T:apex}, every vertex outside $\V(H)\cup\V(K_l)$ is a total apex. Vertices of a prism facet are not total apexes. Hence, for $l\ne m$, $\{x_l,y_l\}\subset\V(K_m)\setminus\V(H)=\{x_m,y_m\}$. So all $K_l$ share the outside pair $\{x,y\}$, and
\begin{equation}\label{eq:apex}
\text{every vertex of $Q$ outside $\V(H)\cup\{x,y\}$ is a total apex.}
\end{equation}

\smallskip\noindent\emph{Step 4: the gluing is straight and consistent.} We claim that $K_l$ has ends $\{a_i\}_{i\ne l}\cup\{u_l\}$ and $\{b_i\}_{i\ne l}\cup\{w_l\}$ with $\{u_l,w_l\}=\{x,y\}$. Here $i$ runs over $\{1,\dots,d-1\}$.
\begin{itemize}[leftmargin=*]
\item If $d\ge5$, then $q_l\cong\Delta_{d-3}\times\Delta_1$ with $d-3\ge2$, and in a side facet of a prism $\Delta_{d-2}\times\Delta_1$ the edges lying in no triangle of that side facet are exactly the side edges. Applied to $q_l$ inside $H$ and inside $K_l$: the $a_ib_i$ ($i\ne l$) are side edges of $K_l$, and the ends of $K_l$ contain those of $q_l$.
\item If $d=4$, say $l=3$, $q_3=\conv(a_1,a_2,b_2,b_1)$. Suppose $K_3$ had triangles $\{a_1,b_1,u\}$, $\{a_2,b_2,w\}$. Here $\{u,w\}=\{x,y\}$. The face $K_3\cap K_2$ of $K_3$ contains $a_1,b_1,x,y$, because $K_2\supset q_2\ni a_1,b_1$ and $x,y\in K_2$ by Step~3. But no proper face of this twisted prism contains these four vertices. So the gluing is straight.
\end{itemize}
For consistency, let $l\ne m$ and $S=\{a_i,b_i:i\ne l,m\}\cup\{x,y\}$. In $K_l$, $\conv S$ is the side facet opposite the side edge $a_mb_m$, and $K_l\cap K_m\supseteq S$ is a proper face of $K_l$. So $K_l\cap K_m=\conv S$. Pick $i\notin\{l,m\}$ (possible as $d\ge4$). Then $a_iu_l$ is an edge of $K_l$ inside $\conv S$, so an edge of $\conv S$, so an edge of $K_m$; in $K_m$, $a_i$ is adjacent to $u_m$ but not to $w_m$. Hence $u_l=u_m$. Put $a_d=u_l$ and $b_d=w_l$. Then $H=H_d$ and $K_l=H_l$ in the notation of Definition~\ref{def:cprism}, and \ref{it:belt} holds.

\smallskip\noindent\emph{Step 5: everything else is a simplex.} Translate $Q$ so that $0\in\operatorname{int}Q$. By Proposition~\ref{prop:structure}(e), a facet $F\ne H_l$ has its vertices in $A\cup C_a$ or in $B\cup C_b$. By \eqref{eq:apex} its vertices in $C$ are apexes. So $F$ is an iterated pyramid over $\conv(\V(F)\cap A)$ (or $\cap B$), which is a simplex. This is \ref{it:simp}. By Lemma~\ref{lem:ADbelt}, $\dim\AD(Q)=d-1$, so $\rho_X=\dim\AD(Q)+1-\Phi(Q)=2$.
\end{proof}


\begin{thebibliography}{99}
\bibitem{AvS} Klaus Altmann, Duco van Straten, \emph{The polyhedral Hodge number $h^{2,1}$ and vanishing of obstructions}, Tohoku Math.\ J.\ (2) 52 (2000), 579--602; arXiv:math/9904034.
\bibitem{BGS} Markus Banagl, Shahryar Ghaed Sharaf, \emph{Link bundles and intersection spaces of complex toric varieties}, arXiv:2406.01366.
\bibitem{Bar73} David W.~Barnette, \emph{A proof of the lower bound conjecture for convex polytopes}, Pacific J.\ Math.\ 46 (1973), 349--354.
\bibitem{Bil89} Louis J.~Billera, \emph{The algebra of continuous piecewise polynomials}, Adv.\ Math.\ 76 (1989), 170--183.
\bibitem{Bri97} Michel Brion, \emph{The structure of the polytope algebra}, Tohoku Math.\ J.\ 49 (1997), 1--32.
\bibitem{Bro83} Arne Br{\o}ndsted, \emph{An introduction to convex polytopes}, Grad.\ Texts in Math.\ 90, Springer, 1983.
\bibitem{CLS} David A.~Cox, John B.~Little, Henry K.~Schenck, \emph{Toric varieties}, Grad.\ Stud.\ Math.\ 124, Amer.\ Math.\ Soc., 2011.
\bibitem{CW94} Henry Crapo, Walter Whiteley, \emph{Spaces of stresses, projections and parallel drawings for spherical polyhedra}, Beitr.\ Algebra Geom.\ 35 (1994), 259--281.
\bibitem{Eik92} Markus Eikelberg, \emph{The Picard group of a compact toric variety}, Results Math.\ 22 (1992), 509--527.
\bibitem{Fel01} Stefan Felsner, \emph{Convex drawings of planar graphs and the order dimension of $3$-polytopes}, Order 18 (2001), 19--37.
\bibitem{Fel03} Stefan Felsner, \emph{Geodesic embeddings and planar graphs}, Order 20 (2003), 135--150.
\bibitem{FI17} Fran\c{c}ois Fillastre, Ivan Izmestiev, \emph{Shapes of polyhedra, mixed volumes and hyperbolic geometry}, Mathematika 63 (2017), 124--183; arXiv:1310.1560.
\bibitem{Ful93} William Fulton, \emph{Introduction to toric varieties}, Ann.\ of Math.\ Stud.\ 131, Princeton Univ.\ Press, 1993.
\bibitem{Gal54} David Gale, \emph{Irreducible convex sets}, Proc.\ Internat.\ Congress Math.\ (Amsterdam, 1954), Vol.~II, Noordhoff, Groningen, 1954, 217--218.
\bibitem{Grue03} Branko Gr\"unbaum, \emph{Convex polytopes}, 2nd ed., Grad.\ Texts in Math.\ 221, Springer, 2003.
\bibitem{HeR} Zhuang He, \emph{Reflexive polytopes and the Picard ranks of Gorenstein toric Fano varieties}, \'Epijournal G\'eom.\ Alg\'ebrique, to appear; arXiv:2507.15406.
\bibitem{HN} Zhuang He, Benjamin Nill, \emph{Gorenstein toric Fano $d$-varieties have Picard ranks at most $2d$}, arXiv:2611.21074.
\bibitem{He} Zhuang He, \emph{Toric Fano pairs with relatively large sum of Picard ranks}, arXiv:2611.36446.
\bibitem{Kal82} Michael Kallay, \emph{Indecomposable polytopes}, Israel J.\ Math.\ 41 (1982), 235--243.
\bibitem{Kal84} Michael Kallay, \emph{Decomposability of polytopes is a projective invariant}, Convexity and graph theory (Jerusalem, 1981), North-Holland Math.\ Stud.\ 87, North-Holland, Amsterdam, 1984, 191--196.
\bibitem{Kal87} Gil Kalai, \emph{Rigidity and the lower bound theorem~1}, Invent.\ Math.\ 88 (1987), 125--151.
\bibitem{McC89} Mark McConnell, \emph{The rational homology of toric varieties is not a combinatorial invariant}, Proc.\ Amer.\ Math.\ Soc.\ 105 (1989), 986--991.
\bibitem{McM73} Peter McMullen, \emph{Representations of polytopes and polyhedral sets}, Geom.\ Dedicata 2 (1973), 83--99.
\bibitem{McM87} Peter McMullen, \emph{Indecomposable convex polytopes}, Israel J.\ Math.\ 58 (1987), 321--323.
\bibitem{McM93} Peter McMullen, \emph{On simple polytopes}, Invent.\ Math.\ 113 (1993), 419--444.
\bibitem{Mey74} Walter Meyer, \emph{Indecomposable polytopes}, Trans.\ Amer.\ Math.\ Soc.\ 190 (1974), 77--86.
\bibitem{PP25} Arnau Padrol, Germain Poullot, \emph{The graph of implicit edge dependencies for indecomposability and beyond}, arXiv:2512.05307.
\bibitem{PY16} Krzysztof Przes{\l}awski, David Yost, \emph{More indecomposable polyhedra}, Extracta Math.\ 31 (2016), 169--188.
\bibitem{Sh63} Geoffrey C.~Shephard, \emph{Decomposable convex polyhedra}, Mathematika 10 (1963), 89--95.
\bibitem{SvH} Yair Shenfeld, Ramon van Handel, \emph{The extremals of the Alexandrov--Fenchel inequality for convex polytopes}, Acta Math.\ 231 (2023), 89--204; arXiv:2011.04059.
\bibitem{Smi86} Zeev Smilansky, \emph{An indecomposable polytope all of whose facets are decomposable}, Mathematika 33 (1986), 192--196.
\bibitem{Smi87} Zeev Smilansky, \emph{Decomposability of polytopes and polyhedra}, Geom.\ Dedicata 24 (1987), 29--49.
\bibitem{Sta80} Richard P.~Stanley, \emph{The number of faces of a simplicial convex polytope}, Adv.\ Math.\ 35 (1980), 236--238.
\bibitem{Tim99} Vladlen A.~Timorin, \emph{An analogue of the Hodge--Riemann relations for simple convex polytopes}, Russian Math.\ Surveys 54 (1999), 381--426.
\bibitem{Whi84} Walter Whiteley, \emph{Infinitesimally rigid polyhedra I. Statics of frameworks}, Trans.\ Amer.\ Math.\ Soc.\ 285 (1984), 431--465.
\bibitem{Whi86} Walter Whiteley, \emph{Parallel redrawing of configurations in $3$-space}, preprint (draft, April 1986), doi:10.13140/RG.2.2.20412.80009.
\bibitem{WY26a} Jie Wang, David Yost, \emph{Lower bound results for conditionally decomposable polytopes}, Adv.\ Geom.\ 26 (2026), 249--261; arXiv:2102.10868.
\bibitem{WY26} Jie Wang, David Yost, \emph{Decomposable polytopes with few vertices}, arXiv preprint arXiv:2611.07472.
\bibitem{Yos91} David Yost, \emph{Irreducible convex sets}, Mathematika 38 (1991), 134--155.
\bibitem{Zie95} G\"unter M.~Ziegler, \emph{Lectures on polytopes}, Grad.\ Texts in Math.\ 152, Springer, 1995.
\end{thebibliography}
\end{document}